\documentclass[leqno]{article}

\usepackage[english]{babel}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{enumerate}
\usepackage{vmargin}
\usepackage{mathrsfs}
\usepackage{mathtools}
\usepackage{lmodern}
\usepackage[colorlinks=true,linkcolor=blue,pagebackref=true,hyperfootnotes=false]{hyperref}%
\setmarginsrb{3cm}{3cm}{3.5cm}{3cm}{0cm}{0cm}{1.5cm}{3cm}

\newcommand{\Cbb}{\ensuremath{\mathbb{C}}}
\newcommand{\D}{\mathrm{D}}
\newcommand{\E}{\ensuremath{\mathbb{E}}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\N}{\ensuremath{\mathbb{N}}}
\let\H\relax 
\newcommand{\H}{\mathrm{H}}
\let\L\relax 
\newcommand{\L}{\mathrm{L}}
\let\cal\relax
\newcommand{\cal}{\mathcal}
\newcommand{\R}{\ensuremath{\mathbb{R}}}
\newcommand{\T}{\ensuremath{\mathbb{T}}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\renewcommand{\leq}{\ensuremath{\leqslant}}
\renewcommand{\geq}{\ensuremath{\geqslant}}
\newcommand{\qed}{\hfill \vrule height6pt  width6pt depth0pt}

\newcommand{\Bnorm}[1]{ \Big\| #1  \Big\|}
\newcommand{\norm}[1]{\left\Vert#1\right\Vert}
\newcommand{\co}{\colon}
\newcommand{\ot}{\otimes}
\newcommand{\ovl}{\overline}
\let\i\relax 
\newcommand{\i}{\mathrm{i}}
\newcommand{\ov}{\overset}
\newcommand{\epsi}{\varepsilon}
\renewcommand{\d}{\mathop{}\mathopen{}\mathrm{d}} 
\newcommand{\e}{\mathrm{e}} 
\newcommand{\UMD}{\mathrm{UMD}}
\newcommand{\Hor}{\mathrm{H\ddot{o}r}}
\DeclareMathOperator{\Span}{span} 
\let\ker\relax 
\DeclareMathOperator{\ker}{Ker} 
\DeclareMathOperator{\Ran}{Ran} 
\DeclareMathOperator{\dom}{dom} 
\let\Re\relax 
\DeclareMathOperator{\Re}{Re} 
\let\Im\relax 
\DeclareMathOperator{\Im}{Im} 
\DeclareMathOperator{\sgn}{sgn}
\newtheorem{thm}{Theorem}[section]
\newtheorem{defi}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{remark}[thm]{Remark}
\newtheorem{example}[thm]{Example}

\newenvironment{proof}[1][]{\noindent {\it Proof #1} : }{\hbox{~}\qed
\smallskip
}

\usepackage{tocloft}
\numberwithin{equation}{section}
\usepackage[nottoc,notlot,notlof]{tocbibind}

\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{
  \OLDthebibliography{#1}
  \setlength{\parskip}{0pt}
  \setlength{\itemsep}{0pt plus 0.3ex}
}

\begin{document}
\selectlanguage{english}
\title{\bfseries{Martingale Bellman functions for symmetric contraction semigroups on Bochner spaces}}
\date{}
\author{\bfseries{C\'edric Arhancet and Christoph Kriegler}}%
\maketitle


\begin{abstract}
Let $1 < p < \infty$ and let $X$ be a complex Banach space. From a finite martingale problem whose cost is the sum of the moduli of the conditional covariations of a pair of martingales with values in $X$ and in $X^*$, we construct a convex function on $X \times X^*$ whose Jensen gaps dominate the modulus of the duality of the increments. We show that the largest admissible constant in this construction is the inverse of the $\mathrm{UMD}$ constant $\beta_{p,X}$. For every $\mathrm{UMD}$ space $X$ and every symmetric contraction semigroup $(T_t)_{t \geq 0}$ with negative generator $A$ on a $\sigma$-finite measure space, not necessarily positive, this function gives the real-time bilinear estimate $\int_0^\infty |\la A T_t f, g\ra| \mathrm{d} t \leq \beta_{p,X} \norm{f}_{\mathrm{L}^p(X)} \norm{g}_{\mathrm{L}^{p^*}(X^*)}$. We prove that $\beta_{p,X}$ is the best constant in this estimate, already for the heat semigroup on $\mathbb{R}$. This gives a characterization of the $\mathrm{UMD}$ property and the best constant $\max\{p,p^*\}-1$ in the scalar Laplace transform multiplier theorem for these semigroups. We also obtain a bounded $\mathrm{H}^\infty$-calculus of every angle larger than $\frac{\pi}{2}$, a sufficient two-point condition on complex rays with quantitative consequences for imaginary powers and endpoint multipliers, and the optimal sector $\frac{\pi}{2}-\max\{\omega_p,\omega_r\}$ of contractive holomorphy on mixed-norm spaces $\mathrm{L}^p(\Omega,\L^r)$, where $\omega_s = \arcsin|1-\frac{2}{s}|$.
\end{abstract}


\makeatletter
 \renewcommand{\@makefntext}[1]{#1}
 \makeatother

{
  \hypersetup{linkcolor=blue}
 \tableofcontents
}

\section{Introduction}
\label{sec:Introduction}

Let $(\Omega,\mu)$ be a $\sigma$-finite measure space and let $(T_t)_{t \geq 0}$ be a symmetric contraction semigroup on $\Omega$, that is a strongly continuous semigroup of self-adjoint operators on the Hilbert space $\L^2(\Omega)$ such that $\norm{T_tf}_{\L^r(\Omega)} \leq \norm{f}_{\L^r(\Omega)}$ for any $t \geq 0$, any $r \in \{1,\infty\}$ and any $f \in \L^2(\Omega) \cap \L^r(\Omega)$. We do not assume that the operators $T_t$ are positive. We denote by $A$ the negative generator, so that $T_t=\e^{-tA}$ and $A$ is a positive self-adjoint operator on $\L^2(\Omega)$. For $1 < p < \infty$, we put
\begin{equation}
\label{def-omega-p}
\omega_p
\ov{\mathrm{def}}{=} \arcsin \bigg|1-\frac{2}{p}\bigg|
\quad \text{and} \quad
\vartheta_p
\ov{\mathrm{def}}{=} \frac{\pi}{2}-\omega_p
=\arccos \bigg|1-\frac{2}{p}\bigg|.
\end{equation}
Carbonaro and Dragi\v{c}evi\'c proved that $A$ admits on $\L^p(\Omega)$ a H\"ormander-type holomorphic functional calculus of order $J > \frac{3}{2}$ on the sector of angle $\omega_p$, with a bound depending only on $p$ and $J$ \cite[Theorem 1]{CaD17}. In particular, $A$ has a bounded $\H^\infty$-calculus on every sector of angle larger than $\omega_p$, and this angle cannot be improved in this generality, see the comments following \cite[Theorem 1]{CaD17} and Theorem \ref{thm:mixed} below. The angle $\omega_p$ is related to the holomorphy of the semigroup: $(T_t)_{t \geq 0}$ extends to a contractive holomorphic semigroup on $\L^p(\Omega)$ in the sector of angle $\vartheta_p$. This was proved by Liskevich and Perelmuter for sub-Markovian semigroups \cite{LiP95} and by Kriegler in general \cite[Corollary 6.2]{Kri11}, see also \cite[Corollary 6.1]{Haa16} and \cite{HKV16} for other proofs. The proof of \cite{CaD17} relies on a bilinear estimate on complex rays \cite[Theorem 9]{CaD17}, obtained by the heat-flow method with a Bellman function of Nazarov and Treil \cite[Section 8]{NaT97}. The decisive new property is a convexity estimate for this function along rotated directions \cite[Theorem 15 and Corollary 18]{CaD17}.

The corresponding problem on Bochner spaces $\L^p(\Omega,X)$ is much less understood. If $X$ is a $\UMD$ Banach space and if the semigroup is positive, the transference method of Hieber and Pr\"uss gives a bounded $\H^\infty$-calculus of every angle larger than $\frac{\pi}{2}$ \cite[Theorem 10.7.12 p.~462]{HvNVW17}, \cite{HiP98}. Xu observed that this proof only needs a dilation of the semigroup to a group of isometries, which is provided by Fendler's dilation theorem for semigroups of regular contractions \cite[proof of Theorem 4]{Xu15}. This theorem is proved in \cite{Fen97} for positive contractions and extended to regular contractions in \cite{Fen98}, according to \cite{Xu15}. In particular, the positivity assumption is not necessary for symmetric contraction semigroups. Strict angles smaller than $\frac{\pi}{2}$ are known if $X$ is isomorphic to a closed subspace of a complex interpolation space between a Hilbert space and a $\UMD$ space \cite[Corollary 9.10]{Hyt07}, \cite[Theorem 4]{Xu15}, and, for Ornstein--Uhlenbeck semigroups, for arbitrary $\UMD$ spaces with dimension-free bounds \cite[Theorem 1.1]{vNe26}. For the analyticity of tensorized semigroups of Fourier multipliers, see also \cite{Arh18}. Whether a bounded $\H^\infty$-calculus of angle smaller than $\frac{\pi}{2}$ holds for every $\UMD$ space $X$ is an open problem, even for symmetric diffusion semigroups \cite[Problem P.11 p.~484]{HvNVW17}, \cite[Problems 11 and 12]{Xu15}. In the scalar case, the Bellman function of \cite{CaD17} is a function on $\Cbb \times \Cbb$ and its convexity properties rely on explicit computations. The main purpose of this paper is to construct a vector-valued substitute on $X \times X^*$, to identify the best constant in the resulting estimate, and to examine which angles can be reached by this method.

\paragraph{Approach of the paper}
We fix the complex bilinear duality $\la x,y \ra = y(x)$ between $X$ and $X^*$. For a pair $(F,G)$ of finite martingales with values in $X$ and $X^*$ on the same filtration, we consider the cost
$$
\cal{C}(F,G)
\ov{\mathrm{def}}{=} \sum_{k=1}^N \E\big|\E\big(\la \d F_k,\d G_k \ra \, | \, \F_{k-1}\big)\big|.
$$
Choosing a predictable unimodular multiplier which aligns the phases of the conditional expectations, we control $\cal{C}(F,G)$ by a martingale transform of $F$ tested against $G_N$, hence by the $\UMD$ constant $\beta_{p,X}$. The value function $Q_c$ of the problem of minimizing $\E\big(\frac{1}{p}\norm{F_N}^p+\frac{1}{p^*}\norm{G_N}^{p^*}\big)-c\,\cal{C}(F,G)$ is the Bellman function of this paper. It is the dual analogue on $X \times X^*$ of the zigzag-concave function of Burkholder \cite[Theorem 4.5.6 p.~332]{HvNVW16}, and we show that the largest admissible value of $c$ is $\frac{1}{\beta_{p,X}}$ (Theorem \ref{thm:envelope}). The function $Q_c$ is then used along the heat flow of finite compressions of the semigroup. Here the matrices have complex off-diagonal entries, and the phases of these entries are absorbed by the invariance of $Q_c$ under the maps $(x,y) \mapsto (\sigma x,\ovl{\sigma}y)$, $|\sigma|=1$. This gives the following result (Theorem \ref{thm:real-time} and Theorem \ref{thm:sharp}).

\begin{thm}
\label{thm:intro-real}
Let $X$ be a complex Banach space and $1 < p < \infty$ with conjugate exponent $p^*$. The least constant $K$ such that
$$
\int_0^\infty \bigg|\int_\Omega \la (A T_t \ot \Id_X) f,g \ra \d\mu\bigg| \d t
\leq K \norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}
$$
for all symmetric contraction semigroups on all $\sigma$-finite measure spaces and all functions $f$ and $g$ in the algebraic tensor products $(\L^p(\Omega) \cap \L^2(\Omega)) \ot X$ and $(\L^{p^*}(\Omega) \cap \L^2(\Omega)) \ot X^*$ is equal to the $\UMD$ constant $\beta_{p,X}$. The same constant is obtained for the heat semigroup on $\R$ alone. In particular, $X$ is $\UMD$ if and only if this estimate holds with a finite constant.
\end{thm}

The upper bound is given by the value function. The lower bound follows from a theorem of Guerre-Delabri\`ere on imaginary powers of the Laplacian \cite[Corollary 10.5.2 p.~441]{HvNVW17}, since the bilinear estimate controls the imaginary powers $A^{\i s}$ by the Laplace transform of $t^{-\i s}$. For $X=\Cbb$ we have $\beta_{p,\Cbb}=\max\{p,p^*\}-1$ \cite[Corollary 4.5.15 p.~346]{HvNVW16}, so Theorem \ref{thm:intro-real} identifies the best constant, uniform over all symmetric contraction semigroups, in the scalar Laplace transform multiplier theorem (Corollary \ref{cor:scalar}). The constant obtained in \cite[Proposition 10]{CaD17} for this theorem is $120(\max\{p,p^*\}-1)$. For the heat semigroup on $\R^n$, the bound $\max\{p,p^*\}-1$ for multipliers of Laplace transform type and the bound $\frac{\max\{p,p^*\}-1}{|\Gamma(1-\i s)|}$ for the imaginary powers of $-\Delta$ were obtained with space-time Brownian motion, see \cite[Section 3.11 and Corollary 3.11.1]{Ban10} and the references therein. For vector-valued versions of these probabilistic arguments in $\UMD$ spaces, see \cite{Hyt07b}. These proofs use the underlying Brownian motion or diffusion. The novelty of Theorem \ref{thm:intro-real} is the uniformity over all symmetric contraction semigroups, without positivity, and the identification of the constant with $\beta_{p,X}$. We also deduce, without positivity assumption and without dilation, a bounded $\H^\infty$-calculus of every angle larger than $\frac{\pi}{2}$ on $\L^p(\Omega,X)$, with a bound linear in $\beta_{p,X}$ (Proposition \ref{prop:open-calculus}).

To reach angles smaller than $\frac{\pi}{2}$, the same heat-flow argument works on complex rays provided the Bellman function satisfies a two-point condition along rotated increments (Definition \ref{defi:admissible}). We show that this condition gives bilinear estimates on rays. If it holds at two opposite angles $\pm\phi$, these estimates give the sectoriality of $A_X$ with angle at most $\frac{\pi}{2}-\phi$, a bounded $\H^\infty(\Sigma_\theta)$-calculus for any $\theta > \frac{\pi}{2}-\phi$, estimates for imaginary powers and, under a quantitative form of the condition, an endpoint H\"ormander-type calculus (Section \ref{sec:calculus}). If moreover the Bellman function is bounded below by a multiple of $\Phi(x,y)=\frac{1}{p}\norm{x}^p+\frac{1}{p^*}\norm{y}^{p^*}$, we also obtain uniform bounds for the semigroup on rays (Theorem \ref{thm:rays}). We do not know whether the value function $Q_c$ satisfies the rotated condition for general $\UMD$ spaces. We show that the abstract properties of $Q_c$ do not imply it (Proposition \ref{prop:failure}), and that the rotated condition passes from a reflexive space $U$ to its subquotients for differentiable admissible functions with a lower bound (Proposition \ref{prop:subquotients}). In particular, it holds for the subquotients of $\L^p$-spaces with explicit constants (Proposition \ref{prop:Lp-witness}).

The coefficient space restricts the possible angles. For $1 < p,r < \infty$, we put $\omega_{p,r} \ov{\mathrm{def}}{=} \max\{\omega_p,\omega_r\}$.

\begin{thm}
\label{thm:intro-mixed}
Let $1 < p,r < \infty$ and let $S$ be a $\sigma$-finite measure space. Every symmetric contraction semigroup on $\Omega$ extends to a contractive holomorphic semigroup on $\L^p(\Omega,\L^r(S))$ in the sector $\Sigma_{\frac{\pi}{2}-\omega_{p,r}}$. Moreover, there exists a symmetric Markov semigroup on a probability space whose negative generator on $\L^p(\Omega,\ell^r)$ has sectoriality angle equal to $\omega_{p,r}$.
\end{thm}

For the lower bound we use, as in \cite[Section 6]{DKP21}, tensor powers of the semigroup on the two-point space. A consequence is that, if $X$ contains the spaces $\ell^r_n$ uniformly, no rotated Bellman function bounded below by a multiple of $\Phi$ and no rotated Bellman function admissible at two opposite angles can exist on $X \times X^*$ beyond the angle $\frac{\pi}{2}-\omega_{p,r}$ (Corollary \ref{cor:obstruction}).

\paragraph{Structure of the paper}
Section \ref{sec:preliminaries} gives the background on $\UMD$ spaces, convex functions, symmetric contraction semigroups, their Bochner extensions, sectorial operators and spectral multipliers. Section \ref{sec:envelope} constructs the martingale value function. Section \ref{sec:forms} proves the bilinear estimates for semigroups. Section \ref{sec:calculus} contains the consequences for spectral multipliers and the optimality of the constant $\beta_{p,X}$. Section \ref{sec:rotation} studies the rotated condition. Section \ref{sec:mixed} deals with mixed-norm spaces. 

\section{Preliminaries}
\label{sec:preliminaries}

\subsection{Notation and angles}
\label{subsec:notation}

Throughout, $1 < p < \infty$ and $p^* \ov{\mathrm{def}}{=} \frac{p}{p-1}$ is the conjugate exponent. All Banach spaces are complex. We denote by $\T$ the unit circle of $\Cbb$. For $0 < \theta < \pi$, we let $\Sigma_\theta \ov{\mathrm{def}}{=} \{z \in \Cbb \backslash \{0\} : |\arg z| < \theta\}$ and we use the convention $\Sigma_0 \ov{\mathrm{def}}{=} (0,\infty)$. Recall the angles $\omega_p$ and $\vartheta_p$ of \eqref{def-omega-p}. For any $1 < s < \infty$, we have $\omega_s=\omega_{s^*}$ and
\begin{equation}
\label{trigo-omega}
\sin \omega_s=\frac{|s-2|}{s}, \quad
\cos \omega_s=\frac{2\sqrt{s-1}}{s}, \quad
\tan \omega_s=\frac{|s-2|}{2\sqrt{s-1}}.
\end{equation}
Indeed, the first equality is the definition and the second one follows from $s^2-(s-2)^2=4(s-1)$. For $1 < p,r < \infty$, we put $\omega_{p,r} \ov{\mathrm{def}}{=} \max\{\omega_p,\omega_r\}$.

We use the Euler gamma function $\Gamma$ only through the following classical facts. For any $s \in \R$ and any $w \in \Cbb$ with $\Re w > 0$, we have, with the principal branch of $w \mapsto w^{\i s}$,
\begin{equation}
\label{Laplace-gamma}
\int_0^\infty t^{-\i s} w \e^{-tw} \d t
=\Gamma(1-\i s) w^{\i s}.
\end{equation}
Indeed, both sides are holomorphic in $w$ on the right half-plane and they coincide for $w > 0$ by the change of variable $u=tw$. Moreover, $|\Gamma(1+\i s)|^2=\frac{\pi s}{\sinh(\pi s)}$ for $s \neq 0$, so that
\begin{equation}
\label{Stirling}
\frac{1}{|\Gamma(1-\i s)|}
=\bigg(\frac{\sinh(\pi s)}{\pi s}\bigg)^{\frac{1}{2}}
\leq \frac{\e^{\frac{\pi}{2}|s|}}{(\pi |s|)^{\frac{1}{2}}}
\quad \text{and} \quad
\lim_{s \to 0} |\Gamma(1-\i s)| = 1.
\end{equation}

\subsection{Bochner spaces and \texorpdfstring{$\UMD$}{UMD} spaces}
\label{subsec:UMD}

Let $X$ be a Banach space. We use the complex bilinear duality bracket $\la x,y \ra \ov{\mathrm{def}}{=} y(x)$ for $x \in X$ and $y \in X^*$, and never the sesquilinear one. For a $\sigma$-finite measure space $(S,\nu)$, we denote by $\L^p(S,X)$ the Bochner space and we put
\begin{equation}
\label{def-bracket}
[f,g]
\ov{\mathrm{def}}{=} \int_S \la f(s),g(s) \ra \d \nu(s),
\quad f \in \L^p(S,X),\ g \in \L^{p^*}(S,X^*).
\end{equation}
By H\"older's inequality, we have
$$
|[f,g]| \leq \norm{f}_{\L^p(S,X)}\norm{g}_{\L^{p^*}(S,X^*)}.
$$
Moreover, the space $\L^{p^*}(S,X^*)$ is norming for $\L^p(S,X)$ \cite[Proposition 1.3.1 p.~37]{HvNVW16}, that is
\begin{equation}
\label{norming}
\norm{f}_{\L^p(S,X)}
=\sup\Big\{|[f,g]| : g \in \L^{p^*}(S,X^*), \norm{g}_{\L^{p^*}(S,X^*)} \leq 1\Big\}.
\end{equation}
Since the simple functions with supports of finite measure are dense in $\L^{p^*}(S,X^*)$, the supremum can be restricted to such functions. If $X$ is reflexive, then the reflexive space $X^*$ has the Radon--Nikod\'ym property \cite[Theorem 1.3.21 p.~53]{HvNVW16} and the map $g \mapsto [\cdot,g]$ is an isometric isomorphism from $\L^{p^*}(S,X^*)$ onto $(\L^p(S,X))^*$ \cite[Theorem 1.3.10 p.~43]{HvNVW16}.

\begin{defi}
\label{defi:UMD}
Following \cite[Definition 4.2.1 p.~281]{HvNVW16}, the space $X$ is $\UMD$ if there exists a constant $\beta \geq 0$ such that for any $\sigma$-finite measure space $(S,\nu)$, any $\sigma$-finite filtration $(\F_n)_{n=0}^N$, any martingale $(f_n)_{n=0}^N$ in $\L^p(S,X)$ and any complex numbers $\epsi_1,\ldots,\epsi_N$ with $|\epsi_n|=1$, we have
$$
\Bnorm{\sum_{n=1}^N \epsi_n \d f_n}_{\L^p(S,X)}
\leq \beta \Bnorm{\sum_{n=1}^N \d f_n}_{\L^p(S,X)},
$$
where $\d f_n \ov{\mathrm{def}}{=} f_n-f_{n-1}$. The least such constant is denoted by $\beta_{p,X}$, with $\beta_{p,X}=\infty$ if $X$ is not $\UMD$.
\end{defi}

Recall that this property does not depend on $p$ \cite[Theorem 4.2.7 p.~283]{HvNVW16} and that every $\UMD$ space is reflexive \cite[Theorem 4.3.3 p.~306]{HvNVW16}. We will use the constant $\beta_{p,X}$ through the following description. A finite filtered probability space is a finite probability space $(\Omega,P)$, where each point has positive mass, equipped with a filtration $(\F_k)_{k=0}^N$ of $\sigma$-algebras with $\F_0=\{\emptyset,\Omega\}$. A sequence $(v_k)_{k=1}^N$ of scalar functions is predictable if each $v_k$ is $\F_{k-1}$-measurable.

\begin{prop}
\label{prop:beta-predictable}
Let $X$ be a Banach space. The constant $\beta_{p,X}$ is the least constant $\beta \in [0,\infty]$ such that for any finite filtered probability space, any $X$-valued martingale $(F_k)_{k=0}^N$ and any predictable sequence $(v_k)_{k=1}^N$ of complex functions with $|v_k| \leq 1$, we have
\begin{equation}
\label{UMD-predictable}
\Bnorm{\sum_{k=1}^N v_k \d F_k}_{\L^p(\Omega,X)}
\leq \beta \norm{F_N}_{\L^p(\Omega,X)}.
\end{equation}
Moreover, we have $\beta_{p,H}=\max\{p,p^*\}-1$ for any Hilbert space $H$ and in particular for $H=\Cbb$.
\end{prop}

\begin{proof}
Denote by $\beta'$ the least constant in \eqref{UMD-predictable}. Suppose that $X$ is $\UMD$. By Burkholder's theorem \cite[Theorem 4.2.25 p.~300]{HvNVW16}, the martingale transform $v_0F_0+\sum_{k=1}^N v_k \d F_k$ associated with a scalar predictable sequence $(v_k)_{k=0}^N$ bounded by $1$ has norm at most $\beta_{p,X}$ on $\L^p$. With $v_0=0$, we obtain \eqref{UMD-predictable} with $\beta=\beta_{p,X}$. Hence $\beta' \leq \beta_{p,X}$, and this inequality is trivial if $X$ is not $\UMD$.

Conversely, by \cite[Lemma 4.2.8 p.~283]{HvNVW16} the best constant in the inequality
$$
\Bnorm{\sum_{n=1}^N \epsi_n \d f_n}_{\L^p} \leq \beta \norm{f_N}_{\L^p},
$$
where the $\epsi_n$ are constants with $|\epsi_n|=1$, is equal to $\beta_{p,X}$, also when the martingales are restricted to Paley--Walsh martingales. Here we use \cite[Theorem 4.2.5 p.~282]{HvNVW16}, which states that the dyadic $\UMD$ constant is equal to $\beta_{p,X}$. A Paley--Walsh martingale is defined on the finite probability space $\{-1,1\}^N$ with its uniform measure, and constant signs are predictable. Hence $\beta_{p,X} \leq \beta'$. The last assertion is \cite[Corollary 4.5.15 p.~346]{HvNVW16}.
\end{proof}

Recall finally that the Schatten classes $S^r$, $1 < r < \infty$, are $\UMD$ \cite[Proposition 5.4.2 p.~422]{HvNVW16}.

\subsection{Convex functions on \texorpdfstring{$X \times X^*$}{X x X*}}
\label{subsec:convex}

Let $X$ be a Banach space. We let $Z \ov{\mathrm{def}}{=} X \times X^*$ and, for any $z=(x,y) \in Z$, we put
\begin{equation}
\label{eq:energy}
b(z)
\ov{\mathrm{def}}{=} \la x,y \ra
\quad \text{and} \quad
\Phi(z)
\ov{\mathrm{def}}{=} \frac{1}{p}\norm{x}^p+\frac{1}{p^*}\norm{y}^{p^*}.
\end{equation}
The function $b$ is complex bilinear. For any $z=(x,y)$ and $w=(u,v)$ in $Z$, we have the expansion
\begin{equation}
\label{expansion-b}
b(z+w)
=b(z)+\la x,v \ra+\la u,y \ra+b(w).
\end{equation}
For any $\sigma \in \T$ and any $\psi \in \R$, we introduce the real-linear isometries
\begin{equation}
\label{def-M-R}
M_\sigma(x,y) \ov{\mathrm{def}}{=} (\sigma x,\ovl{\sigma} y)
\quad \text{and} \quad
R_\psi(x,y) \ov{\mathrm{def}}{=} (\e^{\i\psi} x,\e^{\i\psi} y).
\end{equation}
They commute, $b(M_\sigma z)=b(z)$, $b(R_\psi z)=\e^{2\i\psi} b(z)$ and $\Phi \circ M_\sigma=\Phi \circ R_\psi=\Phi$. We also let $J_0 \ov{\mathrm{def}}{=} R_{\frac{\pi}{2}}$, that is the multiplication by $\i$ in both components, so that
\begin{equation}
\label{R-psi-J0}
R_\psi=\cos \psi \, \Id_Z+\sin \psi \, J_0.
\end{equation}

Convexity, continuity and differentiability of real-valued functions on $Z$ refer to the underlying real Banach space $Z_\R$, normed by $\norm{(x,y)} \ov{\mathrm{def}}{=} \norm{x}+\norm{y}$. We denote by $Z_\R^*$ the space of real-linear continuous functionals on $Z$ and we write $\xi[h]$ for the value of $\xi \in Z_\R^*$ at $h \in Z$. If $Q \co Z \to \R$ is convex and continuous, its subdifferential at $z \in Z$ is
$$
\partial Q(z)
\ov{\mathrm{def}}{=} \big\{\xi \in Z_\R^* : Q(w) \geq Q(z)+\xi[w-z] \text{ for any } w \in Z\big\}.
$$
It is nonempty, by the Hahn--Banach theorem applied to the epigraph, and it is the singleton $\{\D Q(z)\}$ if $Q$ is Fr\'echet differentiable at $z$. Adding the subgradient inequalities at $z$ and at $w$, we obtain the monotonicity
\begin{equation}
\label{monotone}
(\xi-\eta)[z-w] \geq 0, \quad \xi \in \partial Q(z),\ \eta \in \partial Q(w).
\end{equation}
If $L \co Z \to Z$ is a real-linear isometric bijection such that $Q \circ L=Q$, then $\partial Q(Lz)=\{\xi \circ L^{-1} : \xi \in \partial Q(z)\}$. Indeed, for any $\xi \in \partial Q(z)$ and any $w \in Z$, we have $Q(w)=Q(L^{-1}w) \geq Q(z)+\xi[L^{-1}w-z]=Q(Lz)+(\xi \circ L^{-1})[w-Lz]$, and the reverse inclusion follows by replacing $L$ by $L^{-1}$.

We will use two elementary facts several times.

\begin{lemma}
\label{lemma:Lipschitz}
Let $Q \co Z \to \R$ be a convex function and let $z_0 \in Z$ and $r > 0$. Suppose that $|Q| \leq M$ on the ball $B(z_0,2r)$. Then $|Q(u)-Q(v)| \leq \frac{2M}{r}\norm{u-v}$ for any $u,v \in B(z_0,r)$. In particular, a convex function which is bounded on bounded sets is continuous and Lipschitz on bounded sets.
\end{lemma}

\begin{proof}
Let $u \neq v$ in $B(z_0,r)$, put $\delta \ov{\mathrm{def}}{=} \norm{v-u}$ and $w \ov{\mathrm{def}}{=} v+\frac{r}{\delta}(v-u)$. Then $w \in B(z_0,2r)$ and $v=\frac{r}{r+\delta}u+\frac{\delta}{r+\delta}w$. By convexity, we deduce that
$$
Q(v)-Q(u)
\leq \frac{\delta}{r+\delta}\big(Q(w)-Q(u)\big)
\leq \frac{2M\delta}{r}.
$$
Exchanging $u$ and $v$ gives the assertion.
\end{proof}

\begin{lemma}
\label{lemma:derivative-curve}
Let $V$ be a finite-dimensional real subspace of $Z$, let $Q \co Z \to \R$ be a continuous convex function and let $z \co [0,\infty) \to V$ be a continuously differentiable curve. Then the function $t \mapsto Q(z(t))$ is locally Lipschitz, hence locally absolutely continuous. Moreover, at any point $t > 0$ where it is differentiable, we have
\begin{equation}
\label{derivative-along-curve}
\frac{\d}{\d t}Q(z(t))
=\xi[z'(t)]
\quad \text{for any } \xi \in \partial Q(z(t)).
\end{equation}
\end{lemma}

\begin{proof}
The restriction of $Q$ to $V$ is convex and finite, hence bounded on bounded subsets of $V$ and locally Lipschitz by Lemma \ref{lemma:Lipschitz}. Since $z$ is locally Lipschitz, the first assertion follows. Let $t > 0$ be a point of differentiability and let $\xi \in \partial Q(z(t))$. For any $h > 0$, the subgradient inequality gives $Q(z(t+h))-Q(z(t)) \geq \xi[z(t+h)-z(t)]$. Dividing by $h$ and letting $h \to 0^+$, we obtain $\frac{\d}{\d t}Q(z(t)) \geq \xi[z'(t)]$. With $h < 0$, the same inequality divided by $h$ gives the reverse inequality.
\end{proof}

\subsection{Symmetric contraction semigroups and Bochner extensions}
\label{subsec:semigroups}

Following \cite[Definition 27]{CaD17}, a symmetric contraction on a $\sigma$-finite measure space $(\Omega,\mu)$ is a bounded self-adjoint operator $S$ on $\L^2(\Omega)$ such that $\norm{Sf}_{\L^r(\Omega)} \leq \norm{f}_{\L^r(\Omega)}$ for any $r \in \{1,\infty\}$ and any $f \in \L^2(\Omega) \cap \L^r(\Omega)$. By the Riesz--Thorin theorem, the same inequality holds for any $1 \leq r \leq \infty$, and $S$ induces a contraction on $\L^r(\Omega)$ for any $1 \leq r < \infty$, still denoted by $S$. A symmetric contraction semigroup is a strongly continuous semigroup $(T_t)_{t \geq 0}$ on $\L^2(\Omega)$ of symmetric contractions. We denote by $A$ its negative generator on $\L^2(\Omega)$, which is a positive self-adjoint operator, and we use the spectral theorem freely on $\L^2(\Omega)$. For $u,v \in \L^2(\Omega)$ we denote by $\mu_{u,v}$ the complex Borel measure on $[0,\infty)$ such that $\int_\Omega (h(A)u)v \d\mu=\int_{[0,\infty)} h \d \mu_{u,v}$ for any bounded Borel function $h$. For $z \in \Cbb$ with $\Re z \geq 0$ we put $T_z \ov{\mathrm{def}}{=} \e^{-zA}$, a contraction of $\L^2(\Omega)$.

We need finite compressions. Let $\Pi$ be the set of finite families $\pi=\{E_1,\ldots,E_m\}$ of pairwise disjoint measurable subsets of $\Omega$ with $0 < \mu(E_i) < \infty$. We write $\pi \leq \pi'$ if each $E_i \in \pi$ is, up to a null set, a union of members of $\pi'$. This is a directed order. For $\pi \in \Pi$, we let
\begin{equation}
\label{def-P-pi}
P_\pi f
\ov{\mathrm{def}}{=} \sum_{i=1}^m \bigg(\frac{1}{\mu(E_i)}\int_{E_i} f \d\mu\bigg) 1_{E_i}.
\end{equation}
The same formula defines, by Jensen's inequality, a contraction $P_\pi \ot \Id_X$ of $\L^r(\Omega,X)$ for any $1 \leq r \leq \infty$. Its range is the space of functions which are constant on each $E_i$ and vanish outside $\bigcup E_i$. This space is isometric to $\ell^r_m(\mu_\pi,X)$, the space $X^m$ with the norm $(\sum_i \mu_i \norm{x_i}^r)^{\frac{1}{r}}$ if $r < \infty$ and $\max_i \norm{x_i}$ if $r=\infty$, where $\mu_\pi=(\mu_1,\ldots,\mu_m)$ and $\mu_i \ov{\mathrm{def}}{=} \mu(E_i)$. Moreover, for any $1 \leq r < \infty$, the net $(P_\pi \ot \Id_X)_{\pi \in \Pi}$ converges strongly to the identity of $\L^r(\Omega,X)$. Indeed, if $f=\sum_{k} 1_{F_k} \ot x_k$ is a simple function where the $F_k$ are disjoint sets of finite positive measure, then $P_\pi f=f$ for any $\pi \geq \{F_1,\ldots,F_K\}$. Since these functions are dense and the operators are contractive, the claim follows.

\begin{lemma}
\label{lemma:compression}
Let $S$ be a symmetric contraction on $(\Omega,\mu)$ and let $\pi=\{E_1,\ldots,E_m\} \in \Pi$. The operator $P_\pi S P_\pi$ leaves the range of $P_\pi$ invariant, and its matrix $K=(K_{ij})$ in the basis $(1_{E_i})$, given by $K_{ij}=\frac{1}{\mu_i}\int_{E_i} S1_{E_j} \d\mu$, satisfies
\begin{equation}
\label{matrix-properties}
\mu_i K_{ij}=\mu_j \ovl{K_{ji}},
\qquad
\sum_{j=1}^m |K_{ij}| \leq 1,
\qquad
\sum_{i=1}^m \mu_i|K_{ij}| \leq \mu_j.
\end{equation}
Consequently, for any Banach space $X$ and any $1 \leq r \leq \infty$, the operator $(P_\pi S P_\pi) \ot \Id_X$ is a contraction of $\L^r(\Omega,X)$.
\end{lemma}

\begin{proof}
Since $S$ is self-adjoint on $\L^2(\Omega)$ and the functions $1_{E_i}$ are real, we have
$$
\mu_i K_{ij}
=\la S1_{E_j},1_{E_i}\ra_{\L^2}
=\la 1_{E_j},S1_{E_i}\ra_{\L^2}
=\ovl{\la S1_{E_i},1_{E_j}\ra_{\L^2}}
=\mu_j\ovl{K_{ji}}.
$$
Fix $i$ and choose $c_j \in \T$ with $c_jK_{ij}=|K_{ij}|$. The function $h \ov{\mathrm{def}}{=} \sum_j c_j 1_{E_j}$ satisfies $\norm{h}_{\L^\infty} \leq 1$, hence $\norm{Sh}_{\L^\infty} \leq 1$ and
$$
\sum_{j=1}^m |K_{ij}|
=\frac{1}{\mu_i}\int_{E_i} Sh \d\mu
\leq 1.
$$
The third inequality follows from the first two, since $\sum_i \mu_i|K_{ij}|=\mu_j\sum_i|K_{ji}| \leq \mu_j$.

Let $x=(x_1,\ldots,x_m) \in X^m$ and $1 \leq r < \infty$. By the triangle inequality and H\"older's inequality with respect to the weights $|K_{ij}|$, whose sum over $j$ is at most $1$, we have
$$
\Bnorm{\sum_{j=1}^m K_{ij}x_j}^r
\leq \bigg(\sum_{j=1}^m |K_{ij}|\norm{x_j}\bigg)^r
\leq \sum_{j=1}^m |K_{ij}|\norm{x_j}^r.
$$
Multiplying by $\mu_i$, summing over $i$ and using the third inequality of \eqref{matrix-properties}, we obtain
$$
\sum_{i=1}^m \mu_i \Bnorm{\sum_{j=1}^m K_{ij}x_j}^r
\leq \sum_{j=1}^m \bigg(\sum_{i=1}^m \mu_i |K_{ij}|\bigg)\norm{x_j}^r
\leq \sum_{j=1}^m \mu_j \norm{x_j}^r.
$$
The case $r=\infty$ follows from the second inequality of \eqref{matrix-properties}. Since $P_\pi \ot \Id_X$ is a contraction onto a space isometric to $\ell^r_m(\mu_\pi,X)$, on which $(P_\pi SP_\pi) \ot \Id_X$ acts by the matrix $K$, the proof is complete.
\end{proof}

\begin{prop}
\label{prop:Bochner-extension}
Let $(T_t)_{t \geq 0}$ be a symmetric contraction semigroup on $(\Omega,\mu)$, let $X$ be a Banach space and let $1 < r < \infty$. For any $t \geq 0$, the operator $T_t \ot \Id_X$ defined on $\L^r(\Omega) \ot X$ extends to a contraction $T_{t,X}$ of $\L^r(\Omega,X)$, and $(T_{t,X})_{t \geq 0}$ is a strongly continuous semigroup. These extensions are consistent for different values of $r$.
\end{prop}

\begin{proof}
Let $S$ be a symmetric contraction and let $f=\sum_k f_k \ot x_k \in \L^r(\Omega) \ot X$. For any $\pi \in \Pi$, we have
$$
\norm{P_\pi S P_\pi f_k-Sf_k}_{\L^r}
\leq \norm{P_\pi S(P_\pi f_k-f_k)}_{\L^r}+\norm{(P_\pi-\Id)Sf_k}_{\L^r}
\xrightarrow[\pi]{} 0.
$$
Hence $((P_\pi SP_\pi) \ot \Id_X)f \to (S \ot \Id_X)f$ in $\L^r(\Omega,X)$ and Lemma \ref{lemma:compression} gives $\norm{(S \ot \Id_X)f}_{\L^r(\Omega,X)} \leq \norm{f}_{\L^r(\Omega,X)}$. Since $\L^r(\Omega) \ot X$ is dense in $\L^r(\Omega,X)$, the first assertion follows with $S=T_t$, and the semigroup law holds on the dense subspace $\L^r(\Omega) \ot X$.

For the strong continuity, it suffices by density and contractivity to show that $\norm{T_tf-f}_{\L^r} \to 0$ as $t \to 0^+$ for any $f \in \L^1(\Omega) \cap \L^\infty(\Omega)$. Put $h_t \ov{\mathrm{def}}{=} T_tf-f$. If $r > 2$, we have by H\"older's inequality
$$
\norm{h_t}_{\L^r}
\leq \norm{h_t}_{\L^2}^{\frac{2}{r}}\norm{h_t}_{\L^\infty}^{1-\frac{2}{r}}
\leq \norm{h_t}_{\L^2}^{\frac{2}{r}}\big(2\norm{f}_{\L^\infty}\big)^{1-\frac{2}{r}}.
$$
If $r < 2$, we let $\theta \ov{\mathrm{def}}{=} 2-\frac{2}{r} \in (0,1)$, so that $\frac{1}{r}=\frac{1-\theta}{1}+\frac{\theta}{2}$, and we obtain $\norm{h_t}_{\L^r} \leq (2\norm{f}_{\L^1})^{1-\theta}\norm{h_t}_{\L^2}^{\theta}$. In both cases the strong continuity on $\L^2(\Omega)$ gives the claim. The consistency is clear on $(\L^r(\Omega) \cap \L^{r'}(\Omega)) \ot X$, which is dense in $\L^r(\Omega,X) \cap \L^{r'}(\Omega,X)$ for the norm $\norm{\cdot}_{\L^r}+\norm{\cdot}_{\L^{r'}}$, since it contains the simple functions with supports of finite measure.
\end{proof}

We denote by $A_X$ the negative generator of $(T_{t,X})_{t \geq 0}$ on $\L^p(\Omega,X)$. Each $T_t$ is also a contractively regular operator in the sense of \cite[Section 1]{Xu15}, which gives another proof of the contractivity of $T_{t,X}$. The compressions above will also be used in the proof of Theorem \ref{thm:rays}. We put
\begin{equation}
\label{def-Dp}
\cal{D}_p
\ov{\mathrm{def}}{=} (\L^p(\Omega) \cap \L^2(\Omega)) \ot X
\quad \text{and} \quad
\cal{D}_{p^*}
\ov{\mathrm{def}}{=} (\L^{p^*}(\Omega) \cap \L^2(\Omega)) \ot X^*,
\end{equation}
algebraic tensor products. They are dense subspaces of $\L^p(\Omega,X)$ and of $\L^{p^*}(\Omega,X^*)$.

\begin{lemma}
\label{lemma:P0}
Let $P_0$ be the orthogonal projection of $\L^2(\Omega)$ onto $\ker A$. For any $f=\sum_k f_k \ot x_k \in \cal{D}_p$, the function $(P_0 \ot \Id_X)f=\sum_k (P_0f_k) \ot x_k$ belongs to $\L^p(\Omega,X)$ and
$$
\norm{(P_0 \ot \Id_X)f}_{\L^p(\Omega,X)} \leq \norm{f}_{\L^p(\Omega,X)}.
$$
Hence $P_0 \ot \Id_X$ extends to a contraction $P_{0,X}$ of $\L^p(\Omega,X)$.
\end{lemma}

\begin{proof}
By the spectral theorem, we have $T_tu \to P_0u$ in $\L^2(\Omega)$ as $t \to \infty$ for any $u \in \L^2(\Omega)$, since $\e^{-t\lambda} \to 1_{\{0\}}(\lambda)$ boundedly. Hence $T_{t,X}f \to (P_0 \ot \Id_X)f$ in $\L^2(\Omega,X)$. We can choose $t_n \to \infty$ such that this convergence holds almost everywhere. By Fatou's lemma and Proposition \ref{prop:Bochner-extension}, we obtain $\norm{(P_0 \ot \Id_X)f}_{\L^p} \leq \liminf_n \norm{T_{t_n,X}f}_{\L^p} \leq \norm{f}_{\L^p}$.
\end{proof}

\subsection{Spectral multipliers, sectorial operators and holomorphic semigroups}
\label{subsec:sectorial}

Let $m \co [0,\infty) \to \Cbb$ be a bounded Borel function. For $f=\sum_k f_k \ot x_k \in \cal{D}_p$, we put $m(A)^0_Xf \ov{\mathrm{def}}{=} \sum_k (m(A)f_k) \ot x_k \in \L^2(\Omega,X)$. For $g=\sum_l g_l \ot y_l \in \cal{D}_{p^*}$, we have
\begin{equation}
\label{pairing-spectral}
[m(A)^0_Xf,g]
=\sum_{k,l} \la x_k,y_l\ra \int_{[0,\infty)} m \d\mu_{f_k,g_l}.
\end{equation}

\begin{lemma}
\label{lemma:extension}
Let $X$ be a Banach space and let $m \co [0,\infty) \to \Cbb$ be a bounded Borel function. Suppose that there exists $K \geq 0$ such that $|[m(A)^0_Xf,g]| \leq K\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}$ for any $f \in \cal{D}_p$ and any $g \in \cal{D}_{p^*}$. Then $m(A)^0_X f \in \L^p(\Omega,X)$ and $\norm{m(A)^0_Xf}_{\L^p(\Omega,X)} \leq K\norm{f}_{\L^p(\Omega,X)}$ for any $f \in \cal{D}_p$. Consequently, $m(A)^0_X$ extends uniquely to a bounded operator $m(A)_X$ on $\L^p(\Omega,X)$ with $\norm{m(A)_X} \leq K$. Moreover, $m(A)^0_X$ maps $\cal{D}_p$ into $\cal{D}_p$.
\end{lemma}

\begin{proof}
Let $f \in \cal{D}_p$ and $F \ov{\mathrm{def}}{=} m(A)^0_Xf$. The function $F$ takes its values in the finite-dimensional subspace $X_0$ spanned by the $x_k$. Let $E \subset \Omega$ be a set of finite measure and $n \in \N$. We put $F_n \ov{\mathrm{def}}{=} 1_{E \cap \{\norm{F} \leq n\}} F$, which belongs to $\L^p(\Omega,X)$. Let $g=\sum_l 1_{G_l} \ot y_l$ be a simple function with $\mu(G_l) < \infty$ and $\norm{g}_{\L^{p^*}(\Omega,X^*)} \leq 1$. The function $g_n \ov{\mathrm{def}}{=} 1_{E \cap \{\norm{F} \leq n\}}g$ belongs to $\cal{D}_{p^*}$ and $\norm{g_n}_{\L^{p^*}} \leq 1$. Hence
$$
|[F_n,g]|
=|[F,g_n]|
\leq K\norm{f}_{\L^p(\Omega,X)}.
$$
By \eqref{norming} and the remark which follows it, we deduce that $\norm{F_n}_{\L^p(\Omega,X)} \leq K\norm{f}_{\L^p(\Omega,X)}$. Letting $n \to \infty$ and $E \uparrow \Omega$ along an exhausting sequence, the monotone convergence theorem gives the first assertion. Writing $F=\sum_j F^j e_j$ in a basis $(e_j)$ of $X_0$, the coordinates $F^j$ belong to $\L^p(\Omega) \cap \L^2(\Omega)$ by the equivalence of norms on $X_0$, so that $F \in \cal{D}_p$.
\end{proof}

We call $m(A)_X$ the spectral multiplier associated with $m$. Suppose that $m_1(A)^0_X$ and $m_2(A)^0_X$ satisfy the assumption of Lemma \ref{lemma:extension}. By the last assertion of Lemma \ref{lemma:extension}, we have $m_2(A)^0_X\cal{D}_p \subset \cal{D}_p$. For $f \in \cal{D}_p$, the spectral theorem gives
$$
(m_1m_2)(A)^0_Xf
=m_1(A)^0_X\big(m_2(A)^0_Xf\big)
=m_1(A)_Xm_2(A)_Xf.
$$ Hence $(m_1m_2)(A)^0_X$ satisfies the assumption of Lemma \ref{lemma:extension} with $K=\norm{m_1(A)_X}\norm{m_2(A)_X}$, and $(m_1m_2)(A)_X=m_1(A)_Xm_2(A)_X$. For instance, $T_{t,X}=(\e^{-t\cdot})(A)_X$ for $t \geq 0$ and $P_{0,X}=1_{\{0\}}(A)_X$.

Recall that a closed operator $B$ on a Banach space $Y$ is sectorial of angle $\omega \in [0,\pi)$ if $\sigma(B) \subset \ovl{\Sigma_\omega}$ and if for any $\omega' \in (\omega,\pi)$ we have $\sup\{\norm{\lambda(\lambda-B)^{-1}} : \lambda \notin \ovl{\Sigma_{\omega'}}\} < \infty$. The infimum $\omega(B)$ of such angles is the angle of sectoriality, see \cite[Definition 10.1.1 p.~360]{HvNVW17} for an equivalent definition. If $Y$ is reflexive, then $B$ is densely defined and $Y=\ker B \oplus \ovl{\Ran B}$ \cite[Proposition 10.1.9 p.~367]{HvNVW17}. For $\theta \in (0,\pi)$, we denote by $\H^\infty(\Sigma_\theta)$ the algebra of bounded holomorphic functions on $\Sigma_\theta$ and by $\H^\infty_0(\Sigma_\theta)$ the subspace of functions $m$ satisfying $|m(\lambda)| \leq C\min\{|\lambda|^s,|\lambda|^{-s}\}$ for some $C,s > 0$. If $\theta > \omega(B)$, the Dunford calculus $m(B) \ov{\mathrm{def}}{=} \frac{1}{2\pi\i}\int_{\partial \Sigma_\nu} m(\lambda)(\lambda-B)^{-1} \d\lambda$, $\omega(B) < \nu < \theta$, where $\partial\Sigma_\nu$ is oriented downwards, is well-defined for $m \in \H^\infty_0(\Sigma_\theta)$ \cite[Theorem 10.2.2 p.~370]{HvNVW17}. Equivalently to \cite[Definition 10.2.10 p.~379]{HvNVW17}, where the test functions are those of $\H^1(\Sigma_\theta) \cap \H^\infty(\Sigma_\theta)$, $B$ has a bounded $\H^\infty(\Sigma_\theta)$-calculus if there exists $C \geq 0$ such that $\norm{m(B)} \leq C\norm{m}_{\H^\infty(\Sigma_\theta)}$ for any $m \in \H^\infty_0(\Sigma_\theta)$. Finally, if $\omega \in [0,\frac{\pi}{2})$, a sectorial operator $B$ of angle $\omega$ is the negative generator of a bounded holomorphic semigroup on $\Sigma_{\frac{\pi}{2}-\omega}$, and conversely \cite[Proposition 3.4.4]{Haa06}, see also \cite[Theorem G.5.2 p.~537]{HvNVW17}.

The next lemma gives the sectoriality of $A_X$ and the compatibility of the calculi from bounds on resolvent multipliers. For $\mu \in \Cbb \backslash (-\infty,0]$, we let $r_\mu(\lambda) \ov{\mathrm{def}}{=} \frac{\mu}{\mu+\lambda}$ for $\lambda \geq 0$.

\begin{lemma}
\label{lemma:sectorial}
Let $X$ be a Banach space and let $\omega \in [0,\pi)$. Suppose that for any $\omega' \in (\omega,\pi)$ there exists $M_{\omega'} \geq 0$ such that $r_\mu(A)^0_X$ satisfies the assumption of Lemma \ref{lemma:extension} with $K=M_{\omega'}$ for any $\mu \in \Sigma_{\pi-\omega'}$. Then $A_X$ is sectorial with $\omega(A_X) \leq \omega$, and $\mu(\mu+A_X)^{-1}=r_\mu(A)_X$ for any $\mu \in \Sigma_{\pi-\omega}$. Moreover, for any $\theta \in (\omega,\pi)$ and any $m \in \H^\infty_0(\Sigma_\theta)$, the operator $m(A_X)$ coincides with the spectral multiplier $m(A)_X$, where we put $m(0) \ov{\mathrm{def}}{=} 0$.
\end{lemma}

\begin{proof}
For $\mu > 0$, we have $\mu(\mu+A_X)^{-1}=\int_0^\infty \mu\e^{-\mu t}T_{t,X} \d t$ since $-A_X$ generates a contraction semigroup. On $\cal{D}_p$, the scalar identity $\frac{\mu}{\mu+\lambda}=\int_0^\infty \mu \e^{-\mu t}\e^{-t\lambda} \d t$ and Fubini's theorem show that this operator coincides with $r_\mu(A)^0_X$. Fix $\omega' \in (\omega,\pi)$ and let $U$ be the set of $\mu \in \Sigma_{\pi-\omega'}$ such that $-\mu$ belongs to the resolvent set of $A_X$ and $\mu(\mu+A_X)^{-1}=r_\mu(A)_X$. We have just seen that $(0,\infty) \subset U$.

We first show that if $\mu \in \Sigma_{\pi-\omega'}$ and if $-\mu$ belongs to the resolvent set of $A_X$, then $\mu \in U$. Let $\mu_0 > 0$ and $f \in \cal{D}_p$. By the scalar identity $\frac{1}{\mu+\lambda}=\frac{1}{\mu_0+\lambda}\big(1+\frac{\mu_0-\mu}{\mu+\lambda}\big)$ and the multiplicativity on $\cal{D}_p$, the function $h \ov{\mathrm{def}}{=} \mu^{-1}r_\mu(A)_Xf$ satisfies
$$
h=(\mu_0+A_X)^{-1}\big(f+(\mu_0-\mu)h\big).
$$
Hence $h \in \dom A_X$ and $(\mu_0+A_X)h=f+(\mu_0-\mu)h$, that is $(\mu+A_X)h=f$. By density, boundedness of $r_\mu(A)_X$ and closedness of $A_X$, we obtain $(\mu+A_X)\mu^{-1}r_\mu(A)_Xf=f$ for any $f \in \L^p(\Omega,X)$. Since $\mu+A_X$ is injective, the claim follows.

Now, the set $U$ is open in $\Sigma_{\pi-\omega'}$ since the resolvent set is open, and it is closed in $\Sigma_{\pi-\omega'}$. Indeed, let $\mu_n \in U$ with $\mu_n \to \mu \in \Sigma_{\pi-\omega'}$. Then $\norm{(\mu_n+A_X)^{-1}} \leq \frac{M_{\omega'}}{|\mu_n|} \leq \frac{2M_{\omega'}}{|\mu|}$ for large $n$. By \cite[Lemma G.1.1 p.~519]{HvNVW17}, the open disc of center $-\mu_n$ and radius $\frac{|\mu|}{2M_{\omega'}}$ is contained in the resolvent set of $A_X$, and it contains $-\mu$ for large $n$. By the previous paragraph, $\mu \in U$. By connectedness, $U=\Sigma_{\pi-\omega'}$. Since $\omega'$ is arbitrary, we conclude that $\sigma(A_X) \subset \ovl{\Sigma_\omega}$ and that $\sup\{\norm{\lambda(\lambda-A_X)^{-1}} : \lambda \notin \ovl{\Sigma_{\omega'}}\} \leq M_{\omega'}$, with $\lambda=-\mu$.

Finally, let $m \in \H^\infty_0(\Sigma_\theta)$ and $\omega < \nu < \theta$. For $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$, Fubini's theorem, which applies since $\int_{\partial\Sigma_\nu} |m(\lambda)| \frac{|\d\lambda|}{|\lambda|} < \infty$, and \eqref{pairing-spectral} applied to $\frac{1}{\lambda-\cdot}=\lambda^{-1}r_{-\lambda}$ give
$$
[m(A_X)f,g]
=\sum_{k,l}\la x_k,y_l\ra \int_{[0,\infty)} \bigg(\frac{1}{2\pi\i}\int_{\partial\Sigma_\nu} \frac{m(\lambda)}{\lambda-t}\d\lambda\bigg) \d\mu_{f_k,g_l}(t).
$$
By Cauchy's theorem, the inner integral is equal to $m(t)$ for $t > 0$, and to $0$ for $t=0$ because of the decay of $m$ at $0$ and at $\infty$. Hence $[m(A_X)f,g]=[m(A)^0_Xf,g]$. In particular, $m(A)^0_X$ satisfies the assumption of Lemma \ref{lemma:extension} with $K=\norm{m(A_X)}$, so that $m(A)_X$ is well-defined, and by \eqref{norming}, we conclude that $m(A_X)f=m(A)_Xf$.
\end{proof}

For $\theta \in (0,\frac{\pi}{2})$ and $J \geq 0$, we denote by $\H^\infty_J(\Sigma_\theta)$ the class of functions $m \in \H^\infty(\Sigma_\theta)$ satisfying a Mihlin--H\"ormander condition of order $J$ on the boundary of $\Sigma_\theta$, denoted by $\H^\infty(S_\theta;J)$ in \cite[Section 1]{CaD17}. Precisely, fix a smooth function $\chi \co \R \to [0,1]$ supported in $(\frac{1}{4},4)$ and equal to $1$ on $[\frac{1}{2},2]$, and put
$$
\norm{m}_{\theta,J}
\ov{\mathrm{def}}{=} \sup_{R > 0} \norm{\chi(\cdot) m(\e^{\i\theta}R\,\cdot)}_{\H^J(\R)}+\sup_{R > 0} \norm{\chi(\cdot) m(\e^{-\i\theta}R\,\cdot)}_{\H^J(\R)},
$$
where $\H^J(\R)$ is the $\L^2$-Sobolev space of order $J$ and $m$ also denotes the nontangential boundary values. The value $m(0)$ is assigned separately.

\section{A martingale value function}
\label{sec:envelope}

In this section, $X$ is a Banach space, $Z=X \times X^*$ and $b$, $\Phi$ are defined in \eqref{eq:energy}. A finite pair starting at $z=(x,y) \in Z$ is a pair $(F,G)$ of martingales $(F_k)_{k=0}^N$ and $(G_k)_{k=0}^N$ with values in $X$ and $X^*$, defined on the same finite filtered probability space $(\Omega,P,(\F_k)_{k=0}^N)$, such that $F_0=x$ and $G_0=y$. We allow $N=0$. Since all the quantities below are invariant under the isomorphisms of finite filtered probability spaces, we may suppose that $\Omega$ is a finite subset of $\N$. Note that these quantities depend on the filtration, and not only on the distribution of $(F,G)$. We put $Z_k \ov{\mathrm{def}}{=} (F_k,G_k)$, $\d F_k \ov{\mathrm{def}}{=} F_k-F_{k-1}$, $\d G_k \ov{\mathrm{def}}{=} G_k-G_{k-1}$ and $\d Z_k \ov{\mathrm{def}}{=} (\d F_k,\d G_k)$. We define the conditional covariations and the cost by
\begin{equation}
\label{eq:covariation}
\gamma_k
\ov{\mathrm{def}}{=} \E\big(\la \d F_k,\d G_k\ra \, | \, \F_{k-1}\big)
\quad \text{and} \quad
\cal{C}(F,G)
\ov{\mathrm{def}}{=} \sum_{k=1}^N \E|\gamma_k|.
\end{equation}
For any $k \geq 1$ and any atom $D$ of $\F_{k-1}$, the function $Z_{k-1}$ is constant on $D$ and equal to $\E(Z_k \, | \, D) \ov{\mathrm{def}}{=} \frac{1}{P(D)}\E(1_DZ_k)$. Consequently, the expansion \eqref{expansion-b} gives
\begin{equation}
\label{conditional-b}
\E\big(b(Z_k) \, | \, D\big)-b(Z_{k-1})
=\E\big(\la \d F_k,G_{k-1}\ra+\la F_{k-1},\d G_k\ra+b(\d Z_k) \, | \, D\big)
=\gamma_k|_D,
\end{equation}
where we used that $F_{k-1}$ and $G_{k-1}$ are constant on $D$ and that $\E(\d F_k \, | \, D)=0$ and $\E(\d G_k \, | \, D)=0$.

\begin{lemma}
\label{lemma:cost-bound}
Let $X$ be a $\UMD$ space. For any finite pair $(F,G)$, we have
\begin{equation}
\label{eq:gamma-bound}
\cal{C}(F,G)
\leq \beta_{p,X}\norm{F_N}_{\L^p(\Omega,X)}\norm{G_N}_{\L^{p^*}(\Omega,X^*)}
\leq \beta_{p,X}\E\Phi(Z_N).
\end{equation}
\end{lemma}

\begin{proof}
For any $1 \leq k \leq N$, we put $v_k \ov{\mathrm{def}}{=} \frac{\ovl{\gamma_k}}{|\gamma_k|}$ on $\{\gamma_k \neq 0\}$ and $v_k \ov{\mathrm{def}}{=} 1$ elsewhere. Then $v_k$ is $\F_{k-1}$-measurable, $|v_k|=1$ and $v_k\gamma_k=|\gamma_k|$. We write $G_N=G_0+\sum_{j=1}^N \d G_j$ and we compute $\E\la v_k \d F_k, \cdot\ra$ on each term. First, we have $\E\la v_k\d F_k,G_0\ra=\la \E(v_k\E(\d F_k \, | \, \F_{k-1})),G_0\ra=0$. If $j < k$, the function $\d G_j$ is $\F_{k-1}$-measurable, so that
$$
\E\la v_k\d F_k,\d G_j\ra
=\E\big\la v_k\E(\d F_k \, | \, \F_{k-1}),\d G_j\big\ra
=0.
$$
If $j > k$, the function $v_k\d F_k$ is $\F_{j-1}$-measurable and we obtain in the same way
$$
\E\la v_k\d F_k,\d G_j\ra
=\E\la v_k\d F_k,\E(\d G_j \, | \, \F_{j-1})\ra
=0.
$$
Finally, $\E\la v_k\d F_k,\d G_k\ra=\E(v_k\gamma_k)=\E|\gamma_k|$. Summing over $k$, we obtain
\begin{align*}
\cal{C}(F,G)
&=\E\Big\la \sum_{k=1}^N v_k\d F_k,G_N\Big\ra
\leq \Bnorm{\sum_{k=1}^N v_k\d F_k}_{\L^p(\Omega,X)}\norm{G_N}_{\L^{p^*}(\Omega,X^*)} \\
&\ov{\eqref{UMD-predictable}}{\leq} \beta_{p,X}\norm{F_N}_{\L^p(\Omega,X)}\norm{G_N}_{\L^{p^*}(\Omega,X^*)}.
\end{align*}
The second inequality of \eqref{eq:gamma-bound} is Young's inequality $\alpha\gamma \leq \frac{\alpha^p}{p}+\frac{\gamma^{p^*}}{p^*}$ with $\alpha=\norm{F_N}_{\L^p}$ and $\gamma=\norm{G_N}_{\L^{p^*}}$.
\end{proof}

\begin{thm}
\label{thm:envelope}
Let $X$ be a Banach space.
\begin{enumerate}
\item Suppose that $X$ is $\UMD$ and let $0 < c \leq \frac{1}{\beta_{p,X}}$. For any $z \in Z$, put
\begin{equation}
\label{eq:envelope}
Q_c(z)
\ov{\mathrm{def}}{=} \inf\Big\{\E\Phi(Z_N)-c\,\cal{C}(F,G) : (F,G) \text{ finite pair starting at } z\Big\}.
\end{equation}
Then
\begin{equation}
\label{eq:growth}
(1-c\beta_{p,X})\Phi \leq Q_c \leq \Phi.
\end{equation}
The function $Q_c$ is continuous and Lipschitz on bounded sets, and we have $Q_c(\sigma x,\tau y)=Q_c(x,y)$ and $Q_c(s^{\frac{1}{p}}x,s^{\frac{1}{p^*}}y)=sQ_c(x,y)$ for any $(x,y) \in Z$, any $\sigma,\tau \in \T$ and any $s > 0$. For any $\lambda \in \T$, the function $Q_c-c\Re(\lambda b)$ is convex. In particular, $Q_c$ is convex. Moreover, $Q_c$ is the largest function $Q \co Z \to \R$ such that $Q \leq \Phi$ and such that $Q-c\Re(\lambda b)$ is convex for any $\lambda \in \T$.
\item Conversely, suppose that there exist $C,c > 0$ and a function $Q \co Z \to \R$ with $0 \leq Q \leq C\Phi$ such that $Q-c\Re(\lambda b)$ is convex for any $\lambda \in \T$. Then $X$ is $\UMD$ and $\beta_{p,X} \leq \frac{C}{c}$.
\item In particular, if $X$ is $\UMD$, then $\frac{1}{\beta_{p,X}}$ is the largest constant $c > 0$ for which there exists a function $Q \co Z \to \R$ with $0 \leq Q \leq \Phi$ such that $Q-c\Re(\lambda b)$ is convex for any $\lambda \in \T$, and $Q_{1/\beta_{p,X}}$ is such a function.
\end{enumerate}
\end{thm}

\begin{proof}
1. The upper bound in \eqref{eq:growth} is obtained with the pair with $N=0$. Let $(F,G)$ be a finite pair starting at $z$. Since $\Phi$ is convex and continuous and $\E Z_N=z$, Jensen's inequality gives $\E\Phi(Z_N) \geq \Phi(z)$. Using Lemma \ref{lemma:cost-bound} and $1-c\beta_{p,X} \geq 0$, we obtain
$$
\E\Phi(Z_N)-c\,\cal{C}(F,G)
\ov{\eqref{eq:gamma-bound}}{\geq} (1-c\beta_{p,X})\E\Phi(Z_N)
\geq (1-c\beta_{p,X})\Phi(z).
$$
Taking the infimum gives the lower bound in \eqref{eq:growth}. In particular, $Q_c$ is real-valued.

For $\sigma,\tau \in \T$, the map $(F,G) \mapsto (\sigma F,\tau G)$ is a bijection from the finite pairs starting at $(x,y)$ onto the finite pairs starting at $(\sigma x,\tau y)$. It preserves $\E\Phi(Z_N)$ and, since
$$
\E\big(\la \sigma \d F_k,\tau\d G_k\ra \, | \, \F_{k-1}\big)=\sigma\tau\gamma_k,
$$
it preserves the cost. Hence $Q_c(\sigma x,\tau y)=Q_c(x,y)$. In the same way, the map $(F,G) \mapsto (s^{\frac{1}{p}}F,s^{\frac{1}{p^*}}G)$ multiplies $\E\Phi(Z_N)$ by $s$ and the cost by $s^{\frac{1}{p}+\frac{1}{p^*}}=s$, which gives the homogeneity.

We now prove the main inequality. Let $z_1,\ldots,z_m \in Z$, let $\alpha_1,\ldots,\alpha_m > 0$ with $\sum_j\alpha_j=1$ and put $z \ov{\mathrm{def}}{=} \sum_j \alpha_jz_j$. We claim that
\begin{equation}
\label{eq:glue}
\sum_{j=1}^m \alpha_j Q_c(z_j)-Q_c(z)
\geq c\,\bigg|\sum_{j=1}^m \alpha_jb(z_j)-b(z)\bigg|.
\end{equation}
Let $\delta > 0$. For each $j$, choose a finite pair $(F^{(j)},G^{(j)})$ starting at $z_j$ and defined on a finite filtered probability space $(\Omega_j,P_j,(\F_k^{(j)})_{k=0}^{N_j})$, such that $\E_j\Phi(Z^{(j)}_{N_j})-c\,\cal{C}(F^{(j)},G^{(j)}) \leq Q_c(z_j)+\delta$. Adding increments equal to zero, we may suppose that $N_j=N$ for any $j$. Let $\Omega$ be the disjoint union of the $\Omega_j$, with $P(\omega)=\alpha_jP_j(\omega)$ for $\omega \in \Omega_j$. We put $\F_0=\{\emptyset,\Omega\}$ and, for $0 \leq k \leq N$, we let $\F_{k+1}$ be the $\sigma$-algebra of the sets $\bigcup_j D_j$ with $D_j \in \F_k^{(j)}$. We define $F_0=x$, $G_0=y$ and $F_{k+1}=F^{(j)}_k$, $G_{k+1}=G^{(j)}_k$ on $\Omega_j$. Since $\F_1$ is generated by the partition $\{\Omega_1,\ldots,\Omega_m\}$ and $\E(F_1)=\sum_j\alpha_jx_j=x$, the pair $(F,G)$ is a finite pair starting at $z$, with $N+1$ steps. By \eqref{conditional-b} with $k=1$, its first conditional covariation is
$$
\gamma_1
=\sum_{j=1}^m \alpha_jb(z_j)-b(z).
$$
For $k \geq 1$, the restriction of $\gamma_{k+1}$ to $\Omega_j$ is the $k$-th conditional covariation of $(F^{(j)},G^{(j)})$. Consequently, we have
$$
\cal{C}(F,G)
=\bigg|\sum_{j=1}^m \alpha_jb(z_j)-b(z)\bigg|+\sum_{j=1}^m \alpha_j\,\cal{C}(F^{(j)},G^{(j)})
\quad \text{and} \quad
\E\Phi(Z_{N+1})
=\sum_{j=1}^m \alpha_j\E_j\Phi(Z^{(j)}_N).
$$
We deduce that
$$
Q_c(z)
\leq \E\Phi(Z_{N+1})-c\,\cal{C}(F,G)
\leq \sum_{j=1}^m \alpha_jQ_c(z_j)+\delta-c\,\bigg|\sum_{j=1}^m \alpha_jb(z_j)-b(z)\bigg|.
$$
Letting $\delta \to 0$, we obtain \eqref{eq:glue}. Let $\lambda \in \T$. Since $|w| \geq \Re(\lambda w)$ for any $w \in \Cbb$, \eqref{eq:glue} gives
$$
\sum_{j=1}^m \alpha_j\big(Q_c-c\Re(\lambda b)\big)(z_j)
\geq \big(Q_c-c\Re(\lambda b)\big)(z).
$$
This is the convexity of $Q_c-c\Re(\lambda b)$. Averaging the convex functions $Q_c-c\Re(\lambda b)$ and $Q_c-c\Re(-\lambda b)$, we see that $Q_c$ is convex. Since $0 \leq Q_c \leq \Phi$ when $c\beta_{p,X} \leq 1$, the function $Q_c$ is bounded on bounded sets, hence continuous and Lipschitz on bounded sets by Lemma \ref{lemma:Lipschitz}.

Let $Q \co Z \to \R$ be a function such that $Q-c\Re(\lambda b)$ is convex for any $\lambda \in \T$. We show that for any finite pair $(F,G)$ starting at $z$, we have
\begin{equation}
\label{Bellman-induction}
c\,\cal{C}(F,G)
\leq \E Q(Z_N)-Q(z).
\end{equation}
Let $1 \leq k \leq N$ and let $D$ be an atom of $\F_{k-1}$. Choose $\lambda_D \in \T$ such that $\lambda_D\gamma_k|_D=|\gamma_k|_D|$. Since $Z_{k-1}|_D=\E(Z_k \, | \, D)$, Jensen's inequality for the convex function $Q-c\Re(\lambda_Db)$ and the finitely supported conditional distribution of $Z_k$ on $D$ gives
$$
\E\big(Q(Z_k) \, | \, D\big)-Q(Z_{k-1}|_D)
\geq c\Re\Big(\lambda_D\big(\E(b(Z_k) \, | \, D)-b(Z_{k-1}|_D)\big)\Big)
\ov{\eqref{conditional-b}}{=} c\Re(\lambda_D\gamma_k|_D)
=c|\gamma_k|_D|.
$$
Multiplying by $P(D)$, summing over the atoms $D$ of $\F_{k-1}$ and then over $k$, we obtain \eqref{Bellman-induction} by telescoping. If moreover $Q \leq \Phi$, then \eqref{Bellman-induction} gives $Q(z) \leq \E\Phi(Z_N)-c\,\cal{C}(F,G)$, and taking the infimum we obtain $Q \leq Q_c$. This proves the maximality of $Q_c$.

2. Let $Q$ be as in the statement and let $(F,G)$ be a finite pair. By \eqref{Bellman-induction} and $Q(Z_0) \geq 0$, we have $c\,\cal{C}(F,G) \leq C\E\Phi(Z_N)$. For $u > 0$, the pair $(uF,u^{-1}G)$ has the same cost. Applying the previous inequality to this pair, we obtain
$$
c\,\cal{C}(F,G)
\leq C\bigg(\frac{u^p}{p}\norm{F_N}_{\L^p}^p+\frac{u^{-p^*}}{p^*}\norm{G_N}_{\L^{p^*}}^{p^*}\bigg).
$$
If $F_N=0$ then $F=0$ and $\cal{C}(F,G)=0$. The same holds if $G_N=0$. Otherwise, the choice $u=\big(\norm{G_N}_{\L^{p^*}}^{p^*}\norm{F_N}_{\L^p}^{-p}\big)^{\frac{1}{p+p^*}}$ gives $u^p\norm{F_N}_{\L^p}^p=u^{-p^*}\norm{G_N}_{\L^{p^*}}^{p^*}=\norm{F_N}_{\L^p}\norm{G_N}_{\L^{p^*}}$, because $\frac{pp^*}{p+p^*}=1$. Hence
\begin{equation}
\label{cost-product}
c\,\cal{C}(F,G)
\leq C\norm{F_N}_{\L^p(\Omega,X)}\norm{G_N}_{\L^{p^*}(\Omega,X^*)}.
\end{equation}
Now let $(F_k)_{k=0}^N$ be an $X$-valued martingale on a finite filtered probability space and let $(v_k)_{k=1}^N$ be predictable with $|v_k| \leq 1$. Let $\xi \in \L^{p^*}(\Omega,\F_N,X^*)$ and put $G_k \ov{\mathrm{def}}{=} \E(\xi \, | \, \F_k)$. The computation of the proof of Lemma \ref{lemma:cost-bound} gives $\E\la v_k\d F_k,G_N\ra=\E(v_k\gamma_k)$, where $\gamma_k$ is the conditional covariation of $(F,G)$. Hence
$$
\bigg|\E\Big\la \sum_{k=1}^N v_k\d F_k,\xi\Big\ra\bigg|
\leq \sum_{k=1}^N \E|\gamma_k|
=\cal{C}(F,G)
\ov{\eqref{cost-product}}{\leq} \frac{C}{c}\norm{F_N}_{\L^p(\Omega,X)}\norm{\xi}_{\L^{p^*}(\Omega,X^*)}.
$$
Since $\sum_k v_k\d F_k$ is $\F_N$-measurable, taking the supremum over $\xi$ in the unit ball and using \eqref{norming} on the finite measure space $(\Omega,\F_N,P)$, we obtain \eqref{UMD-predictable} with $\beta=\frac{C}{c}$. By Proposition \ref{prop:beta-predictable}, $X$ is $\UMD$ and $\beta_{p,X} \leq \frac{C}{c}$.

3. If $0 \leq Q \leq \Phi$ and $Q-c\Re(\lambda b)$ is convex for any $\lambda \in \T$, then $c \leq \frac{1}{\beta_{p,X}}$ by 2. Conversely, \eqref{eq:growth} with $c=\frac{1}{\beta_{p,X}}$ gives $0 \leq Q_{1/\beta_{p,X}} \leq \Phi$.
\end{proof}

\begin{remark}
\normalfont
Theorem \ref{thm:envelope} is a dual counterpart of Burkholder's characterization of the $\UMD$ property by zigzag-concave functions $u$ on $X \times X$ such that $u(x,y) \geq \norm{y}^p-\beta^p\norm{x}^p$, where the infimum of the admissible $\beta$ is also $\beta_{p,X}$ \cite[Theorem 4.5.6 p.~332]{HvNVW16}, see also \cite{Bur84}. In Theorem \ref{thm:envelope}, the martingale transform is not compared with the original martingale but tested against an $X^*$-valued martingale, and the extremal problem has the structure of the Bellman functions of \cite{NaT97}. Inequality \eqref{eq:glue} means that the Jensen gaps of $Q_c$ dominate $c$ times the modulus of the Jensen gaps of the bilinear form $b$. For predictable multipliers with values in other convex sets of scalars, see \cite{Yar18}.
\end{remark}

\begin{cor}
\label{cor:subgradients}
Let $X$ be a $\UMD$ space and $0 < c \leq \frac{1}{\beta_{p,X}}$. For any $z,w \in Z$, any $\xi \in \partial Q_c(z)$ and any $\eta \in \partial Q_c(w)$, we have
\begin{equation}
\label{eq:subgradient}
(\xi-\eta)[z-w]
\geq 2c|b(z-w)|.
\end{equation}
\end{cor}

\begin{proof}
Let $\lambda \in \T$ and put $B_\lambda \ov{\mathrm{def}}{=} \Re(\lambda b)$. By \eqref{expansion-b}, the function $B_\lambda$ is a continuous real quadratic form, Fr\'echet differentiable with
\begin{equation}
\label{derivative-B}
\D B_\lambda(z)[h]
=\Re\big(\lambda(\la x,h_2\ra+\la h_1,y\ra)\big),
\quad z=(x,y),\ h=(h_1,h_2).
\end{equation}
If $\xi \in \partial Q_c(z)$, then $\xi-c\D B_\lambda(z) \in \partial(Q_c-cB_\lambda)(z)$. This is the sum rule for the subdifferential of the sum of a convex function and a Fr\'echet differentiable function, and we give the short proof since $B_\lambda$ is not convex. Put $g \ov{\mathrm{def}}{=} Q_c-cB_\lambda$, which is convex by Theorem \ref{thm:envelope}, and let $h \in Z$. For $t > 0$, we have $Q_c(z+th)-Q_c(z) \geq t\xi[h]$, hence the right directional derivative of $g$ at $z$ in the direction $h$ satisfies
$$
g'(z,h)
=\lim_{t \to 0^+}\frac{Q_c(z+th)-Q_c(z)}{t}-c\D B_\lambda(z)[h]
\geq \big(\xi-c\D B_\lambda(z)\big)[h].
$$
Since the function $t \mapsto \frac{g(z+th)-g(z)}{t}$ is nondecreasing on $(0,\infty)$ by convexity, we deduce that $g(z+h)-g(z) \geq g'(z,h) \geq (\xi-c\D B_\lambda(z))[h]$, which is the claim. The same holds at $w$ with $\eta$. By the monotonicity \eqref{monotone} of the subdifferential of $Q_c-cB_\lambda$, we obtain
$$
(\xi-\eta)[z-w]
\geq c\big(\D B_\lambda(z)-\D B_\lambda(w)\big)[z-w]
\ov{\eqref{derivative-B}}{=} 2c\Re\big(\lambda b(z-w)\big).
$$
Taking the supremum over $\lambda \in \T$ gives \eqref{eq:subgradient}.
\end{proof}

\begin{example}
\normalfont
\label{ex:Hilbert}
Let $X$ be a Hilbert space and $p=2$. Then $\beta_{2,X}=1$ by Proposition \ref{prop:beta-predictable}, and we claim that $Q_c=\Phi$ for any $0 < c \leq 1$. Let $(F,G)$ be a finite pair starting at $z$. Since $X$ and $X^*$ are Hilbert spaces, the increments of a martingale are orthogonal in $\L^2$, and we have $\E\norm{F_N}^2=\norm{x}^2+\sum_k\E\norm{\d F_k}^2$, and similarly for $G$. Moreover,
$$
\cal{C}(F,G)
\leq \sum_{k=1}^N \E|\la \d F_k,\d G_k\ra|
\leq \sum_{k=1}^N \E\norm{\d F_k}\norm{\d G_k}
\leq \frac{1}{2}\sum_{k=1}^N \E\big(\norm{\d F_k}^2+\norm{\d G_k}^2\big).
$$
We deduce that
$$
\E\Phi(Z_N)-c\,\cal{C}(F,G)
\geq \Phi(z)+\frac{1-c}{2}\sum_{k=1}^N \E\big(\norm{\d F_k}^2+\norm{\d G_k}^2\big)
\geq \Phi(z).
$$
Hence $Q_c \geq \Phi$, and $Q_c \leq \Phi$ by \eqref{eq:growth}.
\end{example}

\begin{remark}
\normalfont
\label{rem:recursion}
Suppose that $X$ is $\UMD$ and that $0 < c \leq \frac{1}{\beta_{p,X}}$. For $N \geq 0$, let $Q_{c,N}$ be defined as in \eqref{eq:envelope} with pairs of at most $N$ steps. Then $Q_{c,0}=\Phi$, the sequence $(Q_{c,N})_{N \geq 0}$ is nonincreasing, since a pair can be padded with zero increments, and it converges pointwise to $Q_c$. Conditioning on the first step and using the gluing construction of the proof of Theorem \ref{thm:envelope} in both directions, we obtain the recursion
\begin{equation}
\label{eq:recursion}
Q_{c,N+1}(z)
=\inf\bigg\{\sum_{j=1}^m \alpha_jQ_{c,N}(z_j)-c\,\bigg|\sum_{j=1}^m \alpha_jb(z_j)-b(z)\bigg| \bigg\},
\end{equation}
where the infimum is taken over the finite convex combinations $z=\sum_j\alpha_jz_j$ with $\alpha_j > 0$. Since $-|w|=\inf_{\lambda \in \T}\big(-\Re(\lambda w)\big)$ for $w \in \Cbb$, the right-hand side of \eqref{eq:recursion} is equal to $\inf_{\lambda \in \T}\big(\mathrm{conv}(Q_{c,N}-c\Re(\lambda b))(z)+c\Re(\lambda b(z))\big)$, where $\mathrm{conv}$ denotes the convex envelope computed with finite convex combinations. If $Z$ has finite real dimension $d$, Carath\'eodory's theorem in $\R^{d+1}$, applied to the graph of $Q_{c,N}-c\Re(\lambda b)$ for each fixed $\lambda$, shows that $m=d+2$ points suffice.
\end{remark}

\begin{remark}
\normalfont
\label{rem:regularization}
Let $X$ be a $\UMD$ space, $0 < c \leq \frac{1}{\beta_{p,X}}$ and let $V$ be a finite-dimensional real subspace of $Z$ equipped with a Euclidean norm. Let $\rho$ be a smooth probability density on $V$ supported in the unit ball, put $\rho_\epsi(u) \ov{\mathrm{def}}{=} \epsi^{-\dim V}\rho(\frac{u}{\epsi})$ and $Q_\epsi \ov{\mathrm{def}}{=} (Q_c|_V)*\rho_\epsi$. Then $Q_\epsi$ is smooth, $Q_\epsi \to Q_c|_V$ locally uniformly as $\epsi \to 0$, and
\begin{equation}
\label{smooth-Hessian}
\D^2Q_\epsi(z)[h,h] \geq 2c|b(h)|, \quad z,h \in V.
\end{equation}
Indeed, let $\lambda \in \T$ and let $\tilde{B}_\lambda$ be the symmetric real bilinear form on $V$ such that $B_\lambda(u)=\tilde{B}_\lambda(u,u)$. For $z \in V$, we have
$$
(B_\lambda*\rho_\epsi)(z)
=\int_V B_\lambda(z-u)\rho_\epsi(u) \d u
=B_\lambda(z)-2\tilde{B}_\lambda\Big(z,\int_V u\rho_\epsi(u)\d u\Big)+\int_V B_\lambda(u)\rho_\epsi(u) \d u,
$$
which differs from $B_\lambda(z)$ by an affine function of $z$. Since convolution with a probability density preserves convexity, $Q_\epsi-cB_\lambda$ is convex and smooth. Hence $\D^2Q_\epsi(z)[h,h] \geq c\D^2B_\lambda[h,h]=2c\Re(\lambda b(h))$, and the supremum over $\lambda$ gives \eqref{smooth-Hessian}. Exact homogeneity is in general not preserved.
\end{remark}

\section{Bilinear estimates for semigroups}
\label{sec:forms}

Throughout this section, $(T_t)_{t \geq 0}$ is a symmetric contraction semigroup on a $\sigma$-finite measure space $(\Omega,\mu)$ with negative generator $A$, and $X$ is a Banach space. For $z \in \Cbb$ with $\Re z > 0$, the function $\lambda \mapsto \lambda\e^{-z\lambda}$ is bounded on $[0,\infty)$ by $\sup_{v \geq 0} v\e^{-v\Re z}=\frac{1}{\e\Re z}$. For $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$, we put
\begin{equation}
\label{eq:scalar-pair}
L_z(f,g)
\ov{\mathrm{def}}{=} \big[(AT_z)^0_Xf,g\big]
\ov{\eqref{pairing-spectral}}{=} \sum_{k,l}\la x_k,y_l\ra \int_{[0,\infty)} \lambda \e^{-z\lambda} \d\mu_{f_k,g_l}(\lambda),
\end{equation}
where $f=\sum_k f_k \ot x_k$ and $g=\sum_l g_l \ot y_l$. This quantity is defined by the spectral theorem on $\L^2(\Omega)$, before any statement about the holomorphy of the semigroup on Bochner spaces.

\begin{defi}
\label{defi:admissible}
Let $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$ and $C,c > 0$. A function $Q \co Z \to \R$ is $(\psi,C,c)$-admissible if the following properties hold.
\begin{enumerate}
\item The function $Q$ is convex and continuous.
\item For any $\sigma \in \T$, we have $Q \circ M_\sigma=Q$.
\item We have $0 \leq Q \leq C\Phi$.
\item For any $z,w \in Z$, any $\xi \in \partial Q(z)$ and any $\eta \in \partial Q(w)$, we have
\begin{equation}
\label{eq:rotated}
(\xi-\eta)[R_\psi(z-w)]
\geq 2c|b(z-w)|.
\end{equation}
\end{enumerate}
\end{defi}

The rotation $R_\psi$ acts by the same angle in both variables because we use the complex bilinear duality. In \cite{CaD17} the pairing is bilinear, but the second variable of the Bellman function is implicitly the complex conjugate of $g$, which amounts to the sesquilinear pairing, and the two variables are rotated by opposite angles \cite[Section 4 and Theorem 15]{CaD17}. Note that $Q(0)=0$ and $0 \in \partial Q(0)$ for an admissible function, since $0 \leq Q \leq C\Phi$.

\begin{example}
\normalfont
\label{ex:admissible}
1. Let $X$ be a $\UMD$ space. By Theorem \ref{thm:envelope} and Corollary \ref{cor:subgradients}, the function $Q_{1/\beta_{p,X}}$ is $(0,1,\frac{1}{\beta_{p,X}})$-admissible.

2. Let $X$ be a Hilbert space and $p=2$, so that $X^*$ is a Hilbert space and $\Phi(x,y)=\frac{1}{2}(\norm{x}^2+\norm{y}^2)$. Denote by $(\cdot|\cdot)$ the inner products. For $z,w \in Z$ and $h=(h_1,h_2) \ov{\mathrm{def}}{=} z-w$, we have $\D\Phi(z)[k]-\D\Phi(w)[k]=\Re(k_1|h_1)+\Re(k_2|h_2)$ for $k=(k_1,k_2) \in Z$. With $k=R_\psi h$, we obtain
$$
\big(\D\Phi(z)-\D\Phi(w)\big)[R_\psi h]
=\cos\psi\big(\norm{h_1}^2+\norm{h_2}^2\big)
\geq 2\cos\psi\norm{h_1}\norm{h_2}
\geq 2\cos\psi|b(h)|.
$$
Hence $\Phi$ is $(\psi,1,\cos\psi)$-admissible for any $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$. By Example \ref{ex:Hilbert}, $\Phi=Q_c$ for $0 < c \leq 1$ in this case.
\end{example}

\subsection{The finite model}
\label{subsec:finite}

Let $m \geq 1$ and $\mu_1,\ldots,\mu_m > 0$. We equip $X^m$ with the norm of $\ell^p_m(\mu,X)$, $(X^*)^m$ with the norm of $\ell^{p^*}_m(\mu,X^*)$, and we use the bilinear pairing $[f,g]_\mu \ov{\mathrm{def}}{=} \sum_{i=1}^m \mu_i\la f_i,g_i\ra$. Let $B=(B_{ij})$ be a complex $m \times m$ matrix such that
\begin{equation}
\label{finite-hypotheses}
\mu_iB_{ij}=\mu_j\ovl{B_{ji}}
\quad \text{and} \quad
B_{ii} \geq \sum_{j \neq i}|B_{ij}|,
\quad 1 \leq i,j \leq m.
\end{equation}
The first condition with $i=j$ shows that $B_{ii}$ is real, so that the second condition makes sense. We let $B$ act on $X^m$ and on $(X^*)^m$ by $(Bf)_i \ov{\mathrm{def}}{=} \sum_j B_{ij}f_j$, and we denote by $\ovl{B}$ the entrywise conjugate matrix. For $i \neq j$, we put $a_{ij} \ov{\mathrm{def}}{=} |B_{ij}|$ and we choose $\sigma_{ij} \in \T$ with $B_{ij}=-a_{ij}\sigma_{ij}$, with $\sigma_{ij}=1$ if $B_{ij}=0$. Finally, we put $\kappa_i \ov{\mathrm{def}}{=} B_{ii}-\sum_{j \neq i}a_{ij} \geq 0$ and $M_{ij} \ov{\mathrm{def}}{=} M_{\sigma_{ij}}$.

\begin{lemma}
\label{lemma:finite-identities}
With the above notation, the following properties hold for any $i \neq j$, any $f \in X^m$ and any $g \in (X^*)^m$.
\begin{enumerate}
\item We have $\mu_ia_{ij}=\mu_ja_{ji}$ and $\sigma_{ji}=\ovl{\sigma_{ij}}$, so that $M_{ji}=M_{ij}^{-1}$.
\item We have $[Bf,g]_\mu=[f,\ovl{B}g]_\mu$.
\item Put $z_i \ov{\mathrm{def}}{=} (f_i,g_i) \in Z$ and $\Delta_{ij} \ov{\mathrm{def}}{=} z_i-M_{ij}z_j$. Then $\Delta_{ji}=-M_{ij}^{-1}\Delta_{ij}$ and
\begin{equation}
\label{action-on-pairs}
\big((Bf)_i,(\ovl{B}g)_i\big)
=\kappa_iz_i+\sum_{j \neq i} a_{ij}\Delta_{ij}.
\end{equation}
\item We have
\begin{equation}
\label{eq:finite-form}
[Bf,g]_\mu
=\frac{1}{2}\sum_{i \neq j}\mu_ia_{ij}b(\Delta_{ij})+\sum_{i=1}^m \mu_i\kappa_ib(z_i).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
1. If $B_{ij}=0$, then $B_{ji}=0$ by \eqref{finite-hypotheses} and the assertion is clear. Otherwise, we have $B_{ji}=\frac{\mu_i}{\mu_j}\ovl{B_{ij}}=-\frac{\mu_i}{\mu_j}a_{ij}\ovl{\sigma_{ij}}$, hence $a_{ji}=\frac{\mu_i}{\mu_j}a_{ij}$ and $\sigma_{ji}=\ovl{\sigma_{ij}}$.

2. We have
$$
[Bf,g]_\mu
=\sum_{i,j}\mu_iB_{ij}\la f_j,g_i\ra
\ov{\eqref{finite-hypotheses}}{=} \sum_{i,j}\mu_j\ovl{B_{ji}}\la f_j,g_i\ra
=\sum_j \mu_j\Big\la f_j,\sum_i \ovl{B_{ji}}g_i\Big\ra
=[f,\ovl{B}g]_\mu.
$$

3. By 1, we have $M_{ij}\Delta_{ji}=M_{ij}z_j-M_{ij}M_{ji}z_i=M_{ij}z_j-z_i=-\Delta_{ij}$. Moreover,
$$
(Bf)_i
=B_{ii}f_i-\sum_{j \neq i}a_{ij}\sigma_{ij}f_j
=\kappa_if_i+\sum_{j \neq i}a_{ij}(f_i-\sigma_{ij}f_j)
$$
and, since $\ovl{B_{ij}}=-a_{ij}\ovl{\sigma_{ij}}$, we obtain in the same way $(\ovl{B}g)_i=\kappa_ig_i+\sum_{j \neq i}a_{ij}(g_i-\ovl{\sigma_{ij}}g_j)$. Since $\Delta_{ij}=(f_i-\sigma_{ij}f_j,g_i-\ovl{\sigma_{ij}}g_j)$, this is \eqref{action-on-pairs}.

4. By \eqref{expansion-b}, we have
$$
b(\Delta_{ij})
=\la f_i,g_i\ra-\ovl{\sigma_{ij}}\la f_i,g_j\ra-\sigma_{ij}\la f_j,g_i\ra+\la f_j,g_j\ra.
$$
We multiply by $\frac{1}{2}\mu_ia_{ij}$ and sum over $i \neq j$. Using $\mu_ia_{ij}=\mu_ja_{ji}$ and exchanging $i$ and $j$ in the terms containing $\la f_j,g_j\ra$ and $\la f_i,g_j\ra$, we obtain
$$
\frac{1}{2}\sum_{i \neq j}\mu_ia_{ij}b(\Delta_{ij})
=\sum_i \mu_i\bigg(\sum_{j \neq i}a_{ij}\bigg)\la f_i,g_i\ra-\sum_{i \neq j}\mu_ia_{ij}\sigma_{ij}\la f_j,g_i\ra.
$$
Indeed, after the exchange, the term $\ovl{\sigma_{ij}}\la f_i,g_j\ra$ becomes $\ovl{\sigma_{ji}}\la f_j,g_i\ra=\sigma_{ij}\la f_j,g_i\ra$. The last sum is equal to $\sum_{i \neq j}\mu_iB_{ij}\la f_j,g_i\ra$. Adding $\sum_i\mu_i\kappa_i\la f_i,g_i\ra$ and using $\kappa_i+\sum_{j \neq i}a_{ij}=B_{ii}$, we obtain $\sum_{i,j}\mu_iB_{ij}\la f_j,g_i\ra=[Bf,g]_\mu$.
\end{proof}

\begin{prop}
\label{prop:finite-estimate}
Let $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$ and let $Q$ be a $(\psi,C,c)$-admissible function. Under the hypotheses \eqref{finite-hypotheses}, for any $f \in X^m$ and any $g \in (X^*)^m$, we have
\begin{equation}
\label{finite-ray}
\int_0^\infty \big|[B\e^{-s\e^{\i\psi}B}f,g]_\mu\big| \d s
\leq \frac{C}{c}\norm{f}_{\ell^p_m(\mu,X)}\norm{g}_{\ell^{p^*}_m(\mu,X^*)}.
\end{equation}
If moreover $Q \geq a\Phi$ for some $a > 0$, then $\norm{\e^{-t\e^{\i\psi}B}f}_{\ell^p_m(\mu,X)} \leq (\frac{C}{a})^{\frac{1}{p}}\norm{f}_{\ell^p_m(\mu,X)}$ for any $t \geq 0$.
\end{prop}

\begin{proof}
For $t \geq 0$, we put $f(t) \ov{\mathrm{def}}{=} \e^{-t\e^{\i\psi}B}f$, $g(t) \ov{\mathrm{def}}{=} \e^{-t\e^{\i\psi}\ovl{B}}g$, $z_i(t) \ov{\mathrm{def}}{=} (f_i(t),g_i(t))$ and we let $\Delta_{ij}(t)$ be defined as in Lemma \ref{lemma:finite-identities}. Then $f'(t)=-\e^{\i\psi}Bf(t)$ and $g'(t)=-\e^{\i\psi}\ovl{B}g(t)$, so that \eqref{action-on-pairs} gives
\begin{equation}
\label{ODE-pairs}
z_i'(t)
=-R_\psi\bigg(\kappa_iz_i(t)+\sum_{j \neq i}a_{ij}\Delta_{ij}(t)\bigg).
\end{equation}
We consider the energy defined by $\cal{E}(t) \ov{\mathrm{def}}{=} \sum_i\mu_iQ(z_i(t))$. The curves $z_i$ take their values in a finite-dimensional real subspace of $Z$. By Lemma \ref{lemma:derivative-curve}, $\cal{E}$ is locally absolutely continuous, and at any point $t > 0$ where $\cal{E}$ and each $Q(z_i(\cdot))$ are differentiable, which is the case for almost every $t$, we have for any choice of $\xi_i \in \partial Q(z_i(t))$
$$
-\cal{E}'(t)
\ov{\eqref{ODE-pairs}}{=} \sum_i \mu_i\kappa_i\xi_i[R_\psi z_i]+\sum_{i \neq j}\mu_ia_{ij}\xi_i[R_\psi\Delta_{ij}],
$$
where we drop the variable $t$. We symmetrize the second sum. Exchanging $i$ and $j$ and using Lemma \ref{lemma:finite-identities}, we obtain
$$
\sum_{i \neq j}\mu_ia_{ij}\xi_i[R_\psi\Delta_{ij}]
=\sum_{i \neq j}\mu_ja_{ji}\xi_j[R_\psi\Delta_{ji}]
=-\sum_{i \neq j}\mu_ia_{ij}\,(\xi_j \circ M_{ij}^{-1})[R_\psi\Delta_{ij}],
$$
since $R_\psi$ commutes with $M_{ij}^{-1}$. Taking the half sum of the two expressions, we arrive at
\begin{equation}
\label{eq:dissipation}
-\cal{E}'(t)
=\frac{1}{2}\sum_{i \neq j}\mu_ia_{ij}\big(\xi_i-\xi_j \circ M_{ij}^{-1}\big)[R_\psi\Delta_{ij}]+\sum_i\mu_i\kappa_i(\xi_i-0)[R_\psi(z_i-0)].
\end{equation}
Since $Q \circ M_{ij}=Q$, we have $\xi_j \circ M_{ij}^{-1} \in \partial Q(M_{ij}z_j)$ by Section \ref{subsec:convex}. Applying \eqref{eq:rotated} to the points $z_i$ and $M_{ij}z_j$, whose difference is $\Delta_{ij}$, and to the points $z_i$ and $0$, with $0 \in \partial Q(0)$, we deduce that
\begin{align*}
-\cal{E}'(t)
&\geq 2c\bigg(\frac{1}{2}\sum_{i \neq j}\mu_ia_{ij}|b(\Delta_{ij})|+\sum_i\mu_i\kappa_i|b(z_i)|\bigg)
\ov{\eqref{eq:finite-form}}{\geq} 2c\big|[Bf(t),g(t)]_\mu\big|.
\end{align*}
By Lemma \ref{lemma:finite-identities}, we have $[B^kf,g]_\mu=[f,\ovl{B}^kg]_\mu$ for any $k \geq 0$, hence $[\e^{-wB}f,g]_\mu=[f,\e^{-w\ovl{B}}g]_\mu$ for any $w \in \Cbb$ by the power series. Consequently,
$$
[Bf(t),g(t)]_\mu
=\big[\e^{-t\e^{\i\psi}B}B\e^{-t\e^{\i\psi}B}f,g\big]_\mu
=\big[B\e^{-2t\e^{\i\psi}B}f,g\big]_\mu.
$$
For $T > 0$, the absolute continuity of $\cal{E}$ and the inequality $\cal{E}(T) \geq 0$ give
\begin{align*}
2c\int_0^T \big|[B\e^{-2t\e^{\i\psi}B}f,g]_\mu\big|\d t
&\leq \cal{E}(0)-\cal{E}(T)
\leq \cal{E}(0)
\leq C\sum_i\mu_i\Phi(z_i(0)) \\
&=C\bigg(\frac{1}{p}\norm{f}_{\ell^p_m(\mu,X)}^p+\frac{1}{p^*}\norm{g}_{\ell^{p^*}_m(\mu,X^*)}^{p^*}\bigg).
\end{align*}
Letting $T \to \infty$ and making the change of variable $s=2t$, we obtain
$$
c\int_0^\infty \big|[B\e^{-s\e^{\i\psi}B}f,g]_\mu\big|\d s
\leq C\bigg(\frac{1}{p}\norm{f}^p+\frac{1}{p^*}\norm{g}^{p^*}\bigg).
$$
The left-hand side does not change if we replace $(f,g)$ by $(uf,u^{-1}g)$ with $u > 0$. Minimizing the right-hand side over $u$ exactly as in the proof of Theorem \ref{thm:envelope}, we obtain \eqref{finite-ray}.

If $Q \geq a\Phi$, we take $g=0$. Then $g(t)=0$, the above computation gives $\cal{E}' \leq 0$ almost everywhere, hence $\cal{E}(t) \leq \cal{E}(0)$ and
$$
\frac{a}{p}\norm{f(t)}_{\ell^p_m(\mu,X)}^p
\leq \cal{E}(t)
\leq \cal{E}(0)
\leq \frac{C}{p}\norm{f}_{\ell^p_m(\mu,X)}^p.
$$
This is the last assertion.
\end{proof}

\subsection{General measure spaces}
\label{subsec:general}

\begin{thm}
\label{thm:rays}
Let $X$ be a Banach space, $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$ and let $Q$ be a $(\psi,C,c)$-admissible function on $X \times X^*$.
\begin{enumerate}
\item For any $f \in \cal{D}_p$ and any $g \in \cal{D}_{p^*}$, we have
\begin{equation}
\label{eq:ray-bound}
\int_0^\infty \big|L_{s\e^{\i\psi}}(f,g)\big| \d s
\leq \frac{C}{c}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}.
\end{equation}
\item If $Q \geq a\Phi$ for some $a > 0$, then for any $t \geq 0$ the spectral multiplier $(T_{t\e^{\i\psi}})^0_X$ satisfies the assumption of Lemma \ref{lemma:extension} with $K=(\frac{C}{a})^{\frac{1}{p}}$. We denote by $T_{t\e^{\i\psi},X}$ its bounded extension.
\item Let $0 < \phi < \frac{\pi}{2}$. Suppose that $Q$ is both $(\phi,C,c)$-admissible and $(-\phi,C,c)$-admissible and that $Q \geq a\Phi$ for some $a > 0$. Then $Q$ is $(\psi,C,c)$-admissible for any $|\psi| \leq \phi$. Moreover, $A_X$ is sectorial with $\omega(A_X) \leq \frac{\pi}{2}-\phi$, and the operators $T_{w,X}$, $w \in \Sigma_\phi$, form the bounded holomorphic semigroup generated by $-A_X$, with $\norm{T_{w,X}} \leq (\frac{C}{a})^{\frac{1}{p}}$.
\end{enumerate}
\end{thm}

\begin{proof}
1. and 2. We proceed in three steps.

\textit{Step 1: compressions.} Let $\epsi > 0$ and $\pi=\{E_1,\ldots,E_m\} \in \Pi$. Let $K$ be the matrix of $P_\pi T_\epsi P_\pi$ given by Lemma \ref{lemma:compression} and put $B \ov{\mathrm{def}}{=} \frac{1}{\epsi}(I-K)$. With the weights $\mu_i=\mu(E_i)$, the first condition of \eqref{finite-hypotheses} follows from \eqref{matrix-properties}. Moreover, $K_{ii}$ is real and $K_{ii} \leq |K_{ii}|$, so that
$$
B_{ii}-\sum_{j \neq i}|B_{ij}|
=\frac{1}{\epsi}\bigg(1-K_{ii}-\sum_{j \neq i}|K_{ij}|\bigg)
\geq \frac{1}{\epsi}\bigg(1-\sum_{j}|K_{ij}|\bigg)
\ov{\eqref{matrix-properties}}{\geq} 0.
$$
Consider the bounded operator $\cal{B}_{\epsi,\pi} \ov{\mathrm{def}}{=} \frac{1}{\epsi}P_\pi(\Id-T_\epsi)P_\pi \ot \Id_X$ on $\L^p(\Omega,X)$. Under the isometric identification of the range of $P_\pi \ot \Id_X$ with $\ell^p_m(\mu,X)$, the operator $\cal{B}_{\epsi,\pi}$ acts on this range by the matrix $B$, and the bracket \eqref{def-bracket} restricted to the ranges is the pairing $[\cdot,\cdot]_\mu$. For $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$, Proposition \ref{prop:finite-estimate} applied to $(P_\pi \ot \Id_X)f$ and $(P_\pi \ot \Id_{X^*})g$ gives
\begin{equation}
\label{compressed-ray}
\int_0^\infty \big|[\cal{B}_{\epsi,\pi}\e^{-s\e^{\i\psi}\cal{B}_{\epsi,\pi}}(P_\pi \ot \Id_X)f,(P_\pi \ot \Id_{X^*})g]\big| \d s
\leq \frac{C}{c}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)},
\end{equation}
where we used that $P_\pi \ot \Id_X$ and $P_\pi \ot \Id_{X^*}$ are contractions. If $Q \geq a\Phi$, we obtain in the same way $\norm{\e^{-t\e^{\i\psi}\cal{B}_{\epsi,\pi}}(P_\pi \ot \Id_X)f}_{\L^p} \leq (\frac{C}{a})^{\frac{1}{p}}\norm{f}_{\L^p}$.

\textit{Step 2: limit along $\pi$.} Put $\cal{B}_\epsi \ov{\mathrm{def}}{=} \frac{1}{\epsi}(\Id-T_{\epsi,X})$. The operators $\cal{B}_{\epsi,\pi}$ and $\cal{B}_\epsi$ have norms at most $\frac{2}{\epsi}$. Since $P_\pi \ot \Id_X \to \Id$ strongly, we have $\cal{B}_{\epsi,\pi} \to \cal{B}_\epsi$ strongly along $\Pi$, and by induction $\cal{B}_{\epsi,\pi}^n \to \cal{B}_\epsi^n$ strongly for any $n \geq 0$. For $|w| \leq R$, the series $\sum_n \frac{(-w)^n}{n!}\cal{B}_{\epsi,\pi}^{n+1}$ converges in norm, uniformly in $\pi$ and $w$, with a remainder bounded by $\sum_{n \geq n_0}\frac{R^n}{n!}(\frac{2}{\epsi})^{n+1}$. Hence $\cal{B}_{\epsi,\pi}\e^{-w\cal{B}_{\epsi,\pi}} \to \cal{B}_\epsi\e^{-w\cal{B}_\epsi}$ strongly, uniformly for $|w| \leq R$. Since $(P_\pi \ot \Id_X)f \to f$ and $(P_\pi \ot \Id_{X^*})g \to g$, the integrand in \eqref{compressed-ray} therefore converges to $|[\cal{B}_\epsi\e^{-s\e^{\i\psi}\cal{B}_\epsi}f,g]|$ uniformly for $s \in [0,R]$, for any $R > 0$. Hence the integral over $[0,R]$ of the limit is bounded by $\frac{C}{c}\norm{f}\norm{g}$, and letting $R \to \infty$ gives
\begin{equation}
\label{Yosida-ray}
\int_0^\infty \big|[\cal{B}_\epsi\e^{-s\e^{\i\psi}\cal{B}_\epsi}f,g]\big| \d s
\leq \frac{C}{c}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}.
\end{equation}
If $Q \geq a\Phi$, we obtain in the same way $\norm{\e^{-t\e^{\i\psi}\cal{B}_\epsi}f}_{\L^p} \leq (\frac{C}{a})^{\frac{1}{p}}\norm{f}_{\L^p}$ for $f \in \cal{D}_p$.

\textit{Step 3: limit $\epsi \to 0$.} Put $b_\epsi(\lambda) \ov{\mathrm{def}}{=} \frac{1}{\epsi}(1-\e^{-\epsi\lambda})$ for $\lambda \geq 0$, so that $0 \leq b_\epsi \leq \frac{1}{\epsi}$ and $b_\epsi(\lambda) \to \lambda$ as $\epsi \to 0$. Let $f=\sum_kf_k \ot x_k \in \cal{D}_p$ and $g=\sum_lg_l \ot y_l \in \cal{D}_{p^*}$. By the consistency of $T_\epsi$ on $\L^p(\Omega) \cap \L^2(\Omega)$, we have $\cal{B}_\epsi f=\sum_k b_\epsi(A)f_k \ot x_k$. The power series of $\e^{-w\cal{B}_\epsi}$ converges in $\L^p(\Omega,X)$ and, componentwise, in $\L^2(\Omega)$, so that $\e^{-w\cal{B}_\epsi}f=\sum_k \e^{-wb_\epsi(A)}f_k \ot x_k$. By \eqref{pairing-spectral}, we deduce that
$$
\big[\cal{B}_\epsi\e^{-w\cal{B}_\epsi}f,g\big]
=\sum_{k,l}\la x_k,y_l\ra\int_{[0,\infty)} b_\epsi(\lambda)\e^{-wb_\epsi(\lambda)}\d\mu_{f_k,g_l}(\lambda).
$$
For $\Re w > 0$, the integrand converges pointwise to $\lambda\e^{-w\lambda}$ and is bounded by $\sup_{v \geq 0} v\e^{-v\Re w}=\frac{1}{\e \Re w}$. By dominated convergence with respect to the finite measures $|\mu_{f_k,g_l}|$, we obtain $[\cal{B}_\epsi\e^{-w\cal{B}_\epsi}f,g] \to L_w(f,g)$. With $w=s\e^{\i\psi}$ and Fatou's lemma, \eqref{Yosida-ray} implies \eqref{eq:ray-bound}.

If $Q \geq a\Phi$, let $w=t\e^{\i\psi}$ with $t > 0$. Since $|\e^{-wb_\epsi(\lambda)}-\e^{-w\lambda}| \leq 2$ and the integrand converges pointwise to $0$, dominated convergence gives $\e^{-wb_\epsi(A)}f_k \to T_wf_k$ in $\L^2(\Omega)$, hence $\e^{-w\cal{B}_\epsi}f \to (T_w)^0_Xf$ in $\L^2(\Omega,X)$. Choosing a sequence $\epsi_n \to 0$ along which the convergence holds almost everywhere, Fatou's lemma gives
$$
\norm{(T_w)^0_Xf}_{\L^p(\Omega,X)}
\leq \liminf_{n}\norm{\e^{-w\cal{B}_{\epsi_n}}f}_{\L^p(\Omega,X)}
\leq \Big(\frac{C}{a}\Big)^{\frac{1}{p}}\norm{f}_{\L^p(\Omega,X)}.
$$
Since $|[(T_w)^0_Xf,g]| \leq \norm{(T_w)^0_Xf}_{\L^p}\norm{g}_{\L^{p^*}}$, this proves 2.

3. For $|\psi| \leq \phi$, we put $\alpha \ov{\mathrm{def}}{=} \frac{\sin(\phi+\psi)}{\sin(2\phi)}$ and $\alpha' \ov{\mathrm{def}}{=} \frac{\sin(\phi-\psi)}{\sin(2\phi)}$. These numbers are nonnegative and a direct computation gives
$$
\alpha\e^{\i\phi}+\alpha'\e^{-\i\phi}=\e^{\i\psi}
\quad \text{and} \quad
\alpha+\alpha'=\frac{2\sin\phi\cos\psi}{2\sin\phi\cos\phi}=\frac{\cos\psi}{\cos\phi} \geq 1.
$$
Hence $R_\psi=\alpha R_\phi+\alpha'R_{-\phi}$ and \eqref{eq:rotated} at the angles $\pm\phi$ gives $(\xi-\eta)[R_\psi(z-w)] \geq 2c(\alpha+\alpha')|b(z-w)| \geq 2c|b(z-w)|$. This proves the first assertion.

By 2, we obtain bounded operators $T_{w,X}$ with $\norm{T_{w,X}} \leq M_0 \ov{\mathrm{def}}{=} (\frac{C}{a})^{\frac{1}{p}}$ for any $w \in \ovl{\Sigma_\phi}$. We now check the assumption of Lemma \ref{lemma:sectorial} with $\omega=\frac{\pi}{2}-\phi$. Let $\omega' \in (\omega,\pi)$ and put $\delta \ov{\mathrm{def}}{=} \omega'-\omega$. Since a bound on the sector $\Sigma_{\pi-\omega''}$ for some $\omega'' \in (\omega,\omega')$ gives the same bound on the smaller sector $\Sigma_{\pi-\omega'}$, we may suppose that $\delta < \frac{\pi}{2}$. Let $\mu \in \Sigma_{\pi-\omega'}$, that is $|\arg\mu| < \frac{\pi}{2}+\phi-\delta$. We choose $\psi \ov{\mathrm{def}}{=} -\sgn(\arg\mu)\min\{\phi,|\arg\mu|\}$. Then $|\arg(\e^{\i\psi}\mu)|=\max\{0,|\arg\mu|-\phi\} < \frac{\pi}{2}-\delta$, hence $\Re(\e^{\i\psi}\mu) > |\mu|\sin\delta$. For any $\lambda \geq 0$, we have $\Re(\e^{\i\psi}(\mu+\lambda)) \geq \Re(\e^{\i\psi}\mu) > 0$ since $\cos\psi > 0$, so that
$$
r_\mu(\lambda)
=\frac{\mu}{\mu+\lambda}
=\mu\e^{\i\psi}\int_0^\infty \e^{-t\e^{\i\psi}\mu}\e^{-t\e^{\i\psi}\lambda} \d t.
$$
For $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$, Fubini's theorem, justified by the bound $|\e^{-t\e^{\i\psi}(\mu+\lambda)}| \leq \e^{-t\Re(\e^{\i\psi}\mu)}$, and \eqref{pairing-spectral} give
$$
\big|[r_\mu(A)^0_Xf,g]\big|
=\bigg|\mu\e^{\i\psi}\int_0^\infty \e^{-t\e^{\i\psi}\mu}\big[(T_{t\e^{\i\psi}})^0_Xf,g\big] \d t\bigg|
\leq \frac{|\mu|M_0}{\Re(\e^{\i\psi}\mu)}\norm{f}\norm{g}
\leq \frac{M_0}{\sin\delta}\norm{f}\norm{g}.
$$
By Lemma \ref{lemma:sectorial}, $A_X$ is sectorial with $\omega(A_X) \leq \frac{\pi}{2}-\phi$. By \cite[Proposition 3.4.4]{Haa06}, $-A_X$ generates a bounded holomorphic semigroup $(\e^{-wA_X})_{w \in \Sigma_\phi}$. For $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$, the functions $w \mapsto [\e^{-wA_X}f,g]$ and $w \mapsto [T_{w,X}f,g]$ are holomorphic on $\Sigma_\phi$, the second one by \eqref{pairing-spectral} and differentiation under the integral sign. They coincide for $w > 0$, hence on $\Sigma_\phi$. By \eqref{norming} and density, $\e^{-wA_X}=T_{w,X}$.
\end{proof}

\begin{remark}
\normalfont
In the proof of 3, the sectoriality of $A_X$ is obtained first, from the resolvent bounds, and the holomorphy of $w \mapsto \e^{-wA_X}$ is then given by \cite[Proposition 3.4.4]{Haa06}. In this way, we do not need a criterion of weak holomorphy for the family $(T_{w,X})_{w \in \Sigma_\phi}$.
\end{remark}

\begin{thm}
\label{thm:real-time}
Let $X$ be a $\UMD$ space and let $(T_t)_{t \geq 0}$ be a symmetric contraction semigroup on $(\Omega,\mu)$. For any $f \in \cal{D}_p$ and any $g \in \cal{D}_{p^*}$, we have
\begin{equation}
\label{eq:real-ray}
\int_0^\infty |L_t(f,g)| \d t
\leq \beta_{p,X}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}.
\end{equation}
Moreover, for any $f \in \dom A_X$ and any $g \in \L^{p^*}(\Omega,X^*)$, we have
\begin{equation}
\label{real-ray-domain}
\int_0^\infty \big|[T_{t,X}A_Xf,g]\big| \d t
\leq \beta_{p,X}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)}.
\end{equation}
\end{thm}

\begin{proof}
The first assertion is Theorem \ref{thm:rays} with $\psi=0$ and the $(0,1,\frac{1}{\beta_{p,X}})$-admissible function $Q_{1/\beta_{p,X}}$ of Example \ref{ex:admissible}.

For the second one, we keep the notation of the proof of Theorem \ref{thm:rays}. By Step 2 of that proof with $\psi=0$, inequality \eqref{Yosida-ray} holds for $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$ with $\frac{C}{c}=\beta_{p,X}$. Since $\cal{B}_\epsi$ is bounded, Fatou's lemma and the density of $\cal{D}_p$ and $\cal{D}_{p^*}$ give \eqref{Yosida-ray} for any $f \in \L^p(\Omega,X)$ and $g \in \L^{p^*}(\Omega,X^*)$. Let $f \in \dom A_X$ and $t > 0$. We have $\cal{B}_\epsi f \to A_Xf$ as $\epsi \to 0$. Moreover, $\e^{-t\cal{B}_\epsi}=\e^{-\frac{t}{\epsi}}\sum_{n \geq 0}\frac{1}{n!}(\frac{t}{\epsi})^nT_{n\epsi,X}=\E(T_{\epsi N_\epsi,X})$, where $N_\epsi$ is a Poisson random variable with mean $\frac{t}{\epsi}$. The random variable $\epsi N_\epsi$ has mean $t$ and variance $t\epsi$. For $h \in \L^p(\Omega,X)$ and $\eta > 0$, we deduce from Chebyshev's inequality that
\begin{align*}
\norm{\e^{-t\cal{B}_\epsi}h-T_{t,X}h}
&\leq \sup_{|u-t| \leq \eta}\norm{T_{u,X}h-T_{t,X}h}+2\norm{h}P(|\epsi N_\epsi-t| > \eta) \\
&\leq \sup_{|u-t| \leq \eta}\norm{T_{u,X}h-T_{t,X}h}+\frac{2t\epsi\norm{h}}{\eta^2}.
\end{align*}
By the strong continuity of $(T_{u,X})_{u \geq 0}$, we obtain $\e^{-t\cal{B}_\epsi} \to T_{t,X}$ strongly. Since these operators are contractions, $\cal{B}_\epsi\e^{-t\cal{B}_\epsi}f=\e^{-t\cal{B}_\epsi}\cal{B}_\epsi f \to T_{t,X}A_Xf$. Fatou's lemma and \eqref{Yosida-ray} give \eqref{real-ray-domain}.
\end{proof}

\section{Consequences for spectral multipliers}
\label{sec:calculus}

In this section, $X$ is a Banach space and $(T_t)_{t \geq 0}$ is a symmetric contraction semigroup on $(\Omega,\mu)$. For $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$, we say that a ray bound holds at the angle $\psi$ with constant $K_\psi$ if
\begin{equation}
\label{ray-bound-K}
\int_0^\infty \big|L_{s\e^{\i\psi}}(f,g)\big| \d s
\leq K_\psi\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)},
\quad f \in \cal{D}_p,\ g \in \cal{D}_{p^*}.
\end{equation}
By Theorem \ref{thm:rays}, this is the case with $K_\psi=\frac{C}{c}$ if there exists a $(\psi,C,c)$-admissible function, and by Theorem \ref{thm:real-time} it is the case at $\psi=0$ with $K_0=\beta_{p,X}$ if $X$ is $\UMD$.

\subsection{Laplace transform type multipliers and the optimal constant}
\label{subsec:Laplace}

\begin{prop}
\label{prop:laplace}
Suppose that a ray bound holds at the angle $\psi$ with constant $K_\psi$. For $M \in \L^\infty(0,\infty)$, we define
\begin{equation}
\label{eq:laplace}
m_{\psi,M}(\lambda)
\ov{\mathrm{def}}{=} \int_0^\infty M(t)\e^{\i\psi}\lambda\e^{-t\e^{\i\psi}\lambda} \d t,
\quad \lambda \geq 0.
\end{equation}
Then $\norm{m_{\psi,M}(A)_X} \leq K_\psi\norm{M}_{\L^\infty}$. In particular, if $I_s$ denotes the function equal to $\lambda^{\i s}$ for $\lambda > 0$ and to $0$ at $\lambda=0$, then for any $s \in \R$
\begin{equation}
\label{eq:imag-ray}
\norm{I_s(A)_X}
\leq K_\psi\frac{\e^{\psi s}}{|\Gamma(1-\i s)|}.
\end{equation}
Moreover, the least constant $K_\psi$ in \eqref{ray-bound-K} is equal to $\sup\big\{\norm{m_{\psi,M}(A)_X} : \norm{M}_{\L^\infty} \leq 1\big\}$.
\end{prop}

\begin{proof}
Note that $m_{\psi,M}(0)=0$ and that for any $\lambda > 0$
$$
|m_{\psi,M}(\lambda)|
\leq \norm{M}_{\L^\infty}\int_0^\infty \lambda\e^{-t\lambda\cos\psi}\d t
=\frac{\norm{M}_{\L^\infty}}{\cos\psi}.
$$
Let $f=\sum_kf_k \ot x_k \in \cal{D}_p$ and $g=\sum_lg_l \ot y_l \in \cal{D}_{p^*}$. For any $k,l$, we have
$$
\int_0^\infty \int_{[0,\infty)} \lambda\e^{-t\lambda\cos\psi}\d|\mu_{f_k,g_l}|(\lambda) \d t
\leq \frac{|\mu_{f_k,g_l}|([0,\infty))}{\cos\psi}
< \infty.
$$
So Fubini's theorem gives
\begin{align*}
\big[m_{\psi,M}(A)^0_Xf,g\big]
&\ov{\eqref{pairing-spectral}}{=} \sum_{k,l}\la x_k,y_l\ra \int_0^\infty M(t)\e^{\i\psi}\int_{[0,\infty)} \lambda\e^{-t\e^{\i\psi}\lambda}\d\mu_{f_k,g_l}(\lambda)\d t \\
&\ov{\eqref{eq:scalar-pair}}{=} \int_0^\infty M(t)\e^{\i\psi}L_{t\e^{\i\psi}}(f,g) \d t.
\end{align*}
Hence $|[m_{\psi,M}(A)^0_Xf,g]| \leq \norm{M}_{\L^\infty}K_\psi\norm{f}\norm{g}$ and the first assertion follows from Lemma \ref{lemma:extension}. With $M(t)=t^{-\i s}$, which satisfies $\norm{M}_{\L^\infty}=1$, we obtain for $\lambda > 0$ from \eqref{Laplace-gamma} with $w=\e^{\i\psi}\lambda$
$$
m_{\psi,M}(\lambda)
=\Gamma(1-\i s)\big(\e^{\i\psi}\lambda\big)^{\i s}
=\Gamma(1-\i s)\e^{-\psi s}\lambda^{\i s}.
$$
Hence $I_s=\frac{\e^{\psi s}}{\Gamma(1-\i s)}m_{\psi,M}$ and \eqref{eq:imag-ray} follows. For the last assertion, let $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$. The function $t \mapsto L_{t\e^{\i\psi}}(f,g)$ is continuous on $(0,\infty)$. Let $M(t) \ov{\mathrm{def}}{=} \frac{\ovl{\e^{\i\psi}L_{t\e^{\i\psi}}(f,g)}}{|L_{t\e^{\i\psi}}(f,g)|}$ if $L_{t\e^{\i\psi}}(f,g) \neq 0$ and $M(t) \ov{\mathrm{def}}{=} 0$ otherwise. The above computation gives $[m_{\psi,M}(A)^0_Xf,g]=\int_0^\infty |L_{t\e^{\i\psi}}(f,g)|\d t$. Combined with the first assertion and with \eqref{norming}, this proves the equality.
\end{proof}

By \eqref{Stirling}, if ray bounds hold at the angles $\pm\phi$, the choice $\psi=-\sgn(s)\phi$ in \eqref{eq:imag-ray} gives
\begin{equation}
\label{imag-growth}
\norm{I_s(A)_X}
\leq \max\{K_\phi,K_{-\phi}\}\frac{\e^{(\frac{\pi}{2}-\phi)|s|}}{(\pi|s|)^{\frac{1}{2}}},
\quad s \neq 0.
\end{equation}
With $\phi=0$ and $K_0=\beta_{p,X}$, this gives the growth $\e^{\frac{\pi}{2}|s|}$ with a factor $|s|^{-\frac{1}{2}}$.

\begin{thm}
\label{thm:sharp}
Let $X$ be a Banach space. Denote by $\cal{K}_{p,X} \in [0,\infty]$ the least constant $K$ such that
\begin{equation}
\label{best-constant}
\int_0^\infty |L_t(f,g)| \d t
\leq K\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)},
\quad f \in \cal{D}_p,\ g \in \cal{D}_{p^*},
\end{equation}
for all symmetric contraction semigroups on all $\sigma$-finite measure spaces $(\Omega,\mu)$, and by $\cal{K}^{\mathrm{heat}}_{p,X}$ the least constant $K$ in \eqref{best-constant} for the heat semigroup $(\e^{t\Delta})_{t \geq 0}$ on $\R$ with the Lebesgue measure. Then
$$
\cal{K}^{\mathrm{heat}}_{p,X}
=\cal{K}_{p,X}
=\beta_{p,X}.
$$
In particular, $X$ is $\UMD$ if and only if $\cal{K}^{\mathrm{heat}}_{p,X} < \infty$. Equivalently, $\beta_{p,X}$ is the best constant $K$ in the inequality $\norm{m_{0,M}(A)_X} \leq K\norm{M}_{\L^\infty}$ for all symmetric contraction semigroups, and already for the heat semigroup on $\R$.
\end{thm}

\begin{proof}
The inequality $\cal{K}^{\mathrm{heat}}_{p,X} \leq \cal{K}_{p,X}$ is obvious, and $\cal{K}_{p,X} \leq \beta_{p,X}$ is Theorem \ref{thm:real-time}, the inequality being trivial if $X$ is not $\UMD$. It remains to prove that $\beta_{p,X} \leq \cal{K}^{\mathrm{heat}}_{p,X}$. We may suppose that $\cal{K}^{\mathrm{heat}}_{p,X} < \infty$. Let $A=-\Delta$ on $\L^2(\R)$. By the Fourier transform, $A$ is unitarily equivalent to the multiplication by $4\pi^2\xi^2$, so that $\ker A=\{0\}$ and $I_s(A)$ is the Fourier multiplier with symbol $(2\pi|\xi|)^{2\i s}$. By Proposition \ref{prop:laplace} with $\psi=0$, the operator $I_s(A)_X$ is bounded on $\L^p(\R,X)$ with
$$
\norm{I_s(A)_X}
\leq \frac{\cal{K}^{\mathrm{heat}}_{p,X}}{|\Gamma(1-\i s)|},
\quad s \in \R.
$$
By \eqref{Stirling}, the right-hand side is bounded for $s \in (0,1]$ and tends to $\cal{K}^{\mathrm{heat}}_{p,X}$ as $s \to 0$. The operator $I_s(A)_X$ coincides on $(\L^p(\R) \cap \L^2(\R)) \ot X$ with the Fourier multiplier $(-\Delta)^{\i s}$ considered in \cite[Corollary 10.5.2 p.~441]{HvNVW17}. By this theorem of Guerre-Delabri\`ere, $X$ is $\UMD$ and
$$
\beta_{p,X}
\leq \liminf_{s \downarrow 0}\norm{(-\Delta)^{\i s}}_{\cal{L}(\L^p(\R,X))}
\leq \liminf_{s \downarrow 0}\frac{\cal{K}^{\mathrm{heat}}_{p,X}}{|\Gamma(1-\i s)|}
=\cal{K}^{\mathrm{heat}}_{p,X}.
$$
The last assertion follows from the last part of Proposition \ref{prop:laplace}.
\end{proof}

\begin{cor}
\label{cor:scalar}
Let $H$ be a Hilbert space, for example $H=\Cbb$. For any symmetric contraction semigroup on any $\sigma$-finite measure space, any $f \in \cal{D}_p$ and any $g \in \cal{D}_{p^*}$, with $X=H$, we have
$$
\int_0^\infty |L_t(f,g)| \d t
\leq (\max\{p,p^*\}-1)\norm{f}_{\L^p(\Omega,H)}\norm{g}_{\L^{p^*}(\Omega,H^*)}
$$
and $\norm{m_{0,M}(A)_H} \leq (\max\{p,p^*\}-1)\norm{M}_{\L^\infty}$ for any function $M$ of $\L^\infty(0,\infty)$. The constant $\max\{p,p^*\}-1$ is optimal in both inequalities, already for the heat semigroup on $\R$.
\end{cor}

\begin{proof}
This is Theorem \ref{thm:sharp} together with $\beta_{p,H}=\max\{p,p^*\}-1$, see Proposition \ref{prop:beta-predictable}.
\end{proof}

\begin{remark}
\normalfont
In the scalar case, the functions $m_{0,M}$ are the multipliers of Laplace transform type of Stein \cite[Corollary 3 p.~121]{Ste70}, see also \cite{Cow83}, and \cite[Proposition 10]{CaD17} gives the bound $120(\max\{p,p^*\}-1)$ for these multipliers. For the heat semigroup on $\R^n$, the upper bound $\max\{p,p^*\}-1$ for these multipliers and the bound of \eqref{eq:imag-ray} with $\psi=0$ for the imaginary powers of $-\Delta$ were obtained with space-time Brownian motion, see \cite[Section 3.11]{Ban10}. The optimality in Corollary \ref{cor:scalar} concerns the uniform bound in \eqref{best-constant} and is a consequence of the theorem of Guerre-Delabri\`ere. For a fixed semigroup, the best constant can be much smaller. For instance, for the semigroup on the two-point space of Section \ref{sec:mixed}, the spectrum of $A$ is $\{0,1\}$ and $\int_0^\infty |L_t(f,g)|\d t$ is the modulus of the pairing of the odd parts of $f$ and $g$.
\end{remark}

\subsection{Holomorphic functional calculus on open sectors}
\label{subsec:open}

\begin{prop}
\label{prop:open-calculus}
Let $0 \leq \phi < \frac{\pi}{2}$ and suppose that ray bounds hold at the angles $\phi$ and $-\phi$ with constants $K_\phi$ and $K_{-\phi}$. Let $\frac{\pi}{2}-\phi < \theta < \pi$. There exists a constant $C_{\phi,\theta}$, depending only on $\phi$ and $\theta$, such that for any $m \in \H^\infty_0(\Sigma_\theta)$ we have
\begin{equation}
\label{open-calculus-bound}
\norm{m(A)_X}
\leq C_{\phi,\theta}(K_\phi+K_{-\phi})\norm{m}_{\H^\infty(\Sigma_\theta)},
\end{equation}
where we put $m(0) \ov{\mathrm{def}}{=} 0$. Consequently, $A_X$ is sectorial with $\omega(A_X) \leq \frac{\pi}{2}-\phi$ and $A_X$ has a bounded $\H^\infty(\Sigma_\theta)$-calculus. In particular, if $X$ is $\UMD$, then $A_X$ has a bounded $\H^\infty(\Sigma_\theta)$-calculus for any $\theta > \frac{\pi}{2}$, with $\norm{m(A_X)} \leq 2C_{0,\theta}\beta_{p,X}\norm{m}_{\H^\infty(\Sigma_\theta)}$.
\end{prop}

\begin{proof}
\textit{Step 1: a decomposition of $m$.} Let $m \in \H^\infty_0(\Sigma_\theta)$, with $|m(\lambda)| \leq C\min\{|\lambda|^{s_0},|\lambda|^{-s_0}\}$, and fix $\theta_1 \ov{\mathrm{def}}{=} \frac{1}{2}(\theta+\frac{\pi}{2}-\phi)$, so that $\frac{\pi}{2}-\phi < \theta_1 < \theta$. For $j \in \{1,-1\}$ and $u \in \R$, we put $M_j(u) \ov{\mathrm{def}}{=} m(\e^{u-\i j\theta_1})$ and $M_0(u) \ov{\mathrm{def}}{=} m(\e^u)$. These functions belong to $\L^1(\R) \cap \L^\infty(\R)$, with $\norm{M_j}_{\L^\infty} \leq \norm{m}_{\H^\infty(\Sigma_\theta)}$. We use the Fourier transform $\hat{F}(s) \ov{\mathrm{def}}{=} \int_\R \e^{-\i su}F(u)\d u$. The function $\zeta \mapsto \e^{-\i s\zeta}m(\e^\zeta)$ is holomorphic on the strip $\{|\Im \zeta| < \theta\}$, and its integrals on the vertical segments $[\pm R,\pm R-\i j\theta_1]$ tend to $0$ as $R \to \infty$ by the decay of $m$. By Cauchy's theorem and $\e^{-\i s(u-\i j\theta_1)}=\e^{-\i su}\e^{-j\theta_1s}$, we obtain
\begin{equation}
\label{contour-shift}
\hat{M_0}(s)
=\int_\R \e^{-\i s(u-\i j\theta_1)}m(\e^{u-\i j\theta_1})\d u
=\e^{-j\theta_1s}\hat{M_j}(s),
\quad \text{that is} \quad
\hat{M_j}(s)=\e^{j\theta_1s}\hat{M_0}(s).
\end{equation}
Let $\chi_1 \co \R \to [0,1]$ be a smooth function equal to $0$ on $(-\infty,-1]$ and to $1$ on $[1,\infty)$, and put $\chi_{-1} \ov{\mathrm{def}}{=} 1-\chi_1$. We define $G_j$ by its Fourier transform
$$
\hat{G_j}(s)
\ov{\mathrm{def}}{=} \chi_j(s)\frac{\e^{-j(\theta_1+\phi)s}}{\Gamma(1-\i s)}.
$$
By Stirling's formula in the strip $\{\frac{1}{2} \leq \Re\zeta \leq \frac{3}{2}\}$ and Cauchy's estimates, the function $\frac{1}{\Gamma(1-\i s)}$ and its first two derivatives are bounded by a constant times $(1+|s|)\e^{\frac{\pi}{2}|s|}$. On the support of $\chi_j$, we have $js \geq -1$, and $\theta_1+\phi > \frac{\pi}{2}$. Hence $\hat{G_j}$ and its first two derivatives are bounded by a constant times the function
$$
s \mapsto (1+|s|)\e^{-(\theta_1+\phi-\frac{\pi}{2})|s|},
$$
and two integrations by parts in the inverse Fourier transform show that there exists a constant $C'$ such that $|G_j(u)| \leq C'\min\{1,u^{-2}\}$ for any $u \in \R$. In particular $G_j$ belongs to $\L^1(\R)$, with a norm depending only on $\phi$, $\theta$ and $\chi_1$. We put $k_j \ov{\mathrm{def}}{=} G_j*M_j$, so that
$$
\norm{k_j}_{\L^\infty(\R)}
\leq \norm{G_j}_{\L^1(\R)}\norm{m}_{\H^\infty(\Sigma_\theta)}.
$$

Consider the function
$$
K_j(v)
\ov{\mathrm{def}}{=} \e^{-\i j\phi}\e^v\exp\big(-\e^{-\i j\phi}\e^v\big),
\quad v \in \R.
$$
It is integrable since $|K_j(v)|=\e^v\exp(-\cos\phi\,\e^v)$. The change of variable $t=\e^v$ and \eqref{Laplace-gamma} with $w=\e^{-\i j\phi}$ give $\hat{K_j}(s)=\Gamma(1-\i s)\e^{j\phi s}$. Consequently,
$$
\widehat{K_j*k_j}(s)
=\Gamma(1-\i s)\e^{j\phi s}\cdot\chi_j(s)\frac{\e^{-j(\theta_1+\phi)s}}{\Gamma(1-\i s)}\cdot\e^{j\theta_1s}\hat{M_0}(s)
=\chi_j(s)\hat{M_0}(s),
$$
and $\widehat{K_1*k_1}+\widehat{K_{-1}*k_{-1}}=\hat{M_0}$. The functions $M_0$ and $K_j*k_j$ are integrable, since $K_j,k_j \in \L^1(\R)$, and continuous, since $K_j \in \L^1(\R)$ and $k_j \in \L^\infty(\R)$. So the injectivity of the Fourier transform on $\L^1(\R)$ gives $M_0=K_1*k_1+K_{-1}*k_{-1}$ almost everywhere, hence everywhere. Let $\lambda > 0$. Writing $M_0(\log\lambda)=\sum_j \int_\R K_j(v)k_j(\log\lambda-v)\d v$ and making the change of variable $v=\log(t\lambda)$, $t > 0$, we obtain
$$
m(\lambda)
=\sum_{j \in \{1,-1\}}\int_0^\infty k_j(-\log t)\e^{-\i j\phi}\lambda\e^{-t\e^{-\i j\phi}\lambda}\d t
=m_{-\phi,N_1}(\lambda)+m_{\phi,N_{-1}}(\lambda),
$$
with the notation \eqref{eq:laplace} and $N_{\pm 1}(t) \ov{\mathrm{def}}{=} k_{\pm 1}(-\log t)$. Both sides vanish at $\lambda=0$. By Proposition \ref{prop:laplace}, we obtain \eqref{open-calculus-bound} with $C_{\phi,\theta}=\max\{\norm{G_1}_{\L^1},\norm{G_{-1}}_{\L^1}\}$.

\textit{Step 2: sectoriality.} We check the assumption of Lemma \ref{lemma:sectorial} with $\omega=\frac{\pi}{2}-\phi$. Let $\omega' \in (\omega,\pi)$, put $\theta' \ov{\mathrm{def}}{=} \frac{1}{2}(\omega+\omega')$ and let $\mu \in \Sigma_{\pi-\omega'}$. For $n \geq 1$, consider $r_{\mu,n}(\lambda) \ov{\mathrm{def}}{=} \frac{\mu}{\mu+\lambda}\frac{n\lambda}{1+n\lambda}$. For $\lambda \in \Sigma_{\theta'}$, the angle between $-\mu$ and $\lambda$ is at least $\omega'-\theta'$, so that $|\mu+\lambda| \geq |\mu|\sin(\min\{\omega'-\theta',\frac{\pi}{2}\})$ and $|\mu+\lambda| \geq |\lambda|\sin(\min\{\omega'-\theta',\frac{\pi}{2}\})$. In the same way, $|1+n\lambda| \geq n|\lambda|\sin(\min\{\pi-\theta',\frac{\pi}{2}\})$. Hence $r_{\mu,n} \in \H^\infty_0(\Sigma_{\theta'})$ and $\norm{r_{\mu,n}}_{\H^\infty(\Sigma_{\theta'})} \leq C_{\omega'}$, where $C_{\omega'}$ does not depend on $\mu$ and $n$. By Step 1 applied with $\theta'$, we have $\norm{r_{\mu,n}(A)_X} \leq C_{\phi,\theta'}C_{\omega'}(K_\phi+K_{-\phi})$. Since $r_{\mu,n}(\lambda) \to r_\mu(\lambda)$ for $\lambda > 0$, $r_{\mu,n}(0)=0$ and $r_\mu(0)=1$, dominated convergence in \eqref{pairing-spectral} gives $[r_\mu(A)^0_Xf,g]=\lim_n [r_{\mu,n}(A)^0_Xf,g]+[(P_0 \ot \Id_X)f,g]$ for $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$. By Lemma \ref{lemma:P0}, the assumption of Lemma \ref{lemma:sectorial} holds with $M_{\omega'}=C_{\phi,\theta'}C_{\omega'}(K_\phi+K_{-\phi})+1$. Lemma \ref{lemma:sectorial} gives the sectoriality and the equality $m(A_X)=m(A)_X$ for $m \in \H^\infty_0(\Sigma_\theta)$, so that \eqref{open-calculus-bound} is the boundedness of the $\H^\infty(\Sigma_\theta)$-calculus. The last assertion follows from Theorem \ref{thm:real-time}.
\end{proof}

\begin{remark}
\normalfont
The last assertion of Proposition \ref{prop:open-calculus} overlaps with the theorem of Hieber and Pr\"uss \cite[Theorem 10.7.12 p.~462]{HvNVW17}, which concerns positive, not necessarily symmetric, contraction semigroups. Its proof uses transference and a dilation theorem, and gives a bound depending on $\beta_{p,X}^2$ and on the norm of the Hilbert transform on $\L^p(\R,X)$. As observed by Xu \cite[proof of Theorem 4]{Xu15}, Fendler's dilation theorem for regular contractions \cite{Fen98} allows one to remove the positivity assumption, and a symmetric contraction semigroup consists of regular operators on $\L^p(\Omega)$. Proposition \ref{prop:open-calculus} gives a proof without dilation for symmetric contraction semigroups, with a bound linear in $\beta_{p,X}$.
\end{remark}

\subsection{An endpoint multiplier theorem}
\label{subsec:endpoint}

Recall the class $\H^\infty_J(\Sigma_\theta)$ and the norm $\norm{\cdot}_{\theta,J}$ of Section \ref{subsec:sectorial}.

\begin{prop}
\label{prop:endpoint}
Let $0 < \phi_1 < \phi_0 < \frac{\pi}{2}$, $\alpha \geq 0$ and $K_* \geq 0$. Suppose that a ray bound holds at the angle $0$ with constant $K_0$, and that for any $\phi \in [\phi_1,\phi_0)$ ray bounds hold at the angles $\pm\phi$ with
\begin{equation}
\label{eq:polynomial}
K_\phi+K_{-\phi}
\leq K_*(\phi_0-\phi)^{-\alpha}.
\end{equation}
Put $\theta_* \ov{\mathrm{def}}{=} \frac{\pi}{2}-\phi_0$ and let $J > \alpha+\frac{1}{2}$. Then for any $m \in \H^\infty_J(\Sigma_{\theta_*})$, the spectral multiplier $m(A)_X$ is bounded and
$$
\norm{m(A)_X}
\leq C\big(\norm{m}_{\theta_*,J}+|m(0)|\big),
$$
where $C$ depends only on $\phi_0$, $\phi_1$, $\alpha$, $J$, $K_*$ and $K_0$.
\end{prop}

\begin{proof}
\textit{Step 1: imaginary powers.} Let $s \in \R$ with $|s| \geq s_0 \ov{\mathrm{def}}{=} \frac{1}{\phi_0-\phi_1}$. We apply \eqref{eq:imag-ray} with $\psi=-\sgn(s)\phi$, where $\phi \ov{\mathrm{def}}{=} \phi_0-\frac{1}{|s|} \in [\phi_1,\phi_0)$. Using \eqref{eq:polynomial} and \eqref{Stirling}, we obtain
$$
\norm{I_s(A)_X}
\leq K_*|s|^\alpha\e^{-\phi|s|}\frac{\e^{\frac{\pi}{2}|s|}}{(\pi|s|)^{\frac{1}{2}}}
=K_*|s|^\alpha\e^{-\phi_0|s|+1}\frac{\e^{\frac{\pi}{2}|s|}}{(\pi|s|)^{\frac{1}{2}}}
=\frac{\e K_*}{\sqrt{\pi}}|s|^{\alpha-\frac{1}{2}}\e^{\theta_*|s|}.
$$
For $|s| < s_0$, \eqref{eq:imag-ray} with $\psi=0$ gives $\norm{I_s(A)_X} \leq \frac{K_0}{|\Gamma(1-\i s)|}$, which is bounded on this interval. Hence there exists a constant $C_1$ such that
\begin{equation}
\label{eq:endpoint-ips}
\norm{I_s(A)_X}
\leq C_1(1+|s|)^{\alpha-\frac{1}{2}}\e^{\theta_*|s|},
\quad s \in \R.
\end{equation}

\textit{Step 2: Mellin inversion.} Fix $\tau=\frac{1}{2}$ and, for $s \in \R$ and $t > 0$, put
$$
H_s(t)
\ov{\mathrm{def}}{=} \int_0^\infty (t\lambda)^\tau\e^{-t\lambda}m(\lambda)\lambda^{-\i s}\frac{\d\lambda}{\lambda}.
$$
By \cite[Lemma 6]{CaD17}, applied with the angle $\theta_* \in (0,\frac{\pi}{2})$ and the order $J$, we have
\begin{equation}
\label{Mellin-CD}
\norm{H_s}_{\L^\infty(0,\infty)}
\leq C_2(1+|s|)^{-J}\e^{-\theta_*|s|}\norm{m}_{\theta_*,J},
\quad s \in \R,
\end{equation}
with $C_2=C(J)\tau^{-1}(\cos\theta_*)^{-\tau-J}$. Fix $\lambda > 0$. For $t > 0$, the function $u \mapsto (t\e^u)^\tau\e^{-t\e^u}m(\e^u)$ is continuous and integrable on $\R$, and its Fourier transform at $s$ is $H_s(t)$, which is integrable in $s$ by \eqref{Mellin-CD}. By Fourier inversion at $u=\log\lambda$, we have
$$
(t\lambda)^\tau\e^{-t\lambda}m(\lambda)
=\frac{1}{2\pi}\int_\R H_s(t)\lambda^{\i s}\d s.
$$
We multiply by $\lambda\e^{-t\lambda}$ and integrate over $t \in (0,\infty)$. Since $\int_0^\infty (t\lambda)^\tau\lambda\e^{-2t\lambda}\d t=2^{-1-\tau}\Gamma(1+\tau)$ and since Fubini's theorem applies by \eqref{Mellin-CD}, we obtain
\begin{equation}
\label{eq:mellin-endpoint}
m(\lambda)
=\frac{2^\tau}{\pi\Gamma(1+\tau)}\int_\R \lambda^{\i s}m_{0,H_s}(\lambda)\d s,
\quad \lambda > 0,
\end{equation}
which is the representation formula \cite[(6)]{CaD17}.

\textit{Step 3: the operators.} Suppose first that $m(0)=0$. For any $s \in \R$, the functions $I_s$ and $m_{0,H_s}$ define bounded spectral multipliers by Proposition \ref{prop:laplace}, and by multiplicativity
\begin{align*}
\norm{(I_sm_{0,H_s})(A)_X}
&=\norm{I_s(A)_Xm_{0,H_s}(A)_X}
\ov{\eqref{eq:endpoint-ips}}{\leq} C_1(1+|s|)^{\alpha-\frac{1}{2}}\e^{\theta_*|s|}K_0\norm{H_s}_{\L^\infty} \\
&\ov{\eqref{Mellin-CD}}{\leq} C_1C_2K_0(1+|s|)^{\alpha-\frac{1}{2}-J}\norm{m}_{\theta_*,J}.
\end{align*}
The right-hand side is integrable in $s$ since $J > \alpha+\frac{1}{2}$. Let $f \in \cal{D}_p$ and $g \in \cal{D}_{p^*}$. Since $|\lambda^{\i s}m_{0,H_s}(\lambda)| \leq \norm{H_s}_{\L^\infty}$, Fubini's theorem with respect to the finite measures $\mu_{f_k,g_l}$ and \eqref{eq:mellin-endpoint} give
$$
\big|[m(A)^0_Xf,g]\big|
=\frac{2^\tau}{\pi\Gamma(1+\tau)}\bigg|\int_\R \big[(I_sm_{0,H_s})(A)^0_Xf,g\big]\d s\bigg|
\leq C\norm{m}_{\theta_*,J}\norm{f}_{\L^p(\Omega,X)}\norm{g}_{\L^{p^*}(\Omega,X^*)},
$$
and Lemma \ref{lemma:extension} gives the result in this case. In general, we write $m=m1_{(0,\infty)}+m(0)1_{\{0\}}$ and we use Lemma \ref{lemma:P0}.
\end{proof}

\begin{remark}
\normalfont
\label{rem:pi2}
Let $X$ be a $\UMD$ space. The real-time estimate alone gives a H\"ormander-type calculus at the angle $\frac{\pi}{2}$ on the injective part of $A_X$. Indeed, since $\L^p(\Omega,X)$ is reflexive, we have $\L^p(\Omega,X)=\ker A_X \oplus \ovl{\Ran A_X}$ by \cite[Proposition 10.1.9 p.~367]{HvNVW17}, and the part $A_1$ of $A_X$ in $Y \ov{\mathrm{def}}{=} \ovl{\Ran A_X}$ is injective, sectorial, with dense range. By Proposition \ref{prop:open-calculus} and \cite[Proposition 10.2.18 p.~386]{HvNVW17}, $A_1$ has a bounded $\H^\infty(\Sigma_\theta)$-calculus for any $\theta > \frac{\pi}{2}$. Approximating $\lambda^{\i s}$ by the functions $\lambda^{\i s}\frac{n\lambda}{1+n\lambda}\frac{n}{n+\lambda}$ of $\H^\infty_0(\Sigma_\theta)$, which are uniformly bounded, and using Lemma \ref{lemma:sectorial} and dominated convergence in \eqref{pairing-spectral}, we see that the imaginary powers of $A_1$ are the restrictions of the operators $I_s(A)_X$ to $Y$. By \eqref{eq:imag-ray} with $\psi=0$ and \eqref{Stirling}, we have $\norm{A_1^{-\i s}} \leq \tilde{v}(s)\e^{\frac{\pi}{2}|s|}$ with $\tilde{v}(s)=C\beta_{p,X}(1+|s|)^{-\frac{1}{2}}$. For $J > \frac{1}{2}$, the weight $v(s)=(1+|s|)^J$ is strongly admissible \cite[Example 2.4 p.~1364]{HaP23} and $\frac{\tilde{v}}{v} \in \L^1(\R)$. By \cite[Theorem 1.6 (a) p.~1359]{HaP23} with $\omega=\frac{\pi}{2}$, the operator $A_1$ has a bounded $\Hor^{J,2}(\Sigma_{\frac{\pi}{2}})$-calculus for any $J > \frac{1}{2}$. At an angle $\theta_* < \frac{\pi}{2}$, the same theorem combined with \eqref{eq:endpoint-ips} gives an alternative proof of Proposition \ref{prop:endpoint} with the same threshold $J > \alpha+\frac{1}{2}$. In the scalar case, the order $J > 1$ is obtained in \cite[Corollary 1.7 p.~1359]{HaP23} at the angle $\omega_p$, with an $R$-bounded calculus.
\end{remark}

\section{The rotated inequality}
\label{sec:rotation}

In this section, we study the condition \eqref{eq:rotated} for $\psi \neq 0$. By Theorem \ref{thm:rays} and Proposition \ref{prop:open-calculus}, a function on $X \times X^*$ which is admissible at the angles $\pm\phi$ gives a bounded $\H^\infty(\Sigma_\theta)$-calculus for any $\theta > \frac{\pi}{2}-\phi$, uniformly over all symmetric contraction semigroups.

\subsection{A Hessian criterion}
\label{subsec:Hessian}

\begin{lemma}
\label{lemma:Hessian}
Let $Q \co Z \to \R$ be a twice Fr\'echet differentiable convex function such that $Q \circ M_\sigma=Q$ for any $\sigma \in \T$ and $0 \leq Q \leq C\Phi$. Suppose that there exist $c > 0$ and $\kappa \geq 0$ such that for any $z,h \in Z$
\begin{equation}
\label{eq:skew}
\D^2Q(z)[h,h] \geq 2c|b(h)|
\quad \text{and} \quad
\big|\D^2Q(z)[h,J_0h]\big| \leq \kappa\,\D^2Q(z)[h,h].
\end{equation}
Then $Q$ is $(\psi,C,c(\cos\psi-\kappa|\sin\psi|))$-admissible for any $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$ such that $\cos\psi-\kappa|\sin\psi| > 0$.
\end{lemma}

\begin{proof}
By \eqref{R-psi-J0}, for any $u,h \in Z$ we have
\begin{equation}
\label{eq:rotation-hessian}
\D^2Q(u)[h,R_\psi h]
=\cos\psi\,\D^2Q(u)[h,h]+\sin\psi\,\D^2Q(u)[h,J_0h]
\ov{\eqref{eq:skew}}{\geq} (\cos\psi-\kappa|\sin\psi|)\D^2Q(u)[h,h].
\end{equation}
Let $z,w \in Z$ and $h \ov{\mathrm{def}}{=} z-w$. Since $\D Q \co Z \to Z_\R^*$ is Fr\'echet differentiable, where $Z_\R^*$ is the dual of the underlying real space, the function $g \co [0,1] \to \R$, $t \mapsto \D Q(w+th)[R_\psi h]$ is differentiable with $g'(t)=\D^2Q(w+th)[h,R_\psi h]$. For any $t \in [0,1]$, we have
$$
g'(t)
\ov{\eqref{eq:rotation-hessian}}{\geq} (\cos\psi-\kappa|\sin\psi|)\D^2Q(w+th)[h,h]
\ov{\eqref{eq:skew}}{\geq} 2c(\cos\psi-\kappa|\sin\psi|)|b(h)|.
$$
By the mean value theorem, we deduce that
$$
\big(\D Q(z)-\D Q(w)\big)[R_\psi h]
=g(1)-g(0)
\geq 2c(\cos\psi-\kappa|\sin\psi|)|b(h)|.
$$
Since $\partial Q(z)=\{\D Q(z)\}$, this is \eqref{eq:rotated}.
\end{proof}

For a positive semidefinite real bilinear form $H$ on $Z$, the second condition of \eqref{eq:skew} is a comparison of the eigenvalues of $H$ on the real planes $\Span_\R\{h,J_0h\}$, that is on the complex lines of $Z$. Indeed, fix $h \neq 0$ and equip the plane $\Pi_h \ov{\mathrm{def}}{=} \Span_\R\{h,J_0h\}$ with the Euclidean structure for which $(h,J_0h)$ is an orthonormal basis. Then $J_0$ acts on $\Pi_h$ as the rotation of angle $\frac{\pi}{2}$. Let $0 \leq \varrho_1 \leq \varrho_2$ be the eigenvalues of $H|_{\Pi_h}$ and let $(e_1,e_2)$ be an orthonormal basis of eigenvectors with $J_0e_1=e_2$. Suppose that $\varrho_1 > 0$. For $v=\cos t\,e_1+\sin t\,e_2$ with $\cos t \neq 0$, we have $J_0v=-\sin t\,e_1+\cos t\,e_2$, hence
$$
\frac{H[v,J_0v]}{H[v,v]}
=\frac{(\varrho_2-\varrho_1)\sin t\cos t}{\varrho_1\cos^2t+\varrho_2\sin^2t}
=\frac{(\varrho_2-\varrho_1)u}{\varrho_1+\varrho_2u^2},
\quad u \ov{\mathrm{def}}{=} \tan t.
$$
The modulus of the right-hand side is maximal at $|u|=\sqrt{\frac{\varrho_1}{\varrho_2}}$, and we obtain
$$
\sup_{v \in \Pi_h \backslash \{0\}}\frac{|H[v,J_0v]|}{H[v,v]}
=\frac{\varrho_2-\varrho_1}{2\sqrt{\varrho_1\varrho_2}}.
$$
If $\varrho_1=0 < \varrho_2$, the quotient is unbounded on the vectors with $H[v,v] > 0$, and if $\varrho_1=\varrho_2=0$, then $H$ vanishes on $\Pi_h$. Hence the second condition of \eqref{eq:skew} means that the ratio $\frac{\varrho_2}{\varrho_1}$ is bounded on the complex lines where $H$ does not vanish, uniformly in the base point.

\subsection{The properties of the value function do not imply the rotated inequality}
\label{subsec:failure}

\begin{prop}
\label{prop:failure}
Let $p=2$ and $X=\Cbb^2$ with its Euclidean norm, so that $\beta_{2,X}=1$. There exists a function $Q$ on $X \times X^*$ with $\frac{1}{2}\Phi \leq Q \leq \Phi$, which is continuous, invariant under the maps $(x,y) \mapsto (\sigma x,\tau y)$, $\sigma,\tau \in \T$, homogeneous in the sense of Theorem \ref{thm:envelope}, such that $Q-\frac{1}{2}\Re(\lambda b)$ is convex for any $\lambda \in \T$, and such that $Q$ is not $(\psi,C,c)$-admissible for any $\psi \neq 0$ and any $C,c > 0$. There also exist functions $Q_n$ with the same properties which are continuously differentiable and such that no angle $\psi \neq 0$ is admissible for all of them with fixed constants.
\end{prop}

\begin{proof}
We identify $X^*$ with $\Cbb^2$ via the bilinear pairing $b(x,y)=x_1y_1+x_2y_2$ and we put
$$
Q(x,y)
\ov{\mathrm{def}}{=} \frac{1}{4}\Big(\norm{x}_2^2+\norm{y}_2^2+\max\{|x_1|^2,|x_2|^2\}\Big).
$$
Since $\Phi(x,y)=\frac{1}{2}(\norm{x}_2^2+\norm{y}_2^2)$ and $\max\{|x_1|^2,|x_2|^2\} \leq \norm{x}_2^2$, we have $\frac{1}{2}\Phi \leq Q \leq \Phi$. The invariance and the homogeneity are clear. For $\lambda \in \T$, we have
$$
\frac{1}{4}\big(\norm{x}_2^2+\norm{y}_2^2\big)-\frac{1}{2}\Re\big(\lambda b(x,y)\big)
=\frac{1}{4}\sum_{k=1}^2 \big(|x_k|^2+|y_k|^2-2\Re(\lambda x_ky_k)\big)
=\frac{1}{4}\sum_{k=1}^2 \big|x_k-\ovl{\lambda y_k}\big|^2,
$$
which is a convex function, and the function $x \mapsto \max\{|x_1|^2,|x_2|^2\}$ is convex. Hence $Q-\frac{1}{2}\Re(\lambda b)$ is convex.

Fix $\psi \neq 0$ with $|\psi| < \frac{\pi}{2}$ and choose $u \in \R$ such that $\Re(\e^{\i\psi}(1+\i u))=\cos\psi-u\sin\psi < 0$. Put $h \ov{\mathrm{def}}{=} (1+\i u,0)$, $x_0 \ov{\mathrm{def}}{=} (1,1)$ and, for $\epsi > 0$, $z_\pm \ov{\mathrm{def}}{=} (x_0\pm\epsi h,0) \in Z$. Then $|1+\epsi(1+\i u)|^2=(1+\epsi)^2+\epsi^2u^2 > 1$ and $|1-\epsi(1+\i u)|^2=(1-\epsi)^2+\epsi^2u^2 < 1$ for small $\epsi > 0$. Hence $Q$ is differentiable at $z_\pm$, and the maximum uses the first coordinate at $z_+$ and the second one at $z_-$. Write $x_\pm \ov{\mathrm{def}}{=} x_0\pm\epsi h=(x_{\pm,1},x_{\pm,2})$. For $k=(k_1,0)$ with $k_1=(k_{11},k_{12}) \in \Cbb^2$, we obtain
$$
\D Q(z_+)[k]-\D Q(z_-)[k]
=\frac{1}{2}\sum_{i=1}^2\Re\big(\ovl{(x_{+,i}-x_{-,i})}k_{1i}\big)+\frac{1}{2}\Re\big(\ovl{x_{+,1}}k_{11}\big)-\frac{1}{2}\Re\big(\ovl{x_{-,2}}k_{12}\big).
$$
With $k=R_\psi(z_+-z_-)=(2\epsi\e^{\i\psi}h,0)$, we have $k_{11}=2\epsi\e^{\i\psi}(1+\i u)$, $k_{12}=0$, $x_{+,1}-x_{-,1}=2\epsi(1+\i u)$, $x_{+,2}-x_{-,2}=0$ and $x_{+,1}=1+\epsi(1+\i u)$. Hence
\begin{align*}
\big(\D Q(z_+)-\D Q(z_-)\big)[R_\psi(z_+-z_-)]
&=\frac{1}{2}\Re\big(4\epsi^2(1+u^2)\e^{\i\psi}\big) \\
&\quad+\frac{1}{2}\Re\big(2\epsi(1+\epsi(1-\i u))\e^{\i\psi}(1+\i u)\big) \\
&=2\epsi^2(1+u^2)\cos\psi+\epsi\Re\big(\e^{\i\psi}(1+\i u)\big)+\epsi^2(1+u^2)\cos\psi \\
&=\epsi\Re\big(\e^{\i\psi}(1+\i u)\big)+3\epsi^2(1+u^2)\cos\psi.
\end{align*}
This is negative for small $\epsi > 0$, while $b(z_+-z_-)=b(2\epsi h,0)=0$. This contradicts \eqref{eq:rotated}.

For the second assertion, replace the maximum by $(|x_1|^{2n}+|x_2|^{2n})^{\frac{1}{n}}=\norm{x}_{2n}^2$, $n \in \N$. The resulting functions $Q_n$ are continuously differentiable, convex, and satisfy the same bounds and convexity properties, since $\norm{x}_{2n} \leq \norm{x}_2$. At the points $z_\pm$, the derivatives of $\norm{\cdot}_{2n}^2$ converge to those of the maximum as $n \to \infty$, since one coordinate has strictly larger modulus. Hence for each fixed $\psi \neq 0$, a sufficiently large $n$ gives the same contradiction.
\end{proof}

\begin{remark}
\normalfont
In the situation of Proposition \ref{prop:failure}, the value function itself is admissible at every angle. Indeed, by Example \ref{ex:Hilbert} and Example \ref{ex:admissible}, $Q_c=\Phi$ is $(\psi,1,\cos\psi)$-admissible for any $|\psi| < \frac{\pi}{2}$ and any $0 < c \leq 1$. Proposition \ref{prop:failure} only shows that an argument based on the properties listed in Theorem \ref{thm:envelope} must use more information on the extremal problem \eqref{eq:envelope}.
\end{remark}

\subsection{Subquotients}
\label{subsec:subquotients}

\begin{prop}
\label{prop:subquotients}
Let $U$ be a reflexive Banach space and $\psi \in (-\frac{\pi}{2},\frac{\pi}{2})$. Suppose that there exists a continuously Fr\'echet differentiable $(\psi,C,c)$-admissible function $Q_U$ on $U \times U^*$ such that $Q_U \geq a\Phi_U$ for some $a > 0$. Let $V \subset Y$ be closed subspaces of $U$ and let $X \ov{\mathrm{def}}{=} \frac{Y}{V}$ with the quotient norm. Then there exists a $(\psi,C,c)$-admissible function $Q_X$ on $X \times X^*$ with $Q_X \geq a\Phi_X$.
\end{prop}

\begin{proof}
We use the annihilator $V^\perp \ov{\mathrm{def}}{=} \{\eta \in U^* : \eta|_V=0\}$ and the closed subspace $W \ov{\mathrm{def}}{=} Y \times V^\perp$ of $U \times U^*$. We define $P \co W \to X \times X^*$ by $P(u,\eta) \ov{\mathrm{def}}{=} (u+V,\tilde{\eta})$, where $\tilde{\eta}(u'+V) \ov{\mathrm{def}}{=} \eta(u')$ for $u' \in Y$. The map $P$ is complex linear, $\norm{\tilde\eta}_{X^*} \leq \norm{\eta}_{U^*}$, and $P$ is onto. Indeed, a functional $\zeta \in X^*$ defines a functional $u' \mapsto \zeta(u'+V)$ on $Y$ of norm $\norm{\zeta}_{X^*}$, and a Hahn--Banach extension $\eta \in U^*$ with the same norm belongs to $V^\perp$ and satisfies $\tilde{\eta}=\zeta$. Moreover, $P$ commutes with $R_\psi$ and $M_\sigma$ and, for $w=(u,\eta) \in W$, we have
\begin{equation}
\label{P-preserves-b}
b_X(Pw)
=\tilde{\eta}(u+V)
=\eta(u)
=b_U(w).
\end{equation}
For $z \in X \times X^*$, we put $Q_X(z) \ov{\mathrm{def}}{=} \inf\{Q_U(w) : w \in W,\ Pw=z\}$.

\textit{Bounds and attainment.} For $z=(x,\zeta)$, the infimum of $\norm{u}$ over the lifts $u \in Y$ of $x$ is $\norm{x}_X$, and the infimum of $\norm{\eta}$ over $\eta \in V^\perp$ with $\tilde{\eta}=\zeta$ is $\norm{\zeta}_{X^*}$, attained by the Hahn--Banach extension. Hence $\inf\{\Phi_U(w) : Pw=z\}=\Phi_X(z)$, and $a\Phi_X \leq Q_X \leq C\Phi_X$. The fibre $P^{-1}(z)$ is a closed affine subspace of the reflexive space $W$. A minimizing sequence is bounded by the lower bound $a\Phi_U \leq Q_U$, hence has a weakly convergent subsequence, and $Q_U$ is weakly lower semicontinuous since it is convex and continuous. Consequently, the infimum is attained.

\textit{Convexity and invariance.} If $z_1,z_2 \in X \times X^*$ have minimizing lifts $w_1,w_2$ and $t \in [0,1]$, then $tw_1+(1-t)w_2$ is a lift of $tz_1+(1-t)z_2$, so that $Q_X(tz_1+(1-t)z_2) \leq tQ_X(z_1)+(1-t)Q_X(z_2)$. Since $PM_\sigma=M_\sigma P$ and $Q_U \circ M_\sigma=Q_U$, we have $Q_X \circ M_\sigma=Q_X$. By the bounds and Lemma \ref{lemma:Lipschitz}, $Q_X$ is continuous.

\textit{Subgradients.} Let $\xi \in \partial Q_X(z)$ and let $w \in W$ be a minimizing lift of $z$. For any $w' \in W$, we have
$$
Q_U(w')
\geq Q_X(Pw')
\geq Q_X(z)+\xi[Pw'-z]
=Q_U(w)+(\xi \circ P)[w'-w].
$$
Hence $\xi \circ P$ is a subgradient of the restriction $Q_U|_W$ at $w$. Since $Q_U$ is Fr\'echet differentiable, this restriction is Fr\'echet differentiable at $w$ with derivative $\D Q_U(w)|_W$, so that $\xi \circ P=\D Q_U(w)|_W$. Now let $z,z' \in X \times X^*$, $\xi \in \partial Q_X(z)$, $\xi' \in \partial Q_X(z')$ and let $w,w'$ be minimizing lifts. Since $R_\psi(w-w') \in W$ and $PR_\psi(w-w')=R_\psi(z-z')$, we obtain
$$
(\xi-\xi')[R_\psi(z-z')]
=\big(\D Q_U(w)-\D Q_U(w')\big)[R_\psi(w-w')]
\ov{\eqref{eq:rotated}}{\geq} 2c|b_U(w-w')|
\ov{\eqref{P-preserves-b}}{=} 2c|b_X(z-z')|.
$$
This completes the proof.
\end{proof}

\begin{prop}
\label{prop:Lp-witness}
Let $(S,\nu)$ be a $\sigma$-finite measure space and $2 < p < \infty$. Let $0 < \epsi < \frac{1}{2}$, put $p_\epsi \ov{\mathrm{def}}{=} \frac{p-2\epsi}{1-\epsi}$ and $\delta \ov{\mathrm{def}}{=} \frac{2p^*(p^*-1)\epsi}{85}$, and let $Q_{\mathrm{sc}}$ be the Nazarov--Treil function on $\Cbb \times \Cbb$ defined in \cite[(21)]{CaD17} with these parameters. For $(x,y) \in \L^p(S) \times \L^{p^*}(S)$, put
$$
Q_U(x,y)
\ov{\mathrm{def}}{=} \int_S Q_{\mathrm{sc}}\big(x(s),\ovl{y(s)}\big)\d\nu(s).
$$
Then $Q_U$ is continuously Fr\'echet differentiable, $p^*\Phi \leq Q_U \leq (1+\delta)p\Phi$, and $Q_U$ is $(\psi,(1+\delta)p,\delta\cos\psi)$-admissible for any $|\psi| \leq \vartheta_{p_\epsi}$. Consequently, for any symmetric contraction semigroup, any $|\psi| \leq \vartheta_{p_\epsi}$ and any subquotient $X$ of $\L^p(S)$, ray bounds hold on $\L^p(\Omega,X)$ at the angle $\psi$ with
\begin{equation}
\label{explicit-K}
K_\psi
\leq \frac{(1+\delta)p}{\delta\cos\psi}
=\frac{85(1+\delta)(p-1)^2}{2\epsi\cos\psi}.
\end{equation}
Moreover, \eqref{eq:polynomial} holds with $\phi_0=\vartheta_p$ and $\alpha=1$. The same conclusions hold for $1 < p < 2$ by exchanging the roles of $p$ and $p^*$, and for $p=2$ with the function $\Phi$ of Example \ref{ex:admissible} at every angle $|\psi| < \frac{\pi}{2}$.
\end{prop}

\begin{proof}
By \cite[Proposition 14]{CaD17}, $Q_{\mathrm{sc}} \in \cal{C}^1(\R^4)$, $0 \leq Q_{\mathrm{sc}}(\zeta,\eta) \leq (1+\delta)(|\zeta|^p+|\eta|^{p^*})$, and the partial derivatives satisfy $2|\partial_\zeta Q_{\mathrm{sc}}| \leq (p+2\delta)\max\{|\zeta|^{p-1},|\eta|\}$ and $2|\partial_\eta Q_{\mathrm{sc}}| \leq (p^*+(2-p^*)\delta)|\eta|^{p^*-1}$. By the definition \cite[(21)]{CaD17}, $Q_{\mathrm{sc}}(\zeta,\eta)=|\zeta|^p+|\eta|^{p^*}+\delta\Theta(\zeta,\eta)$ with $\Theta \geq 0$, since $p^* < 2$. Moreover, $Q_{\mathrm{sc}}$ only depends on $|\zeta|$ and $|\eta|$.

\textit{Bounds.} Integrating, we obtain $\norm{x}_p^p+\norm{y}_{p^*}^{p^*} \leq Q_U(x,y) \leq (1+\delta)(\norm{x}_p^p+\norm{y}_{p^*}^{p^*})$. Since $p^* \leq p$, we have
$$
p^*\Phi(x,y)
\leq \norm{x}_p^p+\norm{y}_{p^*}^{p^*}
\leq p\Phi(x,y),
$$
which gives the bounds. The invariance under $M_\sigma$ follows from the dependence on the moduli.

\textit{Differentiability.} The derivative bounds show that $|\nabla Q_{\mathrm{sc}}(x,\ovl{y})| \lesssim |x|^{p-1}+|y|+|y|^{p^*-1}$, where the first two terms belong to $\L^{p^*}(S)$ when $(x,y) \in \L^p \times \L^{p^*}$ and the last one belongs to $\L^p(S)$. If $(x_n,y_n) \to (x,y)$ in $\L^p \times \L^{p^*}$, then from any subsequence we can extract a further subsequence converging almost everywhere and dominated by functions $F \in \L^p(S)$ and $G \in \L^{p^*}(S)$. By dominated convergence along this subsequence, the maps $(x,y) \mapsto \partial_\zeta Q_{\mathrm{sc}}(x,\ovl{y})$ and $(x,y) \mapsto \partial_\eta Q_{\mathrm{sc}}(x,\ovl{y})$ are continuous with values in $\L^{p^*}(S)$ and in $\L^p(S)$. The fundamental theorem of calculus on segments then shows that $Q_U$ is continuously Fr\'echet differentiable, with
$$
\D Q_U(x,y)[k]
=\int_S \D Q_{\mathrm{sc}}\big(x(s),\ovl{y(s)}\big)\big[(k_1(s),\ovl{k_2(s)})\big]\d\nu(s),
\quad k=(k_1,k_2).
$$

\textit{Rotated inequality.} For $\alpha,\beta,\zeta,\eta \in \Cbb$ and $|\phi| \leq \vartheta_{p_\epsi}$, \cite[Corollary 18]{CaD17} states, in our notation, that
$$
\big(\D Q_{\mathrm{sc}}(\zeta+\alpha,\eta+\beta)-\D Q_{\mathrm{sc}}(\zeta,\eta)\big)\big[(\e^{\i\phi}\alpha,\e^{-\i\phi}\beta)\big]
\geq 2\delta\cos\phi\,|\alpha||\beta|.
$$
Indeed, for a real function $Q$ on $\Cbb^2$ and $\partial_\zeta=\frac{1}{2}(\partial_{\zeta_1}-\i\partial_{\zeta_2})$, the quantity $2\Re(\e^{\i\phi}\alpha\,\partial_\zeta Q)$ is the real directional derivative of $Q$ in the direction $\e^{\i\phi}\alpha$ of the first variable, so that the function $F_{\alpha,\beta}$ of \cite[(24)]{CaD17} is $\xi \mapsto \D Q(\xi)[(\e^{\i\phi}\alpha,\e^{-\i\phi}\beta)]$. Let $z=(x,y)$, $w=(u,v)$ in $\L^p(S) \times \L^{p^*}(S)$ and $h \ov{\mathrm{def}}{=} z-w$. We apply this inequality pointwise with $\zeta=u(s)$, $\eta=\ovl{v(s)}$, $\alpha=h_1(s)$ and $\beta=\ovl{h_2(s)}$. Since $\ovl{\e^{\i\psi}h_2(s)}=\e^{-\i\psi}\beta$, we obtain
\begin{align*}
\big(\D Q_U(z)-\D Q_U(w)\big)[R_\psi h]
&\geq 2\delta\cos\psi\int_S |h_1(s)||h_2(s)|\d\nu(s) \\
&\geq 2\delta\cos\psi\,\bigg|\int_S h_1h_2\d\nu\bigg|
=2\delta\cos\psi\,|b(h)|.
\end{align*}
With $\psi=0$, this inequality shows that $\D Q_U$ is monotone, hence $Q_U$ is convex. This proves the admissibility. The ray bounds \eqref{explicit-K} follow from Proposition \ref{prop:subquotients}, Theorem \ref{thm:rays} and the identity $\frac{p}{p^*(p^*-1)}=(p-1)^2$, which follows from $p^*-1=\frac{1}{p-1}$.

\textit{Polynomial bound.} By \cite[(10)]{CaD17} and \eqref{def-omega-p}, we have $\vartheta_{p_\epsi} \geq \vartheta_p-\frac{2(p-2)\epsi}{p\sqrt{p-1}}$ for any $0 < \epsi < \frac{1}{2}$. Let $\phi_1 \ov{\mathrm{def}}{=} \vartheta_p-\frac{p-2}{2p\sqrt{p-1}}$, which is positive\footnote{Indeed, $\frac{p-2}{2p\sqrt{p-1}} \leq \frac{2\sqrt{p-1}}{p}=\cos\omega_p=\sin\vartheta_p < \vartheta_p$, where the first inequality is $p-2 \leq 4(p-1)$.}, and $\phi \in [\phi_1,\vartheta_p)$. The choice $\epsi \ov{\mathrm{def}}{=} \frac{p\sqrt{p-1}}{2(p-2)}(\vartheta_p-\phi) \in (0,\frac{1}{4}]$ gives $\vartheta_{p_\epsi} \geq \phi$. Since $\cos\phi \geq \cos\vartheta_p=\sin\omega_p=\frac{p-2}{p}$ by \eqref{trigo-omega} and $\delta=\frac{2p^*(p^*-1)\epsi}{85} < \frac{2 \cdot 2 \cdot 1 \cdot \frac{1}{4}}{85}=\frac{1}{85}$, so that $\frac{85(1+\delta)}{2} < 43$, we deduce from \eqref{explicit-K} that
$$
K_\phi+K_{-\phi}
\leq \frac{86(p-1)^2}{\epsi\cos\phi}
\leq 86(p-1)^2\cdot\frac{2(p-2)}{p\sqrt{p-1}\,(\vartheta_p-\phi)}\cdot\frac{p}{p-2}
=\frac{172(p-1)^{\frac{3}{2}}}{\vartheta_p-\phi}.
$$
This is \eqref{eq:polynomial} with $\phi_0=\vartheta_p$, $\alpha=1$, $\phi_1$ as above and $K_*=172(p-1)^{\frac{3}{2}}$. For $1 < p < 2$, we apply the previous construction with the exponent $p^* > 2$ to $\L^{p^*}(S) \times \L^p(S)$ and exchange the two variables. This exchange preserves the pairing $b$, commutes with $R_\psi$, transforms $M_\sigma$ into $M_{\ovl{\sigma}}$ and exchanges the roles of $\Phi$ for $p$ and $p^*$. We also use $\vartheta_p=\vartheta_{p^*}$. For $p=2$, the space $\L^2(S)$ is a Hilbert space and Example \ref{ex:admissible} applies.
\end{proof}

\begin{remark}
\normalfont
\label{rem:better-constant}
The factor $p$ in \eqref{explicit-K} comes from the inequality $\norm{x}_p^p+\norm{y}_{p^*}^{p^*} \leq p\Phi(x,y)$ and can be improved. Let $X$ be a subquotient of $\L^p(S)$ with $p > 2$ and let $Q_X$ be the function on $X \times X^*$ given by Proposition \ref{prop:subquotients}. Since the infimum over the lifts of $\norm{u}^p+\norm{\eta}^{p^*}$ is $\norm{x}^p+\norm{y}^{p^*}$, we have $Q_X(x,y) \leq (1+\delta)(\norm{x}^p+\norm{y}^{p^*})$. In the proof of Proposition \ref{prop:finite-estimate}, the energy at time $0$ is then bounded by $(1+\delta)(\norm{f}^p+\norm{g}^{p^*})$. For $a,b > 0$, the minimum over $u > 0$ of $u^pa^p+u^{-p^*}b^{p^*}$ is attained when $pu^pa^p=p^*u^{-p^*}b^{p^*}$ and is equal to
$$
pu^pa^p
=p\,a^p\bigg(\frac{p^*b^{p^*}}{pa^p}\bigg)^{\frac{1}{p^*}}
=p^{\frac{1}{p}}(p^*)^{\frac{1}{p^*}}ab,
$$
where we used $\frac{p}{p+p^*}=\frac{1}{p^*}$. Following the proofs of Proposition \ref{prop:finite-estimate} and Theorem \ref{thm:rays} with these bounds, we obtain
$$
K_\psi
\leq \frac{(1+\delta)p^{\frac{1}{p}}(p^*)^{\frac{1}{p^*}}}{\delta\cos\psi}
=\frac{85(1+\delta)p^{\frac{1}{p}}(p^*)^{\frac{1}{p^*}}(p-1)^2}{2p\,\epsi\cos\psi}
\leq \frac{85(1+\delta)p^{\frac{1}{p}}(p^*)^{\frac{1}{p^*}}(p-1)}{2\epsi\cos\psi},
$$
since $\frac{1}{\delta}=\frac{85}{2p^*(p^*-1)\epsi}=\frac{85(p-1)^2}{2p\,\epsi}$. Since $p^{\frac{1}{p}} \leq \e^{\frac{1}{\e}}$ and $(p^*)^{\frac{1}{p^*}} \leq \sqrt{2}$, this bound is of order $\frac{p-1}{\epsi\cos\psi}$, as in \cite[Theorem 9]{CaD17}.
\end{remark}

\begin{remark}
\normalfont
\label{rem:direct-transfer}
For subquotients of $\L^p$-spaces, the multiplier theorem of \cite{CaD17} can also be transferred directly. Let $X=\frac{Y}{V}$ with $V \subset Y \subset \L^p(S)$ closed subspaces, and let $T$ be a bounded operator on $\L^p(\Omega)$. By Fubini's theorem, $T \ot \Id_{\L^p(S)}$ extends to an operator on $\L^p(\Omega,\L^p(S))=\L^p(S,\L^p(\Omega))$ with the same norm. The subspaces $\L^p(\Omega,Y)$ and $\L^p(\Omega,V)$ are invariant by density of $\L^p(\Omega) \ot Y$ and $\L^p(\Omega) \ot V$. Moreover, the natural map from $\frac{\L^p(\Omega,Y)}{\L^p(\Omega,V)}$ onto $\L^p(\Omega,X)$ is isometric. Indeed, a simple function with values in $X$ and support of finite measure has lifts with norm arbitrarily close to its norm, obtained by lifting each value, and we conclude by density and completeness. Consequently, $\norm{T \ot \Id_X}_{\cal{L}(\L^p(\Omega,X))} \leq \norm{T}_{\cal{L}(\L^p(\Omega))}$, and the same holds with a factor $d$ if $X$ is $d$-isomorphic to such a subquotient. In particular, \cite[Theorem 1]{CaD17} holds on $\L^p(\Omega,X)$ for these spaces $X$, with the same angle $\omega_p$ and the same order $J > \frac{3}{2}$. In the same way, the bounded calculus of \cite[Corollary 1.7 p.~1359]{HaP23} for the injective part of $A$, of class $\Hor^{\beta,2}(\Sigma_{\omega_p})$ for any $\beta > 1$ in the notation of \cite{HaP23}, transfers to $\L^p(\Omega,X)$. Proposition \ref{prop:Lp-witness} combined with Proposition \ref{prop:endpoint} only gives the order $J > \frac{3}{2}$. So, for subquotients of $\L^p$-spaces, the interest of Proposition \ref{prop:Lp-witness} lies in the explicit admissible functions, not in the multiplier theorem.
\end{remark}

\section{The mixed-norm analyticity angle}
\label{sec:mixed}

Recall that $\omega_{p,r}=\max\{\omega_p,\omega_r\}$ for $1 < p,r < \infty$. The following result is Theorem \ref{thm:intro-mixed}.

\begin{thm}
\label{thm:mixed}
Let $1 < p,r < \infty$ and let $(S,\nu)$ be a $\sigma$-finite measure space. Every symmetric contraction semigroup $(T_t)_{t \geq 0}$ on a $\sigma$-finite measure space $(\Omega,\mu)$ extends to a contractive holomorphic semigroup $(T_{w,X})_{w \in \Sigma_{\frac{\pi}{2}-\omega_{p,r}}}$ on $\L^p(\Omega,X)$ with $X=\L^r(S)$, and $\omega(A_X) \leq \omega_{p,r}$. This angle is optimal. More precisely, there exists a symmetric Markov semigroup on a probability space whose negative generator $A_{\ell^r}$ on $\L^p(\Omega,\ell^r)$ satisfies $\omega(A_{\ell^r})=\omega_{p,r}$.
\end{thm}

\begin{proof}
If $p=r=2$, then $X$ is a Hilbert space, $A_X$ is a positive self-adjoint operator on the Hilbert space $\L^2(\Omega,X)$ and the result is clear. We suppose that $(p,r) \neq (2,2)$, so that $\omega_{p,r} > 0$ and $\phi \ov{\mathrm{def}}{=} \frac{\pi}{2}-\omega_{p,r} < \frac{\pi}{2}$.

\textit{Step 1: a Hessian computation.} Let $n \geq 1$ and consider the function $\Psi(x) \ov{\mathrm{def}}{=} \frac{1}{p}\norm{x}_{\ell^r_n}^p$ on $\Cbb^n$, which is continuously differentiable since $p,r > 1$, with $\D\Psi(0)=0$, and which satisfies $\Psi(\sigma x)=\Psi(x)$ for $\sigma \in \T$. Fix $x \in \Cbb^n$ with $x_j \neq 0$ for all $j$. Near $x$, the function $\Psi$ is smooth. Any $h \in \Cbb^n$ can be written $h_j=\frac{x_j}{|x_j|}(u_j+\i v_j)$ with $u,v \in \R^n$. For the function $\varphi(w)=|w|^r$ on $\Cbb$ and $w \neq 0$, the expansion
$$
|w+t\tfrac{w}{|w|}(u+\i v)|^r
=|w|^r\bigg(1+\frac{2tu}{|w|}+\frac{t^2(u^2+v^2)}{|w|^2}\bigg)^{\frac{r}{2}}
=|w|^r\bigg(1+\frac{rtu}{|w|}+\frac{t^2r((r-1)u^2+v^2)}{2|w|^2}+O(t^3)\bigg)
$$
gives $\D\varphi(w)[h]=r|w|^{r-1}u$ and $\D^2\varphi(w)[h,h]=r|w|^{r-2}((r-1)u^2+v^2)$. We use the inner product $\la a,a'\ra_x \ov{\mathrm{def}}{=} \sum_j |x_j|^{r-2}a_ja'_j$ on $\R^n$, with norm $\norm{\cdot}_x$, and we put $N \ov{\mathrm{def}}{=} \norm{x}_r^r$ and $e \ov{\mathrm{def}}{=} N^{-\frac{1}{2}}(|x_1|,\ldots,|x_n|)$, so that $\norm{e}_x=1$. We decompose $u=ae+u_0$ and $v=be+v_0$ with $\la u_0,e\ra_x=\la v_0,e\ra_x=0$. By polarization, for $k_j=\frac{x_j}{|x_j|}(u'_j+\i v'_j)$ we obtain
$$
\D N(x)[h]=rN^{\frac{1}{2}}a
\quad \text{and} \quad
\D^2N(x)[h,k]=r\big((r-1)\la u,u'\ra_x+\la v,v'\ra_x\big).
$$
Since $\Psi=\frac{1}{p}N^{\frac{p}{r}}$, we have
$$
\D^2\Psi(x)[h,k]
=\frac{1}{r}\Big(\frac{p}{r}-1\Big)N^{\frac{p}{r}-2}\D N(x)[h]\D N(x)[k]+\frac{1}{r}N^{\frac{p}{r}-1}\D^2N(x)[h,k].
$$
With $k=h$, we obtain $\D^2\Psi(x)[h,h]=N^{\frac{p}{r}-1}\big((p-r)a^2+(r-1)\norm{u}_x^2+\norm{v}_x^2\big)$, and with $\norm{u}_x^2=a^2+\norm{u_0}_x^2$ and $\norm{v}_x^2=b^2+\norm{v_0}_x^2$
\begin{equation}
\label{eq:mixed-diag}
\norm{x}_r^{r-p}\D^2\Psi(x)[h,h]
=(p-1)a^2+b^2+(r-1)\norm{u_0}_x^2+\norm{v_0}_x^2.
\end{equation}
With $k=\i h$, we have $u'=-v$, $v'=u$ and $\D N(x)[\i h]=-rN^{\frac{1}{2}}b$, so that
$$
\D^2\Psi(x)[h,\i h]
=N^{\frac{p}{r}-1}\big(-(p-r)ab-(r-2)\la u,v\ra_x\big),
$$
and $\la u,v\ra_x=ab+\la u_0,v_0\ra_x$ gives
\begin{equation}
\label{eq:mixed-off}
\norm{x}_r^{r-p}\D^2\Psi(x)[h,\i h]
=-(p-2)ab-(r-2)\la u_0,v_0\ra_x.
\end{equation}

\textit{Step 2: the rotated Hessian.} By \eqref{trigo-omega} and the inequality $2\sqrt{s-1}|\alpha\gamma| \leq (s-1)\alpha^2+\gamma^2$, we have for $s \in \{p,r\}$
$$
|s-2||\alpha\gamma|
=\tan\omega_s\cdot 2\sqrt{s-1}|\alpha\gamma|
\leq \tan\omega_s\big((s-1)\alpha^2+\gamma^2\big),
\quad \alpha,\gamma \in \R.
$$
We apply this with $s=p$ and $(\alpha,\gamma)=(a,b)$, and with $s=r$ and $(\alpha,\gamma)=(\norm{u_0}_x,\norm{v_0}_x)$ together with the Cauchy--Schwarz inequality $|\la u_0,v_0\ra_x| \leq \norm{u_0}_x\norm{v_0}_x$. Comparing \eqref{eq:mixed-diag} and \eqref{eq:mixed-off}, we obtain
$$
|\D^2\Psi(x)[h,\i h]|
\leq \tan\omega_{p,r}\,\D^2\Psi(x)[h,h].
$$
Consequently, for $|\psi| \leq \phi=\frac{\pi}{2}-\omega_{p,r}$, we have
\begin{equation}
\label{rotated-Hessian-mixed}
\D^2\Psi(x)[h,\e^{\i\psi}h]
=\cos\psi\,\D^2\Psi(x)[h,h]+\sin\psi\,\D^2\Psi(x)[h,\i h]
\geq \frac{\cos(|\psi|+\omega_{p,r})}{\cos\omega_{p,r}}\D^2\Psi(x)[h,h]
\geq 0.
\end{equation}

\textit{Step 3: rotated monotonicity.} We claim that for any $x,x' \in \Cbb^n$ and $|\psi| \leq \phi$
\begin{equation}
\label{rotated-monotone}
\big(\D\Psi(x)-\D\Psi(x')\big)[\e^{\i\psi}(x-x')]
\geq 0.
\end{equation}
Put $h \ov{\mathrm{def}}{=} x-x'$ and $\gamma(t) \ov{\mathrm{def}}{=} x'+th$. Each coordinate $\gamma_j$ either vanishes identically or vanishes for at most one value of $t$. The coordinates of the first kind are also coordinates where $h$ vanishes, and $\Psi$ restricted to the complementary coordinate subspace is a function of the same type. Hence we may suppose that there are no coordinates of the first kind. Then there is a finite set $F \subset \R$ such that $\gamma(t)$ has nonzero coordinates for $t \notin F$. The function $g(t) \ov{\mathrm{def}}{=} \D\Psi(\gamma(t))[\e^{\i\psi}h]$ is continuous on $\R$ and continuously differentiable on $\R \backslash F$ with $g'(t)=\D^2\Psi(\gamma(t))[h,\e^{\i\psi}h] \geq 0$ by \eqref{rotated-Hessian-mixed}. Hence $g$ is nondecreasing and $g(1) \geq g(0)$, which is \eqref{rotated-monotone}.

\textit{Step 4: finite base spaces.} Let $B$ be a matrix satisfying \eqref{finite-hypotheses} with weights $\mu_1,\ldots,\mu_m$, with the notation of Section \ref{subsec:finite}. Let $f \in (\Cbb^n)^m$, $|\psi| \leq \phi$, $f(t) \ov{\mathrm{def}}{=} \e^{-t\e^{\i\psi}B}f$ and $\cal{E}(t) \ov{\mathrm{def}}{=} \sum_i\mu_i\Psi(f_i(t))$. By the first component of \eqref{action-on-pairs}, we have $(Bf)_i=\kappa_if_i+\sum_{j \neq i}a_{ij}(f_i-\sigma_{ij}f_j)$, so that
$$
-\cal{E}'(t)
=\sum_i\mu_i\kappa_i\D\Psi(f_i)[\e^{\i\psi}f_i]+\sum_{i \neq j}\mu_ia_{ij}\D\Psi(f_i)[\e^{\i\psi}(f_i-\sigma_{ij}f_j)].
$$
Since $\Psi(\sigma\cdot)=\Psi$, we have $\D\Psi(\sigma x)[\sigma k]=\D\Psi(x)[k]$ for $\sigma \in \T$. Exchanging $i$ and $j$ in the second sum and using Lemma \ref{lemma:finite-identities}, we see that this sum is equal to
$$
\sum_{i \neq j}\mu_ia_{ij}\D\Psi(f_j)[\e^{\i\psi}(f_j-\ovl{\sigma_{ij}}f_i)]
=-\sum_{i \neq j}\mu_ia_{ij}\D\Psi(\sigma_{ij}f_j)[\e^{\i\psi}(f_i-\sigma_{ij}f_j)].
$$
Taking the half sum and using \eqref{rotated-monotone} with $(x,x')=(f_i,\sigma_{ij}f_j)$ and with $(x,x')=(f_i,0)$, we obtain
$$
-\cal{E}'(t)
=\frac{1}{2}\sum_{i \neq j}\mu_ia_{ij}\big(\D\Psi(f_i)-\D\Psi(\sigma_{ij}f_j)\big)[\e^{\i\psi}(f_i-\sigma_{ij}f_j)]+\sum_i\mu_i\kappa_i\big(\D\Psi(f_i)-\D\Psi(0)\big)[\e^{\i\psi}f_i]
\geq 0.
$$
Hence $\norm{\e^{-t\e^{\i\psi}B}f}_{\ell^p_m(\mu,\ell^r_n)} \leq \norm{f}_{\ell^p_m(\mu,\ell^r_n)}$ for any $t \geq 0$. Let $F_1,\ldots,F_n$ be disjoint measurable subsets of $S$ with $0 < \nu(F_j) < \infty$. The map $x \mapsto \sum_j \nu(F_j)^{-\frac{1}{r}}x_j1_{F_j}$ is an isometry from $\ell^r_n$ onto a subspace $E$ of $\L^r(S)$, and it commutes with the multiplication by complex scalars. Hence $\e^{-t\e^{\i\psi}B}$ is contractive on $\ell^p_m(\mu,E)$. Given finitely many simple functions on $S$ with supports of finite measure, there exists a family $F_1,\ldots,F_n$ as above such that each of these functions is constant on each $F_j$ and vanishes outside $\bigcup_j F_j$. Hence the elements of $\ell^p_m(\mu,\L^r(S))$ whose components belong to a common subspace $E$ are dense in $\ell^p_m(\mu,\L^r(S))$, and the operator $\e^{-t\e^{\i\psi}B}$ is contractive on $\ell^p_m(\mu,\L^r(S))$.

\textit{Step 5: general base spaces.} We repeat Steps 1, 2 and 3 of the proof of Theorem \ref{thm:rays}, using the contractivity of Step 4 in place of the norm bound of Proposition \ref{prop:finite-estimate}. We obtain $\norm{(T_w)^0_Xf}_{\L^p(\Omega,X)} \leq \norm{f}_{\L^p(\Omega,X)}$ for any $f \in \cal{D}_p$ and any $w \neq 0$ with $|\arg w| \leq \phi$. The second part of the proof of Theorem \ref{thm:rays}, 3, with $M_0=1$, shows that $A_X$ is sectorial with $\omega(A_X) \leq \omega_{p,r}$ and that $(T_{w,X})_{w \in \Sigma_\phi}$ is the bounded holomorphic semigroup generated by $-A_X$, which is contractive.

\textit{Step 6: the two-point space.} Consider the two-point space $\{1,-1\}$ with the uniform probability, the flip $\tau$ and the Markov generator $D \ov{\mathrm{def}}{=} \frac{1}{2}(I-\tau)$, which is the orthogonal projection onto the odd functions. Let $1 < s < \infty$ with $s \neq 2$ and let $\frac{\pi}{2}-\omega_s < \psi < \frac{\pi}{2}$. We claim that there exists $t > 0$ such that $\norm{\e^{-t\e^{\i\psi}D}}_{\cal{L}(\L^s)} > 1$. For $f=(a,b) \in \Cbb^2$, we have $Df=\frac{1}{2}(a-b,b-a)$ and, for $f(t)=\e^{-t\e^{\i\psi}D}f$,
\begin{align*}
\frac{\d}{\d t}\norm{f(t)}_{\L^s}^s\Big|_{t=0}
&=\frac{s}{2}\Re\Big(|a|^{s-2}\ovl{a}\big(-\e^{\i\psi}\tfrac{a-b}{2}\big)+|b|^{s-2}\ovl{b}\big(-\e^{\i\psi}\tfrac{b-a}{2}\big)\Big) \\
&=-\frac{s}{4}\Re\Big(\e^{\i\psi}(a-b)\big(|a|^{s-2}\ovl{a}-|b|^{s-2}\ovl{b}\big)\Big).
\end{align*}
Take $b=1$ and $a=1+\epsi(1+\i\eta)$ with $\epsi > 0$ and $\eta \ov{\mathrm{def}}{=} \sgn(s-2)\sqrt{s-1}$. Then $|a|^{s-2}=1+(s-2)\epsi+O(\epsi^2)$ and $\ovl{a}=1+\epsi(1-\i\eta)$, so that $|a|^{s-2}\ovl{a}-1=\epsi((s-1)-\i\eta)+O(\epsi^2)$ and
\begin{align*}
(a-b)\big(|a|^{s-2}\ovl{a}-|b|^{s-2}\ovl{b}\big)
&=\epsi^2(1+\i\eta)\big((s-1)-\i\eta\big)+O(\epsi^3) \\
&=\epsi^2\big(2(s-1)+\i|s-2|\sqrt{s-1}\big)+O(\epsi^3),
\end{align*}
where we used $\eta^2=s-1$ and $\eta(s-2)=|s-2|\sqrt{s-1}$. We have
\begin{align*}
\Re\Big(\e^{\i\psi}\big(2(s-1)+\i|s-2|\sqrt{s-1}\big)\Big)
&=2(s-1)\cos\psi-|s-2|\sqrt{s-1}\sin\psi \\
&\ov{\eqref{trigo-omega}}{=} s\sqrt{s-1}\big(\cos\omega_s\cos\psi-\sin\omega_s\sin\psi\big) \\
&=s\sqrt{s-1}\cos(\psi+\omega_s) < 0,
\end{align*}
since $\frac{\pi}{2} < \psi+\omega_s < \pi$. Hence the derivative above is positive for small $\epsi > 0$, and the claim follows. Since $D$ has real entries, $\e^{-\ovl{w}D}$ is conjugate to $\e^{-wD}$ by the complex conjugation, which is isometric on $\L^s$. Hence the claim also holds for $-\frac{\pi}{2} < \psi < -\frac{\pi}{2}+\omega_s$.

\textit{Step 7: tensor powers.} Let $G_d \ov{\mathrm{def}}{=} \{-1,1\}^d$ with the uniform probability, let $D_k$ be the copy of $D$ acting on the $k$-th coordinate and put $N_d \ov{\mathrm{def}}{=} \sum_{k=1}^dD_k$. Then $\e^{-wN_d}=\e^{-wD} \ot \cdots \ot \e^{-wD}$ and, testing on tensor powers $f^{\ot d}$, we obtain $\norm{\e^{-wN_d}}_{\cal{L}(\L^s(G_d))} \geq \norm{\e^{-wD}}_{\cal{L}(\L^s)}^d$. For $s=p$, the same lower bound holds for $\e^{-wN_d} \ot \Id_X$ on $\L^p(G_d,X)$ for any nonzero Banach space $X$, by testing on $f^{\ot d} \ot x$. For $s=r$, we consider the map
\begin{equation}
\label{eq:translation}
J_d \co \L^r(G_d) \to \L^p(G_d,\L^r(G_d)),
\quad (J_du)(a)(c) \ov{\mathrm{def}}{=} u(ac),
\end{equation}
where $ac$ is the coordinatewise product. By the translation invariance of the uniform measure, $\norm{(J_du)(a)}_{\L^r(G_d)}=\norm{u}_{\L^r(G_d)}$ for any $a$, hence $J_d$ is an isometry. The flip commutes with $D$, so that $N_d$ commutes with the translations $\tau_cu(a) \ov{\mathrm{def}}{=} u(ac)$. For any $a,c \in G_d$, we deduce that
$$
\big((\e^{-wN_d} \ot \Id)J_du\big)(a)(c)
=\big(\e^{-wN_d}\tau_cu\big)(a)
=\big(\tau_c\e^{-wN_d}u\big)(a)
=\big(J_d\e^{-wN_d}u\big)(a)(c).
$$
Hence $\norm{\e^{-wN_d} \ot \Id_{\L^r(G_d)}} \geq \norm{\e^{-wN_d}}_{\cal{L}(\L^r(G_d))} \geq \norm{\e^{-wD}}_{\cal{L}(\L^r)}^d$. Finally, $\L^r(G_d)$ is isometric to $\ell^r_{2^d}$, hence to a subspace of $\ell^r$ by an isometry which commutes with the scalar operator $\e^{-wN_d}$ acting on the first variable.

\textit{Step 8: optimality.} Let $\Omega$ be the disjoint union of the $G_d$, $d \geq 1$, where the measure on $G_d$ is $2^{-d}$ times the uniform probability, so that $\Omega$ is a probability space. The direct sum of the semigroups $(\e^{-tN_d})_{t \geq 0}$ is a symmetric Markov semigroup on $\Omega$, since each $\e^{-tD}=\frac{1}{2}\big((1+\e^{-t})I+(1-\e^{-t})\tau\big)$ is a positive symmetric operator fixing the constants. It is strongly continuous on $\L^2(\Omega)$ by contractivity and density of the functions supported by finitely many $G_d$. Let $X=\ell^r$ and suppose that $\omega(A_X) < \omega_{p,r}$. Choose $s \in \{p,r\}$ with $\omega_s=\omega_{p,r}$, and $\omega' \in (\omega(A_X),\omega_{p,r})$. By \cite[Proposition 3.4.4]{Haa06}, the semigroup $(\e^{-wA_X})$ is bounded on $\Sigma_{\frac{\pi}{2}-\omega'}$. Since the multiplications by $1_{G_d}$ commute with the resolvents of $A_X$, the operators $\e^{-wA_X}$ leave each $\L^p(G_d,X)$ invariant, and their restrictions coincide with $\e^{-wN_d} \ot \Id_X$, both families being holomorphic in $w$ and equal for $w > 0$. Choosing $\psi \in (\frac{\pi}{2}-\omega_{p,r},\frac{\pi}{2}-\omega')$ and $t$ as in Step 6, Step 7 gives $\sup_d\norm{\e^{-t\e^{\i\psi}N_d} \ot \Id_X}=\infty$, a contradiction. Hence $\omega(A_X) \geq \omega_{p,r}$, and the equality follows from Step 5 since $\ell^r=\L^r(\N)$.
\end{proof}

The lower bounds of Step 7 hold for any nonzero coefficient space when $s=p$, and they pass to the spaces containing the spaces $\ell^r_n$ uniformly when $s=r$. We obtain the following obstruction for the rotated condition. We say that a Banach space $X$ contains the spaces $\ell^r_n$ uniformly if there exists $d_X \geq 1$ such that for any $n \geq 1$ there is a linear map $\iota_n \co \ell^r_n \to X$ with $\norm{x} \leq \norm{\iota_n x} \leq d_X\norm{x}$.

\begin{cor}
\label{cor:obstruction}
Let $1 < p,r < \infty$ and let $X$ be a Banach space containing the spaces $\ell^r_n$ uniformly.
\begin{enumerate}
\item If $Q$ is a $(\psi,C,c)$-admissible function on $X \times X^*$ with $Q \geq a\Phi$ for some $a > 0$, then $|\psi| \leq \frac{\pi}{2}-\omega_{p,r}$.
\item If $0 < \phi < \frac{\pi}{2}$ and if ray bounds hold at the angles $\pm\phi$ with constants $K_{\pm\phi}$ independent of the symmetric contraction semigroup, then $\phi \leq \frac{\pi}{2}-\omega_{p,r}$.
\end{enumerate}
For an arbitrary nonzero Banach space $X$, the same conclusions hold with $\omega_p$ in place of $\omega_{p,r}$.
\end{cor}

\begin{proof}
Let $s \in \{p,r\}$ with $\omega_s=\omega_{p,r}$ and let $\psi$ be such that $\frac{\pi}{2}-\omega_{p,r} < |\psi| < \frac{\pi}{2}$. By Step 6 of the proof of Theorem \ref{thm:mixed}, there exists $t > 0$ such that $\norm{\e^{-wD}}_{\cal{L}(\L^s)} > 1$, where $w \ov{\mathrm{def}}{=} t\e^{\i\psi}$. We claim that
\begin{equation}
\label{eq:blow-up}
\sup_{d \geq 1}\norm{\e^{-wN_d} \ot \Id_X}_{\cal{L}(\L^p(G_d,X))}
=\infty.
\end{equation}
If $s=p$, this follows from the lower bound $\norm{\e^{-wN_d} \ot \Id_X} \geq \norm{\e^{-wD}}_{\cal{L}(\L^p)}^d$ of Step 7, which holds for any nonzero Banach space $X$. Suppose that $s=r$. Since $\L^r(G_d)$ is isometric to $\ell^r_{2^d}$, we can consider the linear map $j_d \co \L^r(G_d) \to X$ obtained by composing this isometry with $\iota_{2^d}$. For any $u \in \L^p(G_d,\L^r(G_d))$, we have
$$
\norm{u}_{\L^p(G_d,\L^r(G_d))}
\leq \norm{(\Id \ot j_d)u}_{\L^p(G_d,X)}
\leq d_X\norm{u}_{\L^p(G_d,\L^r(G_d))}.
$$
Moreover, $(\e^{-wN_d} \ot \Id_X)(\Id \ot j_d)=(\Id \ot j_d)(\e^{-wN_d} \ot \Id_{\L^r(G_d)})$. We deduce that
\begin{align*}
\norm{(\e^{-wN_d} \ot \Id_{\L^r(G_d)})u}
&\leq \norm{(\Id \ot j_d)(\e^{-wN_d} \ot \Id_{\L^r(G_d)})u}
=\norm{(\e^{-wN_d} \ot \Id_X)(\Id \ot j_d)u} \\
&\leq \norm{\e^{-wN_d} \ot \Id_X}\, d_X\norm{u}.
\end{align*}
With Step 7, we obtain
$$
\norm{\e^{-wN_d} \ot \Id_X}
\geq d_X^{-1}\norm{\e^{-wN_d} \ot \Id_{\L^r(G_d)}}
\geq d_X^{-1}\norm{\e^{-wD}}_{\cal{L}(\L^r)}^d,
$$
and \eqref{eq:blow-up} follows by letting $d \to \infty$.

1. Suppose that $|\psi| > \frac{\pi}{2}-\omega_{p,r}$. By Theorem \ref{thm:rays}, 2, the operators $T_{t\e^{\i\psi},X}$ are bounded by $(\frac{C}{a})^{\frac{1}{p}}$ for any symmetric contraction semigroup, in particular for the semigroups $(\e^{-tN_d})_{t \geq 0}$. This contradicts \eqref{eq:blow-up}.

2. Suppose that $\phi > \frac{\pi}{2}-\omega_{p,r}$ and choose $\psi$ and $\theta$ with $\frac{\pi}{2}-\omega_{p,r} < \psi < \phi$ and $\frac{\pi}{2}-\phi < \theta < \frac{\pi}{2}-\psi$. Let $t > 0$ be as above and $w \ov{\mathrm{def}}{=} t\e^{\i\psi}$. For $n \geq 1$, the functions $m_n(\lambda) \ov{\mathrm{def}}{=} \e^{-w\lambda}\frac{n\lambda}{1+n\lambda}\frac{n}{n+\lambda}$ belong to $\H^\infty_0(\Sigma_\theta)$ and are bounded by $1$ on $\Sigma_\theta$. Indeed, for $\lambda \in \Sigma_\theta$ we have $|\arg(w\lambda)| < \psi+\theta < \frac{\pi}{2}$, hence $|\e^{-w\lambda}| \leq 1$, and $\Re\lambda > 0$ since $\theta < \frac{\pi}{2}$, hence $|1+n\lambda| \geq |n\lambda|$ and $|n+\lambda| \geq n$. By Proposition \ref{prop:open-calculus}, we have $\norm{m_n(A)_X} \leq C_{\phi,\theta}(K_\phi+K_{-\phi})$. As in Step 2 of the proof of Proposition \ref{prop:open-calculus}, letting $n \to \infty$ and adding the projection of Lemma \ref{lemma:P0}, we obtain $\norm{T_{w,X}} \leq C_{\phi,\theta}(K_\phi+K_{-\phi})+1$ for every symmetric contraction semigroup. This contradicts \eqref{eq:blow-up} for the semigroups $(\e^{-tN_d})_{t \geq 0}$.

For an arbitrary nonzero $X$, we use $s=p$ and the corresponding lower bound of Step 7.
\end{proof}

\begin{remark}
\normalfont
The Schatten class $S^r$ contains $\ell^r_n$ isometrically, as the diagonal matrices, and the same holds for any infinite-dimensional $\L^r$-space. Hence for $X=S^r$ the possible angles in Corollary \ref{cor:obstruction} are at most $\frac{\pi}{2}-\omega_{p,r}$. For instance, for $p=4$ and $X=S^4$, or for $p=2$ and $X=\ell^4$, this angle is $\frac{\pi}{3}$, since $\omega_4=\arcsin\frac{1}{2}=\frac{\pi}{6}$.

If $r=p$, the sector of contractive holomorphy on $\L^p(\Omega,S^p)$ is known. Indeed, by \cite[Proposition 6.1, Theorem 5.4 and Corollary 7.3]{Kri11} applied with the QWEP von Neumann algebra $\mathrm{B}(\ell^2)$, any symmetric contraction semigroup extends to a contractive holomorphic semigroup on $\L^p(\Omega,S^p)$ in the sector $\Sigma_{\vartheta_p}$, without positivity assumption. This sector is optimal by \eqref{eq:blow-up} with $s=p$, which holds for any nonzero coefficient space, and by the argument of Step 8 of the proof of Theorem \ref{thm:mixed}.

The analyticity of $T_t \ot \Id_X$ on $\L^p(\Omega,X)$ for $K$-convex spaces $X$ is a problem of Pisier \cite{Pis82}, \cite[Problem P.4 p.~480]{HvNVW17}, see \cite{Arh15} and \cite{Arh18} for results on this problem and for tensorized semigroups of Fourier multipliers. An interpolation argument of Xu gives the analyticity on $\L^p(\Omega,\ell^r)$ in a smaller sector \cite[Section 3]{Xu15}.
\end{remark}

\paragraph{AI statement.}
The authors acknowledge having used a calculator.

\paragraph{Competing interests} The author declares that he has no competing interests.

\paragraph{Data availability} No data sets were generated during this study.


{\footnotesize

\vspace{0.2cm}

\noindent C\'edric Arhancet\\
\noindent 6 rue Didier Daurat, 81000 Albi, France\\
URL: \href{http://sites.google.com/site/cedricarhancet}{https://sites.google.com/site/cedricarhancet}\\
cedric.arhancet@protonmail.com\\
ORCID: 0000-0002-5179-6972

\vspace{0.2cm}

\noindent Christoph Kriegler\\
Universit\'e Clermont Auvergne\\
CNRS\\
LMBP\\
F-63000 CLERMONT-FERRAND\\
FRANCE \\
URL: \href{https://lmbp.uca.fr/~kriegler/indexenglish.html}{https://lmbp.uca.fr/{\raise.17ex\hbox{$\scriptstyle\sim$}}\hspace{-0.1cm} kriegler/indexenglish.html}\\
christoph.kriegler@uca.fr \\
ORCID: 0000-0001-8120-6251
}

\end{document}